\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage{tikz}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdfauthor={Axiom Math},pdftitle={The Parity of the Partition Function and the Arithmetic of Eta Powers},
pdfsubject={Partition parity and prime coefficients of eta powers modulo two},
pdfkeywords={Partitions, parity, eta-function, Faber polynomials, Hecke operators}}
\calclayout
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{problemstatement}{\problemheading}
\newenvironment{problem}[1]
 {\def\problemheading{#1}\begin{problemstatement}}
 {\end{problemstatement}}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathbf F_2}
\newcommand{\G}{\mathcal G}
\newcommand{\U}{\mathcal U}

\newcommand{\m}{\mathfrak m}

\newcommand{\Frob}{\operatorname{Frob}}
\newcommand{\Li}{\operatorname{Li}}

\newcommand{\one}{\mathbf 1}
\newcommand{\prset}{\mathcal P}
\newcommand{\Span}{\operatorname{span}}

\newcommand{\hh}[1]{\par\smallskip\noindent\textit{#1}\enspace}
\newcommand{\leg}[2]{\left(\frac{#1}{#2}\right)}
\newcommand{\av}{\mathcal A}
\newcommand{\eps}{\varepsilon}
\newcommand{\refdoi}[2]{\href{https://doi.org/#1}{#2}}
\begin{document}
\lefthyphenmin=2 \righthyphenmin=3
\title[Partition parity and eta powers]{The Parity of the Partition Function\\ and the Arithmetic of Eta Powers}
\author{Axiom Math}
\address{Axiom Math\\124 University Avenue\\Palo Alto, CA 94301}
\date{}
\begin{abstract}
Let \(N(X)\) be the smaller of the counts of even and odd values
of the partition function \(p(n)\) for \(0\le n\le X\).
For all sufficiently large \(X\), we obtain
\[
             N(X)\gg\frac{X^{3/4}}{\sqrt{\log X}\log\log X},
\]
which improves the previous best result by a factor of $\sqrt{\log X}.$
Let \(\lambda\) be the supremum of the exponents \(\alpha\) for which
both counts exceed \(X^\alpha\) for every sufficiently large \(X\).
Let \(\Lambda\) be the corresponding supremum when we require this
only for arbitrarily large \(X\). By dilating a Faber polynomial
identity, we show that a small lower exponent forces a large upper
exponent. More precisely, we prove
\[
  \Lambda\ge\max\left\{\lambda,\frac12+\frac{1}{4\lambda}\right\}
        \ge\frac{1+\sqrt5}{4}=0.80901699\ldots .
\]
If no exponent above \(3/4\) holds uniformly, then \(\Lambda\) is
at least \(5/6=0.83333\ldots\). We also prove that the set of
cutoffs \(X\) for which both counts exceed \(X^{4/5}\) has
lower logarithmic density at least \(3/10\), and that the
corresponding set for \(X^{0.809}\) has lower logarithmic density
greater than \(15\%\).
Our uniform bound also holds for each parity of \(p(k)+p(25k-1)\)
for \(1\le k\le X\). For any fixed finite set of positive integers
\(j\), we determine the limiting joint distribution modulo two of
the coefficients of \(q^\ell\) in \(\eta(24z)^j\) as \(\ell\) runs
over the primes congruent to \(11\) modulo~\(24\).
\end{abstract}
\maketitle

\section{Introduction and statement of results}\label{sec:intro}

Let \(p(n)\) denote the number of partitions of \(n\).
How often is \(p(n)\) even? Parkin and Shanks
\cite[(15)--(16)]{Parkin} studied the excess of one parity over the
other. With the convention \(p(0)\coloneqq1\), write
\[
 N_j(X)\coloneqq\#\{0\le n\le X:p(n)\equiv j\pmod2\}
 \quad(j=0,1),\qquad N(X)\coloneqq\min\{N_0(X),N_1(X)\}.
\]
The sum of the two counts is \(\lfloor X\rfloor+1\). We can therefore
state the usual form of their conjecture in terms of the smaller
count alone.

\begin{problem}{The Parkin--Shanks conjecture}
Prove that \(N(X)\) is asymptotic to \(X/2\) as \(X\) tends to infinity.
\end{problem}

Kolberg \cite{Kolberg} proved that each parity occurs infinitely
often. For many years the quantitative results centered on
\(\sqrt X\). Nicolas, Ruzsa and S\'ark\"ozy \cite{NRS} obtained
the bounds \(N_0(X)\gg\sqrt X\) and \(N_1(X)\ge X^{1/2-o(1)}\).
Bella\"iche and Nicolas \cite{BN} obtained
\(N_0(X)\gg\sqrt X\log\log X\). For the odd values,
Bella\"iche, Green and Soundararajan \cite{BGS} proved the bound
\(N_1(X)\gg\sqrt X/\log\log X\), and Zheng subsequently obtained
\(N_1(X)\gg\sqrt X\) in the appendix to \cite{OS}. Wang
\cite[Theorem~1.1]{Wang} proved the simultaneous bound
\begin{equation}\label{eq:wang}
                 N(X)\gg\frac{X^{3/4}}{\log X\log\log X}.
\end{equation}
Theorem~\ref{th:comparison} improves Wang's bound by a factor of
\(\sqrt{\log X}\).

\subsection{The two limiting exponents}
Can we also increase the exponent \(3/4\)? We can for arbitrarily
large \(X\). Whether we can do so uniformly remains open.

At a large cutoff \(X\), both counts exceed \(X^\alpha\) precisely
when \(\log N(X)/\log X\) exceeds \(\alpha\). Which exponents work
for \emph{every sufficiently large} \(X\)? Which work for
\emph{arbitrarily large} \(X\)? The respective suprema are
\[
 \lambda\coloneqq\liminf_{X\to\infty}\frac{\log N(X)}{\log X},
 \qquad
 \Lambda\coloneqq\limsup_{X\to\infty}\frac{\log N(X)}{\log X}.
\]
We take the minimum before passing to either limit. Thus for
every \(\alpha<\Lambda\) there are arbitrarily large cutoffs \(X\)
at which \emph{both} counts exceed \(X^\alpha\). If the less
frequent parity changes infinitely often, the counts tie at
arbitrarily large \(X\), in which case \(\Lambda\) equals one.

Wang's estimate \eqref{eq:wang} and the elementary upper bound
\(N(X)\le(\lfloor X\rfloor+1)/2\) give
\[
                     \frac34\le\lambda\le\Lambda\le1.
\]
The logarithmic saving in Theorem~\ref{th:comparison} leaves
the lower bound for \(\lambda\) unchanged. The Parkin--Shanks
conjecture would give \(\lambda=\Lambda=1\). The same would hold
if \(N(X)\) had order \(X/\log X\). In this example every exponent
below one works uniformly, although \(N(X)/X\) tends to zero.

Why should a small \(\lambda\) force a large \(\Lambda\)?
For \(1\le k\le (Z+1)/25\), the sum \(p(k)+p(25k-1)\) is odd
precisely when the parities disagree. Each disagreement uses one
index of each parity up to \(Z\), and each index occurs at most
twice. Hence at most \(2N(Z)\) pairs disagree. Sums of this kind are
the terms of the identities we use. If either parity is scarce up to
\(Z\), few of these terms are odd, so they seldom cancel one another
modulo two. Multiplying one index of an identity by a power of four,
which we call a dilation, then forces many disagreements at a larger
cutoff. We outline the argument at the end of this introduction.

The positive fixed point of \(u\mapsto 1/2+1/(4u)\) is half the
golden ratio. Put
\[
 R\coloneqq\frac{1+\sqrt5}{4}=0.80901699\ldots,\qquad
 \varphi\coloneqq2R,\qquad \mu\coloneqq\frac{R-3/4}{R}.
\]
For a measurable set \(E\subseteq[e^e,\infty)\) define its lower
logarithmic density by
\[
 \underline d_{\log}(E)\coloneqq\liminf_{T\to\infty}
 \frac{1}{\log T}\int_{E\cap[e^e,T]}\frac{dX}{X}.
\]

\begin{theorem}\label{th:dilation}
We have
\begin{equation}\label{eq:lim}
                  \Lambda\ge\frac12+\frac1{4\lambda}.
\end{equation}
There is a constant \(c>0\) such that every sufficiently large \(Z\)
admits an \(X\in[Z,Z^\varphi]\) for which
\(N(X)\) is at least \(X^{R-c/\log\log X}\).
Moreover, we have
\begin{equation}\label{eq:frequency}
 \underline d_{\log}\{X\ge e^e:N(X)\ge X^{R-c/\log\log X}\}
 \ \ge\ \frac{23-8\sqrt5}{33}=0.15489261\ldots .
\end{equation}
\end{theorem}

Since the upper limit is at least the lower limit, \eqref{eq:lim}
gives
\[
 \Lambda\ge\max\left\{\lambda,\frac12+\frac{1}{4\lambda}\right\}
          \ge R.
\]
The maximum is smallest at \(\lambda=R\), where the two curves in
Figure~\ref{fig:exponents} meet. If the ratio \(\log N(X)/\log X\) converges, its limit
must be at least \(R\). If no exponent above \(3/4\) holds
uniformly, the ratio must oscillate, with lower limit \(3/4\)
and upper limit at least \(5/6\).

Since \(R\) exceeds \(0.809\), the bound for \(\Lambda\) gives
arbitrarily large \(X\) at which both counts exceed \(X^{0.809}\).
How often does this happen? By \eqref{eq:frequency}, these cutoffs
have lower logarithmic density greater than \(15\%\). This holds
for every fixed exponent below \(R\), since \(R-c/\log\log X\)
tends to \(R\). We measure cutoffs on the scale of \(\log X\).
Whether either parity has positive lower density among the
integers \(n\) remains open. Smaller exponents occur more often.

\begin{theorem}\label{th:density}
For \(3/4<\rho<R\) put
\[
 \beta_\rho\coloneqq\min\left\{1,
   \frac{8\rho^2-20\rho+11}{(4\rho-2)(4\rho-3)}\right\},\qquad
 d(\rho)\coloneqq\max\left\{\frac{\beta_\rho}{1+2\rho\beta_\rho},
   d_2(\rho)\right\},
\]
where
\[
 d_2(\rho)\coloneqq\begin{cases}
 \dfrac{(3-2\rho)\beta_\rho-2\rho\beta_\rho^2}{3-2\rho-2\rho\beta_\rho^2}
   &\text{if }2\rho\beta_\rho\le1,\\[10pt]
 \dfrac{2-2\rho}{2\rho(3-2\rho)-1}&\text{if }2\rho\beta_\rho\ge1.
 \end{cases}
\]
Then we have
\[
 \underline d_{\log}\{X\ge e^e:N(X)\ge X^{\rho}\}\ \ge\ d(\rho).
\]
In particular, the set of cutoffs \(X\) with \(N(X)\ge X^{4/5}\)
has lower logarithmic density at least \(3/10\).
\end{theorem}

The two expressions for \(d_2(\rho)\) agree when
\(2\rho\beta_\rho=1\), so \(d\) is continuous. For example, we have
\(d(0.79)=50/129\), \(d(4/5)=3/10\) and \(d(0.809)>0.1552\).
As \(\rho\) tends to \(R\), the number \(\beta_\rho\) tends to
\(1-R\) and \(d(\rho)\) tends to the constant in \eqref{eq:frequency}.
The number \(\beta_\rho\) is the smallest proportion of an interval
of cutoffs on which our dilation argument guarantees the exponent
\(\rho\) (Section~\ref{sec:frequency}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.80cm,y=0.46cm,>=stealth,font=\small]
\pgfmathsetmacro{\xx}{100*((1+sqrt(5))/4-.75)}
\pgfmathsetmacro{\yy}{\xx-3}
\fill[black!7] plot[domain=0:\xx,samples=60] (\x,{-28+25/(.75+\x/100)})
  -- (12,9) -- (0,9) -- cycle;
\draw[->] (0,0) -- (12.75,0) node[right] {\(\lambda\)};
\draw[->] (0,0) -- (0,9.55) node[above] {\(\Lambda\)};
\draw[densely dashed,black!55] (0,\yy) -- (\xx,\yy) -- (\xx,0);
\draw[very thick,black!80!blue]
 plot[domain=0:\xx,samples=60] (\x,{-28+25/(.75+\x/100)}) -- (12,9);
\draw (0,5.33333) -- (-.10,5.33333) node[left] {\(5/6\)};
\draw (0,\yy) -- (-.10,\yy) node[left] {\(R\)};
\draw (\xx,0) -- (\xx,-.15) node[below] {\(R\)};
\node[below] at (0,-.15) {\(3/4\)};
\node at (3.3,6.9) {\(\Lambda=\frac12+\frac{1}{4\lambda}\)};
\node at (10.3,4.25) {\(\Lambda=\lambda\)};
\fill (0,5.33333) circle(1.55pt) (\xx,\yy) circle(1.65pt);
\end{tikzpicture}
\caption{The lower bounds \(\Lambda\ge\lambda\) and \eqref{eq:lim}
agree at \(\lambda=R\). The shaded region, drawn only near this point,
consists of the pairs \((\lambda,\Lambda)\) that satisfy both.}\label{fig:exponents}
\end{figure}

\subsection{Mean exponents}
How large is the exponent on average? We now give equal weight
to equal intervals of \(t\coloneqq\log\log X\). The proof compares
counts at \(X\) and \(X^v\). In the variable \(t\), raising \(X\)
to the power \(v\) amounts to translation by \(\log v\), which
preserves long averages for fixed \(v>0\). For \(t\ge1\) put
\(X\coloneqq\exp(\exp t)\) and define
\[
 r_j(t)\coloneqq\frac{\log N_j(X)}{\log X},\qquad
 r(t)\coloneqq\min\{r_0(t),r_1(t)\},\qquad
 \av(f)\coloneqq\liminf_{T\to\infty}\frac1T\int_1^T f(t)\,dt.
\]
We take the minimum before averaging. This allows the less frequent
parity to change as \(X\) increases.

\begin{theorem}\label{th:means}
The lower means satisfy
\begin{equation}\label{eq:mean1}
 \av(\log r)\ge\log\sqrt{5/8},\qquad
 \av(r)>0.790739,\qquad \av(r_0)\ge R.
\end{equation}
If \(\Lambda\) is at most \(49/60\), then we have
\begin{equation}\label{eq:mean2}
 \av(r)>0.800657 .
\end{equation}
If \(\Lambda\) is at most \(0.8173\), then \(\av(r)\) exceeds \(4/5\).
\end{theorem}

Thus either \(\Lambda\) exceeds \(0.8173\) or the lower mean
exponent exceeds \(4/5\). For even values alone, the lower mean
exponent is at least \(R\).

\subsection{Comparing partition numbers}
How often do \(p(k)\) and \(p(25k-1)\) have the same parity?
How often do they have opposite parities? Even asymptotic formulas
for the separate counts need not settle these questions. Two
sequences in which each parity has density one half could agree
in parity at every index.

The choice of \(25k-1\) has a simple explanation. For \(z\) in the
upper half-plane put \(q\coloneqq e^{2\pi iz}\). Recall the
definition of Dedekind's eta-function and Euler's identity
\[
  \eta(z)\coloneqq q^{1/24}\prod_{n\ge1}(1-q^n),\qquad
  \frac{1}{\eta(24z)}=\sum_{n\ge0}p(n)q^{24n-1}.
\]
The two partition numbers are therefore coefficients whose indices
differ by a factor of \(25\), since we have
\[
              24(25k-1)-1=25(24k-1).
\]
This suggests comparing coefficients whose indices are fixed
multiples of a common integer.

Let \(F\) be a nonempty finite set of positive integers in a
single residue class \(g\bmod24\), with \(g\) prime to six.
Every unit modulo \(24\) is its own inverse. Consequently all the
arguments in the sum
\[
 D_F(n)\coloneqq\sum_{m\in F}p\left(\frac{mn+1}{24}\right)\pmod2,
 \qquad n\in\mathcal N_g\coloneqq\{n\ge1:n\equiv-g\pmod{24}\},
\]
are positive integers. For \(\mathcal N\subseteq\mathcal N_g\) put
\[
 H_i(X)\coloneqq\#\{n\in\mathcal N:n\le X,\ D_F(n)=i\},\qquad
 H(X)\coloneqq\min\{H_0(X),H_1(X)\}.
\]
\begin{theorem}\label{th:comparison}
For all sufficiently large \(X\), we have
\begin{equation}\label{eq:uniformnew}
                   N(X)\gg\frac{X^{3/4}}{\sqrt{\log X}\log\log X}.
\end{equation}
For \(\mathcal N=\mathcal N_g\) the same bound and all the conclusions
of Theorem~\ref{th:dilation} hold with \(N\) replaced by \(H\),
except that the constant in \eqref{eq:frequency} is replaced by
\[
 d_*\coloneqq\frac{\mu}{1+\varphi\mu}=0.06524758\ldots .
\]
If the quotient of any two members of \(F\) is the square of a
rational number, then all the conclusions of
Theorems~\ref{th:dilation} and~\ref{th:density} hold with \(N\)
replaced by \(H\). These assertions also hold for the minimum taken
over any fixed nonempty finite family of these comparisons, allowing
different classes \(g\), with the condition on quotients imposed on
every member of the family. The constants may depend on the family.
\end{theorem}

For a family we obtain a common set of cutoffs on which every
member satisfies the lower bound. Take \(F=\{1,25\}\) and
\(n=24k-1\). Among the integers
\(1\le k\le X\), the bound \eqref{eq:uniformnew} applies both to
the count of agreements and to the count of disagreements in
parity between \(p(k)\) and \(p(25k-1)\). Applying the theorem to
both entries and their sum, we find that for every sufficiently
large \(X\) at least three of the four parity pairs satisfy the
same lower bound. The three may depend on \(X\)
(Corollary~\ref{cor:patterns}). For an example with neither
multiplier equal to one, taking \(F=\{29,149\}\) and \(n=24k+19\)
compares \(p(29k+23)\) and \(p(149k+118)\).

The singleton \(F=\{m\}\) gives a quantitative result for the
progression \(24k\equiv1\pmod m\). Subbarao \cite[p.~851]{Subbarao} asked whether
each arithmetic progression contains infinitely many terms of each
parity. Ono \cite{Ono} proved this for even values and reduced the
odd case to finding one odd term in each progression.
Radu \cite{Radu} completed the proof. In conjunction with Radu's
theorem, Ahlgren's estimates \cite{Ahlgren} give lower bounds \(\gg\sqrt X\) and
\(\gg\sqrt X/\log X\) for the even and odd counts, respectively, in a fixed progression.
Griffin and Ono \cite{GriffinOno} bounded the first occurrence of an
odd value in the special progressions above. We give a local version
of Theorem~\ref{th:comparison} in Section~\ref{sec:reduce}.

\subsection{The coefficients of eta powers}
The two improvements use the same identity in different ways.
For the bound on \(\Lambda\) we dilate one index. For the uniform
bound we let the powers of the eta-function grow with \(X\).
Over the field \(\F\) of two elements put
\[
      C(q)\coloneqq\eta(24z)\pmod2
        =\sum_{\substack{u\ge1\\(u,6)=1}} q^{u^2}\in\F[[q]] .
\]
Write \(c_j(n)\coloneqq[q^n]C^j\). Since every exponent in \(C\)
is congruent to \(1\) modulo \(24\), the coefficient \(c_j(n)\)
vanishes unless \(n\) is congruent to \(j\) modulo \(24\).
For \(d\ge1\) the normalized Faber polynomial \(P_d\in\F[T]\) is the
unique polynomial for which \(P_d(1/C)\) has the form
\[
             P_d(1/C)=q^{-d}+\sum_{s>0}b(d,s)q^s.
\]
When \(d\) and \(s\) are coprime and their product is congruent to
\(-1\) modulo \(24\), the coefficient \(b(d,s)\) gives the parity
of \(p((ds+1)/24)\).

For a power of two \(a\) we have \(C(q)^a=C(q^a)\). Multiplying
the last display by \(C^a\) shifts each exponent by the numbers
\(au^2\) with \(u\ge1\) prime to six. We cancel each negative
power \(q^{av^2-d}\) by subtracting \(P_{d-av^2}(1/C)\).
Comparing coefficients of \(q^s\) and using Wang's symmetry
\(b(r,s)=b(s,r)\) gives two lists of terms, \(b(d,s-au^2)\) and
\(b(s,d-av^2)\), with positive indices (see \eqref{eq:shift}).
Apart from a possible contribution from the pole, their sum is
the contribution from positive powers of \(C\). By Wang's
formula \eqref{eq:fabercoeff} this is
\[
 M_a(d,s)\coloneqq\sum_{0<j<a} c_j(d)c_{a-j}(s).
\]
For \(d\equiv5\), \(s\equiv11\pmod{24}\) and \(a=16\), this is
just \(c_5(d)c_{11}(s)\), as in \cite[(3.8)]{Wang}. Enlarging
\(a\) shortens both lists of shifts. It also requires us to
understand many coefficients at the same prime.

Monsky \cite{Monsky} described the Hecke algebra acting on the
powers of \(C\) of degree prime to six. Charlton, Mauth and
Medvedovsky \cite[Theorem~6.2 and Remark~6.4]{CMM} studied the
densities of primes at which individual forms have odd coefficient.
To use \(M_a\), we need to know how the coefficients vary together.
The first three relevant powers already illustrate the issue.
For primes \(\ell\equiv11\pmod{24}\), the coefficients
\(c_{11}(\ell)\) and \(c_{35}(\ell)\) cannot both be one. Yet for
each of the three remaining pairs, \(c_{59}(\ell)\) takes its
two values equally often in the limit (Example~\ref{ex:sixtyfour}).
The independence of this last coefficient is part of a general
phenomenon.

\begin{theorem}\label{th:etaintro}
Fix \(a=4^k\) with \(k\ge3\). For primes \(\ell\equiv11\pmod{24}\),
the coefficients \(c_j(\ell)\) with
\[
              j\equiv11\pmod{24},\qquad a/2+3<j<a
\]
are jointly uniformly distributed in the limit, independently of
all the coefficients \(c_i(\ell)\) with \(0<i\le a/2+3\).
\end{theorem}

The lower endpoint is sharp. Among these primes the coefficient
\(c_{a/2+3}(\ell)\) equals one with relative density \(2/\sqrt a\)
(Section~\ref{sec:law}). On the span of the \(C^j\) with \(0<j<a\) and
\(j\equiv11\pmod{24}\), the kernel of the Hecke operator \(T_{13}\) has dimension
\(\sqrt a/4\). Theorem~\ref{thm:law} describes its coefficient
distribution by means of the ideals of \(\mathbb Q(\sqrt{-6})\).
In any basis extending a basis of this kernel, all remaining
coordinates are independent and uniform, even after the kernel
coordinates have been specified with positive limiting probability.

\subsection{Two uses of the shift identity}
First take \(a=1\), so that \(M_a\) vanishes. Fix a prime
\(\ell>3\) and a power of four \(B\). By Frobenius and the
normalization of the Faber polynomials, we have
\(P_{B\ell}(1/C)=P_\ell(1/C)^B\). Thus we can multiply all the
indices in the row \(b(\ell,t)\), \(t>0\), by \(B\). In the
first sum of \eqref{eq:basicdil}, the entry \(b(\ell,t)\)
then contributes at each index
\[
                       d=Bt+u^2,\qquad u\ge1,\quad (u,6)=1.
\]
Two entries with \(t\ne t'\) can cancel only if they contribute
at the same index. This requires the factorization
\[
                    B(t'-t)=(u-u')(u+u').
\]
For \(t\le U/4\) there are of order \(\sqrt{BU}\) choices of \(u\)
with \(d\le BU\). Each competing nonzero entry with \(t'\le U\)
excludes at most as many choices as there are divisors of
\(B|t'-t|\). When the row is sparse up to \(U\), we can therefore
isolate many nonzero contributions. Unless \(d+B\ell\) is a square,
each such contribution forces a nonzero entry in row \(d\).

To handle either scarce parity, we apply this argument to sums of
coefficients that detect disagreements, as in Section~\ref{sec:reduce}.
Hecke operators supply enough nonzero entries in the initial rows.
We then bound the number of times the same partition argument can
arise from the isolated contributions.

How does this give the decreasing curve in Figure~\ref{fig:exponents}?
When \(\lambda\) is less than \(R\), choose \(\rho\) strictly
between them. At arbitrarily large \(Z\), the
exponent \(\log N(Z)/\log Z\) falls below \(\rho\) by a fixed
amount. Proposition~\ref{prop:alternative} and Section~\ref{sec:frequency}
then give a cutoff \(X=Z^t\), with \(1<t\le2\rho\), at which
the exponent exceeds \(3/4\) by at least \((1-\rho)/(2t)-o(1)\).
The smallest guaranteed gain occurs at \(t=2\rho\), giving
the exponent \(1/2+1/(4\rho)-o(1)\). Letting \(\rho\) decrease
to \(\lambda\) gives \eqref{eq:lim}.

For the density bounds we apply the alternative at every
sufficiently large \(Z\) at which the exponent is below \(\rho\).
A sieve on the columns makes every common divisor equal to one,
so each dilation \(B\) produces its arguments at a prescribed
cutoff. The same inputs serve for every \(B\) in a range. The
lower bound therefore holds along a whole interval of cutoffs,
where it grows like the square root of the cutoff. Two coverings
of these overlapping intervals give \eqref{eq:frequency} and
Theorem~\ref{th:density}. For Theorem~\ref{th:means} the same
sieve also lets us restrict the possible cutoffs to a fixed finite
list of powers of \(Z\).

To prove \eqref{eq:uniformnew} for every sufficiently large \(X\),
we let \(a\) grow with \(X\). A rank estimate and a translation in the Galois
group give many pairs on which the sum of products of eta
coefficients is odd. We can then take \(a\) of order \(\log X\),
shortening the lists of square shifts by a factor of order
\(\sqrt{\log X}\). This gives precisely the saving in
\eqref{eq:uniformnew}.
Here we use the zero-free half-plane of Cureton and Thorner
\cite{CT} and the effective Chebotarev theorem of Frei, Sofos and
Widmer \cite{FSW}. These two results enter only through
Proposition~\ref{prop:transfer}, Corollary~\ref{cor:exceptionalrange}
and Lemma~\ref{lem:scaled}. Theorems~\ref{th:dilation},
\ref{th:density}, \ref{th:means} and~\ref{th:etaintro} do not
depend on them, and neither do the assertions of
Theorems~\ref{th:comparison} and~\ref{th:local} about the limiting
exponents and the densities.
We close in Section~\ref{sec:questions} with
a question about prime coefficients of eta powers. An affirmative
answer would increase the uniform exponent \(3/4\).

\section{Finite sums of partition numbers}\label{sec:reduce}

\subsection{Quadratic residue conditions}
The example \(p(k),p(25k-1)\) suggests sorting the indices \(24k-1\)
by their quadratic character modulo \(5\). The following local
form of Theorem~\ref{th:comparison} describes the restrictions one
can impose in the proof. For an odd prime \(p\) put
\(\chi_p(u)\coloneqq\leg u p\), and write \(v_p(n)\) for the
exponent of \(p\) in \(n\).

\begin{theorem}\label{th:local}
Let \(F,g\) be as in Theorem~\ref{th:comparison}. Fix a finite
set \(S_0\) of primes greater than three. For each \(p\in S_0\) fix
\(k_p\in\mathbb Z_{\ge0}\) and \(\sigma_p\in\{-1,1\}\). Let \(\mathcal N\)
consist of those \(n\in\mathcal N_g\) satisfying
\[
 v_p(n)=k_p,\qquad \chi_p(-n/p^{k_p})=\sigma_p
 \quad(p\in S_0).
\]
At each \(p\) with \(k_p=0\), impose the condition
\begin{equation}\label{eq:primsign}
             \chi_p(m)=-\sigma_p\qquad(m\in F,\ p\nmid m).
\end{equation}
Then \eqref{eq:uniformnew} holds with \(N\) replaced by \(H\), and
so do the assertions of Theorem~\ref{th:comparison} about the
conclusions of Theorems~\ref{th:dilation} and~\ref{th:density}.
The constants may depend on the fixed data.
\end{theorem}

At a prime \(p\) with \(k_p=0\), the condition \eqref{eq:primsign}
says that \(-mn\) is a quadratic nonresidue modulo \(p\) whenever
\(n\in\mathcal N\), \(m\in F\) and \(p\nmid m\). Our identities
require it. It removes the pole of \(1/C\) and certain unwanted terms
from the formulas of Section~\ref{sec:primitive}.
For \(k_p>0\) either sign is allowed. The same is true if \(p\)
divides every member of \(F\). For \(F=\{1,25\}\), \(S_0=\{5\}\)
and \(k_5=0\) the allowed sign is \(-1\). Thus we may require
\(1-24k\) to be a quadratic nonresidue modulo \(5\) in the example
above. Taking \(S_0=\varnothing\) recovers the unrestricted problem.

\subsection{How to obtain both parities from one coefficient}
For \(n\in\mathbb Z\) define
\[
 f(n)\coloneqq
 \begin{cases}p((n+1)/24)\bmod2& n\ge-1,\ n\equiv-1\pmod{24},\\
 0&\text{otherwise},\end{cases}
 \qquad
 \Delta_F(n)\coloneqq\sum_{m\in F}f(mn)\in\F .
\]
The value \(f(-1)=1\) will account for the pole of \(1/C\).
On \(\mathcal N_g\) the function \(\Delta_F\) agrees with \(D_F\).

Call the data in Theorem~\ref{th:local} \emph{restricted} if
\(S_0\) is nonempty, every \(k_p\) equals zero, and every prime
factor of every member of \(F\) belongs to \(S_0\). We retain the condition
\eqref{eq:primsign}. For restricted data put
\[
 M\coloneqq\prod_{p\in S_0}p,\qquad
 A_F(X)\coloneqq\#\{n\in\mathcal N:n\le X,\ \Delta_F(n)=1\}.
\]

\begin{lemma}\label{lem:dom}
For the count \(H\) of Theorem~\ref{th:local}, there are restricted
data \(F',M',\sigma'\) and a constant \(K\ge1\) for which we have
\[
                     A_{F'}(X)\le K H(KX)\quad(X\ge1).
\]
This also holds if \(H\) is the simultaneous minimum in
Theorem~\ref{th:comparison}.
\end{lemma}
\begin{proof}
First consider one comparison. Choose a prime \(q>\max(3,\max F)\)
outside \(S_0\), and put \(G\coloneqq F\cup q^2F\), a disjoint union.
If the sum \(\Delta_G(t)\) is odd, then the values of
\(\Delta_F(t)\) and \(\Delta_F(q^2t)\) are different. Thus a single
odd sum supplies an occurrence of each parity. The square \(q^2\)
preserves the required residue class modulo \(24\) and all
prescribed quadratic characters.
Let \(S_0'\) be the union of \(S_0\) and the prime divisors of all
members of \(G\). Put
\[
 D\coloneqq\prod_{p\in S_0}p^{k_p}\prod_{p\in S_0'\setminus S_0}p,\qquad
 F'\coloneqq DG,\qquad M'\coloneqq\prod_{p\in S_0'}p .
\]
Take \(\sigma'_p\coloneqq\chi_p(D/p^{k_p})\sigma_p\) on \(S_0\),
and choose either sign elsewhere. At primes dividing \(D\) all
the new multipliers are divisible by the prime. For every
\(p\in S_0'\) not dividing \(D\) we have \(p\in S_0\) and \(k_p=0\).
The square \(q^2\) and the choice of \(\sigma'_p\) preserve
\eqref{eq:primsign}. These data are therefore restricted.

For \(n\) in the new set, both \(Dn\) and \(q^2Dn\) belong to
the original set. Indeed, \(n\) is congruent to \(-Dg\) modulo
\(24\) and is a unit at all primes of \(S_0'\) with the prescribed signs.
The identity \(\Delta_{F'}(n)=\Delta_G(Dn)\) now shows that
each \(n\) counted by \(A_{F'}(X)\) supplies both original parities.
Indeed, \(D_F\) takes different values at \(Dn\) and \(q^2Dn\), and
both arguments are at most \(q^2DX\). A given member of
\(\mathcal N\) arises in this way from at most two values of \(n\).
We may therefore take \(K\coloneqq 2q^2D\).

For a family of comparisons, the large counts must occur at
the same scale. We obtain them all from one odd sum.
Let \(F_1,\ldots,F_r\) give the unrestricted comparisons.
Define the dilation operator by \((U_m f)(n)\coloneqq f(mn)\)
and form the product
\[
       \prod_{i=1}^r\left(\sum_{m\in F_i}U_m\right)
                   =\sum_{m\in F}U_m,\qquad U_aU_b=U_{ab},
\]
over \(\F\). This defines the set \(F\). It consists of the products
\(m_1\cdots m_r\) with \(m_i\in F_i\) that arise an odd number of
times. The largest product arises once, so \(F\) is nonempty, and
all members of \(F\) are congruent modulo \(24\).
Apply the first construction to \(F\) with \(S_0=\varnothing\).
The passage from \(F\) to \(F\cup q^2 F\) multiplies the product
by \(1+U_{q^2}\). For each \(i\), group this new factor with the
\(i\)-th factor and expand the others.
A nonzero sum gives a product \(b\) of the other multipliers
with \(\Delta_{F_i}(bDn)\ne\Delta_{F_i}(q^2bDn)\).
Both arguments have the required residue class for \(F_i\).
Since only finitely many \(b\) occur, increasing \(K\) gives the
claim for the minimum over all \(i\).
\end{proof}

For the rest of the proof we write \(F,M,\sigma\) for the new
restricted data and set \(A(X)\coloneqq A_F(X)\). The count \(H\)
keeps its original meaning. We need only
the inequalities
\begin{equation}\label{eq:major}
             A(X)\le K H(KX),\qquad H(X)\le X\quad(X\ge1),
\end{equation}
and the monotonicity of \(H\). All constants may depend on the
fixed data. In particular, the argument will allow the comparison
or the parity attaining the minimum to change with \(X\).

\section{Faber polynomials and square shifts}\label{sec:faber}

How can coefficients of positive powers of the eta-function tell
us about its reciprocal? We shall use a polynomial in the reciprocal
whose expansion has a single polar term. If the pole order is
prime to six, each coefficient of positive index is a sum of
partition numbers modulo two. Multiplication by \(C^a\), for \(a\)
a power of two, shifts these sums by \(a\) times a square and
brings in the coefficients of positive powers of \(C\).

\subsection{The symmetric coefficients}
Recall the series $C$ of the introduction. Over $\F$ we have
\[
 \U\coloneqq\{u\ge1:(u,6)=1\},\qquad
 C(q)=\sum_{u\in\U}q^{u^2},\qquad
 \mathcal K(q)\coloneqq C(q)^{-1}=\sum_{n\ge0}p(n)q^{24n-1}.
\]
Indeed, by Euler's pentagonal number theorem the exponents in
$\eta(24z)$ are $(6k-1)^2$ for $k\in\mathbb Z$, and the signs
disappear modulo two. Thus $[q^t]\mathcal K$ agrees with $f(t)$ for
every integer $t$. As before, $c_j(n)$ denotes $[q^n]C^j$. We call
the residue class of an exponent modulo $24$ its \emph{grade}.
Each $u\in\U$ has square congruent to $1$ modulo $24$, so every
exponent occurring in $C^j$ has grade $j$.

For $d\ge1$ the normalized Faber polynomial $P_d$ is the unique
polynomial satisfying
\[
 P_d(\mathcal K)=q^{-d}+\sum_{s>0}b(d,s)q^s .
\]
Starting with $\mathcal K^d$, we subtract multiples of successively
lower powers of $\mathcal K$ to cancel the terms of degrees $-d+1,\ldots,0$.
Wang \cite[Lemma~2.1 and (2.11)]{Wang} obtained the identities
\begin{equation}\label{eq:fabercoeff}
 P_d(T)=\sum_{j=1}^d c_j(d)T^j,\qquad b(d,s)=b(s,d).
\end{equation}
To see both identities at once, take an auxiliary variable $x$.
The difference
\[
 \frac{1}{1+\mathcal K(q)C(x)}-\frac{q}{q+x}
   =\frac{xC(q)+qC(x)}{(q+x)(C(q)+C(x))}
\]
belongs to $qx\F[[q,x]]$. In fact, $(C(q)+C(x))/(q+x)$ is a unit.
After removing $qx$ from the numerator we are left with a sum of
terms $q^{u^2-1}+x^{u^2-1}$. Each is divisible by $(q+x)^2$ because
$u^2-1$ is even. Expanding the left side in $x$ over $\F((q))$, we
find that the coefficient of $x^d$ is
\[
             \sum_{j=1}^d c_j(d)\mathcal K(q)^j-q^{-d}.
\]
It has only positive powers of $q$, so uniqueness gives the formula
for $P_d$. Now $b(d,s)$ is the coefficient of $x^dq^s$ in the
symmetric series on the right. This proves the second identity.
Moreover, every $j$ occurring in $P_d$ has grade $d$, so $b(d,s)$
vanishes unless $d+s$ is divisible by $24$.

\subsection{The divisor formula}
We extend Wang's calculation for a prime index
\cite[Lemmas~2.2 and 2.3]{Wang} to every positive index prime to
six. When the indices are coprime, their product alone determines
the coefficient. In general each common divisor contributes a term. To include the pole,
set $b(d,-s)\coloneqq\one_{d=s}$ for $s>0$ and $b(d,0)\coloneqq0$.

\begin{lemma}\label{lem:coeff}
For every positive integer $m$ prime to six and every integer $t$,
we have
\begin{equation}\label{eq:div}
 b(m,t)=\sum_{e\mid(m,t)} f(mt/e^2).
\end{equation}
\end{lemma}
\begin{proof}
For $t<0$, a nonzero summand requires $mt/e^2=-1$, which forces
$m=e=-t$. The case $t=0$ is immediate. For $t>0$ we work first
in characteristic zero. The idea is to obtain the same function
from a Faber polynomial and from a Hecke operator. Put
\[
 H_9(z)\coloneqq\frac{E_4(3z)}{\eta(3z)^8}=q^{-1}+O(q^2),
 \qquad E_4(z)\coloneqq 1+240\sum_{n\ge1}\sum_{d\mid n}d^3q^n .
\]
The numerator and denominator are forms of weight four on
$\Gamma_0(9)$, and the denominator has no zeros in the upper
half-plane. The transformation laws of $E_4$ and $\eta$ give
\[
 H_9(-1/(9z))=H_9(z),\qquad
 H_9(z+1/3)=\zeta_3^{-1}H_9(z),\qquad
 \zeta_r\coloneqq e^{2\pi i/r}.
\]
Let $F_m$ be the monic polynomial for which $F_m(H_9)$ has
expansion $q^{-m}+O(q)$. Its coefficients are integral by the
successive subtractions above. Compare $F_m(H_9)$ with the
weight-zero Hecke sum
\[
 H_{9,m}(z)\coloneqq
 \sum_{ab=m}\sum_{r=0}^{b-1}H_9\left(\frac{az+r}{b}\right).
\]
Summing over $r$ selects terms of $H_9$ of index divisible by $b$
and multiplies their coefficients by $b$. Only $b=1$ contributes
a pole at infinity. Taking $e=a$ in the sum, we obtain
\[
 H_{9,m}=q^{-m}+O(q),\qquad
 [q^t]H_{9,m}=\sum_{e\mid(m,t)}\frac me [q^{mt/e^2}]H_9 .
\]
Each exponent of $H_{9,m}$ is congruent to $-m$ modulo three,
since the square of $b$ is congruent to one modulo three.

As $m$ is prime to nine, the Hecke operator commutes with the Fricke
involution at level nine. This follows from the prime case used in
\cite[Lemma~2.2]{Wang} and the Hecke relations. Thus both functions
are invariant under the involution. They also both acquire the
factor $\zeta_3^{-m}$ under translation by $1/3$. For $F_m(H_9)$
this follows from uniqueness applied to
$\zeta_3^mF_m(\zeta_3^{-1}T)$. Their difference vanishes at
$\infty$, hence at $0$ by the involution, and then at $1/3$ and
$2/3$ by translating the cusp $0$. These are all the cusps of
$\Gamma_0(9)$.
The difference is therefore a holomorphic function on the compact
curve $X_0(9)$ vanishing at a point. It follows that $H_{9,m}$
equals $F_m(H_9)$.

Finally, reducing modulo two gives $E_4(3z)\equiv1$ and
$\eta(3z)^8\equiv\eta(24z)$. Thus $H_9$ reduces to
$\mathcal K$ and $F_m$ to $P_m$. Each $m/e$ is odd, which gives
\eqref{eq:div}.
\end{proof}

\subsection{Shifts and dilations}
Fix a power of two $a\ge1$ and positive integers $d,s$. We use
\[
 M_a(d,s)=\sum_{0<j<a} c_j(d)c_{a-j}(s),\qquad
 \gamma_a(d,s)\coloneqq\one_{\{d+s=aw^2\text{ for some }w\in\U\}} .
\]
Wang's calculation for $a=4,16$ \cite[(3.5)--(3.8)]{Wang}
extends to every power of two and gives
\begin{equation}\label{eq:shift}
 \sum_{\substack{u\in\U\\au^2<s}} b(d,s-au^2)
 +\sum_{\substack{v\in\U\\av^2<d}} b(s,d-av^2)
                 = M_a(d,s)+\gamma_a(d,s).
\end{equation}
Indeed, Frobenius gives $C^a=\sum_{u\in\U}q^{au^2}$. In the product
$C^aP_d(\mathcal K)$ the negative powers of $q$ are precisely
$q^{av^2-d}$ with $av^2<d$. Subtracting the corresponding
$P_{d-av^2}(\mathcal K)$ leaves a Laurent polynomial in $C$ with
no negative powers of $q$. Since $C$ has leading term $q$, the
remainder must be a polynomial in $C$. Its positive powers of $C$
come entirely from the initial product and contribute $M_a(d,s)$
at $q^s$ by \eqref{eq:fabercoeff}. On the other hand, in the
initial product the coefficient of $q^s$ is the first sum in
\eqref{eq:shift} plus the contribution $\gamma_a(d,s)$ from
$q^{-d}$. By symmetry the polynomials we subtracted contribute
the second sum. This proves \eqref{eq:shift}.

The choice $a=1$ makes $M_a$ vanish. We can then introduce a
second parameter by dilating just one index. For every power of
two $B$ and integer $\ell\ge1$, Frobenius and uniqueness give
$P_{B\ell}(\mathcal K)=P_\ell(\mathcal K)^B$. Hence for all $t$
we have
\[
 b(B\ell,t)=
 \begin{cases}b(\ell,t/B)&\text{if }B\mid t,\\
               0&\text{otherwise}.\end{cases}
\]
Taking $a=1$ and the indices $B\ell,d$ in \eqref{eq:shift}, we obtain
\begin{equation}\label{eq:basicdil}
 \sum_{\substack{Bt+u^2=d\\t>0,\ u\in\U}} b(\ell,t)
 +\sum_{\substack{v\in\U\\v^2<B\ell}} b(d,B\ell-v^2)
       =\gamma_1(d,B\ell).
\end{equation}
Suppose that $d+B\ell$ is not a square. If exactly one nonzero
coefficient $b(\ell,t)$ contributes to the first sum, then at least
one coefficient in the second sum must be nonzero. The freedom
to choose $B$ will let us isolate such a coefficient in the first
sum and thereby force nonvanishing at much larger indices.

\begin{example}
Take \(B=16\), \(\ell=5\) and \(d=425\) in \eqref{eq:basicdil}.
In the first sum, \(t\) must have grade \(19\). This leaves only
\((t,u)=(19,11)\). We have \(b(5,19)=p(4)\equiv1\pmod2\).
The second sum has three terms, corresponding to \(v=1,5,7\).
Since \(425+80\) is not a square, we obtain
\[
  1=b(425,79)+b(425,55)+b(425,31)
   \equiv p(1399)+p(974)+p(39)+p(549)\pmod2 .
\]
The only odd summand is \(p(39)=31185\). It comes from the
divisor \(e=5\) in \eqref{eq:div} for \(b(425,55)\), since \(425\cdot55/5^2\)
equals \(24\cdot39-1\).
\end{example}

\section{Removing unwanted multipliers}\label{sec:primitive}

For the restricted data $F,M,\sigma$ put
\[
 H_F(d,t)\coloneqq\sum_{e\mid(d,t)}\Delta_F(dt/e^2)
        \quad(d>0,\ t\in\mathbb Z).
\]
To apply the dilation argument to a comparison, we need the
two identities of Section~\ref{sec:faber} with $H_F$ in place of
$b$. The difficulty is already visible when $p>3$ is prime and
$d,t$ are coprime positive integers prime to $6p$. By
\eqref{eq:div} we have
\[
 b(pd,pt)=f(p^2dt)+f(dt).
\]
The second term has lost the multiplier $p^2$. We need the
multipliers in $F$ to occur together in every surviving sum,
with all others cancelling in pairs. We achieve this by combining
identities in both indices before summing over the square roots.

\subsection{Hecke operators in the two variables}
For every positive integer $a$ prime to six, define $T_a$ on
series over $\F$ by
\begin{equation}\label{eq:Tm}
 [q^n]T_a G\coloneqq\sum_{e\mid(a,n)}[q^{an/e^2}]G .
\end{equation}
It carries grade $h$ to grade $ah$, since the squares of $a$ and
$e$ are congruent to $1$ modulo $24$. We also use the formal
algebra over $\F$ with basis the symbols $T_a$ and multiplication
\begin{equation}\label{eq:heckeprod}
 T_aT_c=\sum_{e\mid(a,c)}T_{ac/e^2}.
\end{equation}
This is the polynomial algebra in the $T_p$ for primes $p>3$.
Indeed, we can generate the prime powers by the recurrence
$T_{p^{r+1}}=T_pT_{p^r}+T_{p^{r-1}}$ for $r\ge1$, with $T_1=1$,
and multiply over distinct primes. These polynomials are monic
in their respective variables. Induction on the smaller exponent
gives \eqref{eq:heckeprod} for prime powers, hence in general.
To check the recurrence for the operators in \eqref{eq:Tm}, put
$U_pG\coloneqq\sum_n([q^{pn}]G)q^n$ and $V_pG\coloneqq G(q^p)$.
The divisor sum in \eqref{eq:Tm} gives
\[
 T_{p^r}=\sum_{i=0}^r V_p^i U_p^{r-i},\qquad U_pV_p=1 .
\]
For $r\ge1$, multiplying on the left by $U_p+V_p$ gives
$T_{p^{r+1}}+T_{p^{r-1}}$.
Multiplicativity at coprime indices follows by separating the
divisors in \eqref{eq:Tm}.

View \(M_L\) as the matrix of coefficients of the tensor
\(\sum_{0<j<L} C^j\otimes C^{L-j}\). In \(T_a\otimes T_c\), the
operators act on the row and column indices, respectively. When
\(d\) is prime to \(a\) and \(s\) is prime to \(c\), the entry at
\((d,s)\) of \((T_a\otimes T_c)M_L\) is \(M_L(ad,cs)\).

Let $\mathcal S_M$ consist of all positive integers whose prime
divisors divide $M$. In particular, it contains $1$. Put
\[
 Z_p\coloneqq T_p^2=T_{p^2}+1,\qquad
 \mathcal A_F\coloneqq\sum_{b\in F}T_b .
\]
The operator $\mathcal A_F$ introduces the desired multipliers.
To cancel the extra terms at each $p\mid M$, we apply $Z_p$ to the
row and to the column separately and add the two results. Define
the coefficients $w_{a,c}$ and the set of shifts $\mathcal J_F$ by
\begin{align}
 \mathcal W_F&\coloneqq\prod_{p\mid M}(Z_p\otimes1+1\otimes Z_p)
        (\mathcal A_F\otimes\mathcal A_F)
        =\sum_{a,c}w_{a,c}T_a\otimes T_c,\label{eq:primtensor}\\
 \mathcal J_F&\coloneqq
 \left\{j\in\mathcal S_M:M\mid j,\quad
       \sum_{h\mid M}\one_{j/h^2\in F}\equiv1\pmod2\right\}.\label{eq:primj}
\end{align}
The array $(w_{a,c})$ is symmetric and has zero diagonal. Indeed,
on a symmetric array the two summands of each factor
$Z_p\otimes1+1\otimes Z_p$ give identical diagonal entries, and
$M$ has at least one prime divisor. All indices in the support
and all members of $\mathcal J_F$ have grade $g$. The largest
member of $\mathcal J_F$ is $J\coloneqq M^2\max F$. The largest pair
in the support in lexicographic order is $(J,\max F)$, obtained
uniquely by increasing each prime exponent on the first side.
In particular $\mathcal W_F$ is nonzero as a formal tensor.

For example, the comparison of $p(k)$ and $p(25k-1)$ corresponds
to $F=\{1,25\}$. Take $M=5$ and $\sigma_5=-1$. The identity
$T_{25}+1=T_5^2$ gives $\mathcal A_F=Z_5$, whence we obtain
\[
 \mathcal W_F=Z_5^2\otimes Z_5+Z_5\otimes Z_5^2,\qquad
 \mathcal J_F=\{625\}.
\]
In \eqref{eq:primj} the condition $M\mid j$ rules out $1$.
The index $25$ occurs once as $25\cdot1^2$ and once as $1\cdot5^2$,
so it cancels. The single shift $625$ will give both multipliers
$1$ and $25$ in every $\Delta_F$.

\subsection{The two identities for a finite sum}
Set
\[
 \mathcal R_{F,L}(d,s)\coloneqq\sum_{a,c}w_{a,c}M_L(ad,cs).
\]
When $ds$ is prime to $M$, this is the $(d,s)$ entry of
$\mathcal W_F M_L$, since $a,c$ are supported on the primes of $M$.

\begin{theorem}\label{th:primshift}
Suppose that $d,s$ are positive integers prime to $6M$ and that
$\chi_p(d)$ and $\chi_p(s)$ both equal $\sigma_p$ for every
$p\mid M$. For every power of four $L$ we have
\begin{align}
 \mathcal R_{F,L}(d,s)
 &=\sum_{j\in\mathcal J_F}
   \sum_{\substack{u\in\U,\ (u,M)=1\\Lu^2<js}}
             H_F(d,js-Lu^2) \notag\\
 &\quad+\sum_{j\in\mathcal J_F}
   \sum_{\substack{v\in\U,\ (v,M)=1\\Lv^2<jd}}
             H_F(s,jd-Lv^2).
 \label{eq:primshift}
\end{align}
For $\ell,s$ satisfying the same hypotheses as $d,s$ and any
power of four $B$ we have
\begin{align}
 \sum_{j\in\mathcal J_F}
  \sum_{\substack{Bt+u^2=js,\ t>0\\u\in\U,\ (u,M)=1}}
  H_F(\ell,t)
 &=\sum_{j\in\mathcal J_F}
  \sum_{\substack{v\in\U,\ (v,M)=1\\v^2<jB\ell}}
  H_F(s,jB\ell-v^2).
 \label{eq:primdil}
\end{align}
Every argument $n$ of $\Delta_F$ in the two formulas is prime to
$M$ and satisfies $\chi_p(-n)=\sigma_p$ for all $p\mid M$.
Whenever $\Delta_F(n)$ is nonzero, $n$ is also congruent to
$-g$ modulo $24$.
\end{theorem}

The two identities have distinct uses. In \eqref{eq:primshift},
a nonzero entry on the left forces at least one of the prescribed
partition sums to be odd. In \eqref{eq:primdil}, isolating one
nonzero summand on the left forces a nonzero summand on the right.

\subsection{Grouping the roots}
We first include the pole in the calculation, so that we can
treat every root of the first sum in the same way. In
\eqref{eq:shift} with indices $ad,cs$ and shift $L$, allow all
$y\in\U$ in the first sum. The newly included terms
$b(ad,cs-Ly^2)$ sum to $\gamma_L(ad,cs)$ by the definition at
nonpositive indices. Thus the two sums now give $M_L(ad,cs)$
exactly. In the second sum we still keep only the positive differences.

Multiply this identity by $w_{a,c}$ and sum over $a,c$. Two roots
$y$ attached to different column multipliers $c$ can give the
same ratio $y^2/c$. To collect all such terms, remove the largest
square dividing both $y^2$ and $c$. For a nonzero difference
$cs-Ly^2$ put
\[
 h\coloneqq\prod_{p\mid M}p^{\min(v_p(y),\lfloor v_p(c)/2\rfloor)},
 \qquad j\coloneqq c/h^2,\qquad u\coloneqq y/h,\qquad
 m\coloneqq js-Lu^2 .
\]
Then we have $cs-Ly^2=h^2m$. At each prime $p\mid M$, divisibility
of $j$ by $p^2$ forces $u$ to be a unit at $p$. Conversely,
given $j,u$ satisfying this condition, each $c=jh^2$ in
$\mathcal S_M$ gives exactly one root $y=hu$ with this reduction.

We separate the divisors supported on the primes of $M$ from the
others. Write $m=zm_0$, where $z>0$ is the part of $|m|$ supported
on these primes. Since $d$ is prime to $M$, \eqref{eq:div} gives
\[
 b(ad,h^2m)=\sum_{e_0\mid(d,m_0)}
         \sum_{e_1\mid(a,h^2z)}
           f\left(\frac{ah^2z}{e_1^2}\frac{d m_0}{e_0^2}\right).
\]
For fixed $e_0$ the inner sum evaluates $T_aT_{h^2z}$ under the
linear map $T_k\mapsto f(kd m_0/e_0^2)$. Define a linear operator by
\[
 L_{j,z}(T_c)\coloneqq
 \begin{cases}T_{h^2z}&\text{if }c=jh^2,\\0&\text{otherwise}.\end{cases}
\]
Denote multiplication of the tensor factors by $\mu_\times$.
Summing over the group $j,u$, that is, over all $a$ and all
$c=jh^2$, we must therefore evaluate the element
\[
 \mu_\times(1\otimes L_{j,z})\mathcal W_F
      =\sum_{a,h}w_{a,jh^2}\,T_aT_{h^2z}
\]
under the same linear map. We shall prove the identity
\begin{equation}\label{eq:primcoeff}
 \mu_\times(1\otimes L_{j,z})\mathcal W_F
    =\one_{j\in\mathcal J_F}\one_{(u,M)=1}\,\mathcal A_F ,
\end{equation}
and show that $z$ equals one whenever the right side is nonzero.
Thus for each $e_0$ the contributions in this group either cancel
or give exactly $\Delta_F(d m_0/e_0^2)$.

\subsection{Cancellation at a prime}
Fix a prime $p\mid M$. Let $Z$ denote multiplication by $Z_p$.
For any linear map $D$ on the formal algebra we have
\[
 \mu_\times(1\otimes D)(Z\otimes1+1\otimes Z)
   =\mu_\times\bigl(1\otimes(ZD+DZ)\bigr).
\]
Thus the two ways of applying $Z_p$ cancel wherever $Z$ commutes
with $D$. We apply this observation to the local part of $L_{j,z}$.

Write $E_i\coloneqq T_{p^i}$ for $i\ge0$ and
$E_i\coloneqq0$ otherwise. Let $t\coloneqq v_p(j)$ and
$\lambda_p\coloneqq v_p(z)$. The local part $D$ of $L_{j,z}$
sends $E_i$ to $E_{i-t+\lambda_p}$ for $i\ge t$ of the same parity
as $t$, and to zero otherwise. The rule
\[
 ZE_i=E_{i+2}+E_{i-2}+\one_{i=0}E_0\qquad(i\ge0)
\]
gives the following table of the possible cases.
\[
\begin{array}{c|c|l}
 t&\lambda_p&(ZD+DZ)E_i\\ \hline
 t\ge2&0&(\one_{i=t}+\one_{i=t-2})E_0\\
 1&0&\one_{i=1}E_0\\
 1&1&0\\
 0&0&0\\
 0&\ge1&\one_{i=0}(E_{\lambda_p}+E_{\lambda_p-2})
\end{array}
\]
When $t\ge2$, $u$ is a unit at $p$, so $\lambda_p$ vanishes.
The two shifts of the index by $2$ commute with
$D$ except at the lower boundary. At $i=t-2$ the upward shift
reaches $E_t$, and at $i=t$ the image $DE_t=E_0$ contributes the
extra $E_0$ in $ZE_0$. For $t=1$ and $p\mid u$ we have
$\lambda_p=1$ exactly, since $s$ is a unit. Here $D$ is the projection
onto odd indices and commutes with $Z$. If instead $t=1$ and
$p\nmid u$, the same boundary calculation as in the first line
applies, but the index $t-2$ is absent. At $t=0$ the projection
onto even indices is followed by the shift by $\lambda_p$, giving
the last two lines.

The elements involved lie in the tensor product of the algebras
$\F[T_p]$ with $p\mid M$, on which $L_{j,z}$ acts as the tensor
product of its local parts. Applying the identity at the beginning
of this subsection at each prime in turn, we find that the left side of
\eqref{eq:primcoeff} equals $\mathcal A_F$ times the result of applying
the product of the local operators in the table to $\mathcal A_F$.
We can now see the role of the sign condition \eqref{eq:primsign}.
If $T_b$ in $\mathcal A_F$ survives every factor, then at each
$p\mid M$ the difference $v_p(j)-v_p(b)$ is either zero or two.
Thus we have $j=b(h')^2$ for some $h'\mid M$. If the last line
occurs at $p$, then $p$ divides neither $j$ nor $bh'$.
By \eqref{eq:primsign} we have
$\chi_p(js)=\chi_p(b)\sigma_p=-1$. Yet $js$ is congruent to $Lu^2$
modulo $p$, and $L$ is a square. Thus only the first two lines
can contribute. They force $M\mid j$, $(u,M)=1$ and $z=1$.
Conversely under these conditions they give $1$ for each
$b\in F$ with $j/b=(h')^2$, $h'\mid M$. Their sum gives precisely
the parity in \eqref{eq:primj}, proving \eqref{eq:primcoeff}.

\begin{proof}[Proof of Theorem~\ref{th:primshift}]
Evaluating \eqref{eq:primcoeff} and summing over $e_0$ leaves
$H_F(d,js-Lu^2)$ for the indicated $j,u$. This calculation applies
also for negative $m$. Only finitely many terms are nonzero,
since each original list has at most one nonzero polar term
and only finitely many $a,c$ occur. A nonzero term for $m<0$ requires
$1\in F$ and $d=-m$, since $-1$ is the only negative index at
which $f$ is nonzero. For every $p\mid M$, the congruence
$-m\equiv Lu^2\pmod p$ gives $\chi_p(-m)=1$, whereas
\eqref{eq:primsign} forces $\chi_p(d)=\sigma_p=-1$.
The integer $M$ has at least one prime factor. Thus no polar term survives.
Applying the same grouping to the second list by symmetry proves
\eqref{eq:primshift}.

For \eqref{eq:primdil}, start with $L=1$ and indices $Ba\ell,cs$,
so the right side vanishes after incorporating the pole.
In the first list apply Frobenius before the divisor formula.
Since $h$ is odd, $b(Ba\ell,h^2m)$ vanishes unless $B$ divides
$m$, in which case it equals $b(a\ell,h^2m/B)$, even at negative
indices. Division by $B$ preserves all the valuations and quadratic
characters at $p\mid M$ used above. Thus the same calculation
leaves the first list in \eqref{eq:primdil} with $t=m/B$.
For the other list replace $s$ in the grouping calculation by
$B\ell$. The local calculation uses only its valuations and
characters at $p\mid M$, where $B$ is a unit square. This gives
the second list.

Finally every surviving difference $m$ is a unit at $p\mid M$
with $\chi_p(-m)=1$, and each $e_0$ is prime to $M$. The claimed
signs follow. The grade restriction follows from the support of
$f$ and $g^2\equiv1\pmod{24}$.
\end{proof}

\section{Nonvanishing with prescribed residues}\label{sec:nonzero}

Could the cancellation in Theorem~\ref{th:primshift} annihilate
the entire matrix $\mathcal W_F M_L$? We show that every fixed
nonzero tensor of the indicated grades leaves a matrix of rank
proportional to $L$, even after imposing congruences on the two
indices. In Section~\ref{sec:seed} we shall need just one nonzero
entry. In Section~\ref{sec:log} the size of the rank will control
how often the coefficient is odd.

\begin{theorem}\label{lem:rank}
Let $\mathcal V\coloneqq\sum_{a,c}v_{a,c}T_a\otimes T_c$ be a fixed
nonzero finite formal tensor over $\F$, with all indices prime to
six. Suppose that all first indices in its support have grade
$h_1$ and all second indices have grade $h_2$. Let $M\ge1$ be
prime to six and fix unit classes
$r_0,s_0$ modulo $M$. For all sufficiently large powers of four
$L$, the matrix of $\mathcal V M_L$ has rank $\gg L$ on the rows
and columns given by
\[
 \begin{array}{ll}
  d\equiv5h_1\pmod{24}, & d\equiv r_0\pmod M,\\
  s\equiv11h_2\pmod{24},& s\equiv s_0\pmod M,
 \end{array}
 \qquad 1\le d,s\le 2L .
\]
The implied constant may depend on all the fixed data.
\end{theorem}

\begin{proof}
Since we work over $\F$, it suffices to find a set of columns
of the required size such that every nonempty subset has nonzero
sum. The vanishing of $M_L(r,s)$ for $r+s<L$ will let us isolate
the largest first index of the tensor. To detect an odd entry in
the sum of the chosen columns we shall compare the expansions of
a modular function at $\infty$ and $0$.

Let $D$ be the largest first index in the support and put
$E\coloneqq\{c:v_{D,c}=1\}$. Choose a prime $\ell>|E|$ prime to
$6M$ and all indices in the tensor. For a small fixed $\epsilon>0$
take the permitted columns in $[\epsilon L,2\epsilon L]$ with
$s\equiv1\pmod\ell$ and $s$ coprime to every second index. There
are $\gg\epsilon L$ such columns by the Chinese remainder theorem.
The numbers $cs$ for $c\in E$ and these $s$ are all distinct. In
fact the part supported on primes dividing the second indices is
exactly $c$.

Fix a nonempty subset $\mathcal I$ of the chosen columns.
Put $m\coloneqq DM\ell$ and choose a class $b_0$ modulo $m$ with
\[
 b_0\equiv D r_0-L\pmod{DM},\qquad
 b_0\not\equiv-c\pmod\ell\quad(c\in E).
\]
The first condition will give a row of the form $(L+t)/D$ with
the required residue modulo $M$. The second will remove the
poles at infinity. We shall find a positive integer $t$ satisfying
\begin{equation}\label{eq:rankwitness}
 t\equiv b_0\pmod m,\qquad t\ll\epsilon L,\qquad
              \sum_{s\in\mathcal I}\sum_{c\in E} b(cs,t)=1 .
\end{equation}
The constant in the middle bound is independent of $\epsilon$
and $\mathcal I$.

Use the functions $F_n(H_9)$ of Lemma~\ref{lem:coeff} and put
\[
 F^*(z)\coloneqq\sum_{s\in\mathcal I}\sum_{c\in E}F_{cs}(H_9(z)),
 \qquad G(z)\coloneqq\frac1m\sum_{j=0}^{m-1}
                      \zeta_m^{-b_0j}F^*(z+j/m).
\]
Then $G$ is a modular function on $\Gamma_1(N)$ for
$N\coloneqq9m^2$. Indeed, conjugating
$\left(\begin{smallmatrix}A&B\\ C'&D'\end{smallmatrix}\right)
\in\Gamma_1(N)$ by translation by $r\coloneqq j/m$ leaves
the lower left entry $C'$ unchanged and gives upper right entry
$B+(D'-A)r-C'r^2$. This and both diagonal entries are integers,
so the conjugate lies in $\Gamma_0(9)$. At infinity, $G$ retains
exactly the coefficients of $F^*$ with indices $b_0$ modulo $m$.
They are integers. Our choice of $b_0$ excludes every polar
index $-cs$, since $-cs$ is congruent to $-c$ modulo $\ell$.
There is no constant term.

At the cusp $0$ a pole survives. Write $j/m=u/v$ in lowest
terms, with $v>0$. As $3$ does not divide $v$, we can choose
integers $A_0,B_0$ with $A_0v-9B_0u=1$.
Applying the inverse of
$\left(\begin{smallmatrix}A_0&u\\9B_0&v\end{smallmatrix}\right)$
and then the Fricke involution gives
\[
 H_9(u/v-1/z)
 = H_9\left(\frac{-v^2}{z+9B_0v}\right)
 = H_9\left(\frac{z+9B_0v}{9v^2}\right).
\]
Write $n_*\coloneqq\max_{s\in\mathcal I,\,c\in E}cs$.
The leading term of $G(-1/z)$ is $m^{-1}q^{-n_*/9}$. Indeed,
only one product $cs$ attains $n_*$. Every nonzero translation
has denominator $v>1$, reducing the pole order by a factor of $v^2$.

We use this pole to prove that some coefficient of $G$ at
infinity is odd. Put $\Delta(z)\coloneqq\eta(z)^{24}$.
Choose $J_0\ge1$ so that
$\Delta^{J_0}H_9(z+j/m)$ is holomorphic at all cusps for every $j$.
Such a $J_0$ depends only on $m$, since $\Delta$ vanishes at every
cusp. Thus $G_0\coloneqq\Delta^{J_0n_*}G$ is a holomorphic modular
form of weight $12J_0n_*$ on $\Gamma_1(N)$.
If the coefficients of $G$ at infinity were all even, those of
$G_0/2$ there would be integers. By the $q$-expansion principle
\cite[Theorem~12.3.4 and Remark~12.3.5]{DI}, its expansion at zero
would have coefficients in $\mathbb Z[1/N,\zeta_N]$. But applying
the weight-$12J_0n_*$ slash operator for
$\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$
gives the leading term
\[
             \frac{1}{2m}q^{J_0 n_*-n_*/9},
\]
since $\Delta$ has level one. The denominator $2m$ contradicts
integrality at $2$, since $N$ is odd.
Hence $G$ and also $G_0$ have nonzero reductions modulo two.
Sturm's bound \cite{Sturm} puts the first odd coefficient of $G_0$
at an index at most $J_0n_*[\mathrm{SL}_2(\mathbb Z):\Gamma_1(N)]$.
The first odd coefficient of $G$ occurs no later, since $\Delta$
has leading term $q$. The bound $n_*\ll\epsilon L$ and reduction
of $F_{cs}(H_9)$ modulo two now give \eqref{eq:rankwitness}.

It remains to verify that the sum in \eqref{eq:rankwitness} is
the desired sum of entries in one row. Since $cs$ has grade $11$
for each $c\in E$, the integer $t$ has grade $-11$. Every power of
four $L\ge16$ has grade $16$, so $L+t$ has grade $5$. Our choice
of $b_0$ makes $d\coloneqq (L+t)/D$ an integer congruent to $r_0$
modulo $M$. Since $D$ has grade $h_1$ and is its own inverse modulo
$24$, the row $d$ has grade $5h_1$. Taking $\epsilon$ sufficiently
small ensures $d\le2L$.
In \eqref{eq:Tm} the column contributes only $cs$, by the choice of
$s$. For every pair in the support and $e\mid(a,d)$, except when
$a=D$ and $e=1$, we have
\[
 \frac{ad}{e^2}+cs
    =\frac{a}{De^2}(L+t)+cs<L
\]
for sufficiently small fixed $\epsilon$. Indeed, the fraction
$a/(De^2)$ is bounded away from one in these cases. Since $C^j$
has leading term $q^j$, the entry $M_L(r,s')$ vanishes for
$r+s'<L$. Thus only the terms with $a=D$ and $e=1$
remain. For these terms we have $cs<L$ and
\[
 M_L(L+t,cs)=[q^{L+t}]C^LP_{cs}(\mathcal K)=b(cs,t).
\]
The first equality follows from \eqref{eq:fabercoeff}. The second
uses $C^L=q^L+O(q^{25L})$ and $L+t+cs<25L$. Thus the sum over
$\mathcal I$ in row $d$ is one. Over $\F$ this proves independence
of all the chosen columns.
\end{proof}

\section{Fixed Hecke operators and the supply of coefficients}\label{sec:seed}
Theorem~\ref{lem:rank} gives a nonzero entry of a matrix of
eta coefficients. How can we use one such entry to find many
partition sums of odd parity? The key is that distinct primes
can induce the same Hecke operator on a fixed finite space.
We first vary the primes while keeping the entry equal to one.
We then use \eqref{eq:primshift} to locate nonzero entries in
the rows of $H_F$ that we wish to dilate.

In this section we also allow \(F=\{1\}\) and \(M=1\), with
\(g=K=1\) and no local conditions. In this case put
\[
 \mathcal W_F\coloneqq 1\otimes1,\quad \mathcal J_F\coloneqq\{1\},
 \quad H_F(d,t)\coloneqq b(d,t),\quad \mathcal R_{F,L}\coloneqq M_L.
\]
For these data we use \eqref{eq:shift} and must retain the polar term
\(\gamma_L(d,s)\). We shall need this case in
Section~\ref{sec:grid} for the ordinary partition function.

\subsection{Two families of primes}
We shall vary one prime in each index to count odd sums, and a
second prime in each index to locate these sums in specified rows.
Choose a prime $\alpha\equiv5g\pmod{24}$ with $\alpha\nmid M$.
For each $i\in\{1,2\}$ apply Theorem~\ref{lem:rank} to
\[
             (T_\alpha^i\otimes T_\alpha^i)\mathcal W_F .
\]
This formal tensor is nonzero. The largest pair in lexicographic
order comes from multiplying both indices of the largest pair
of $\mathcal W_F$ by $\alpha^i$, without any divisor reduction.
Both indices in every term have grade $g\alpha^i$ modulo $24$. Take
$r_0=s_0=1$ modulo $M$ in the theorem and fix a sufficiently
large power of four $L$ valid for both applications. For each
$i$ choose $d_i$ and $s_i$ both congruent to $1$ modulo $M$
so that the displayed tensor acting on $M_L$ has entry one at
$(d_i,s_i)$. The prescribed grades give
\[
 d_i\equiv 5g\alpha^i,\qquad s_i\equiv 11g\alpha^i\pmod{24}.
\]

\subsection{Varying the primes without changing the coefficient}
By Monsky \cite[Theorem 2.17]{Monsky}, the space spanned by $C^j$
with $0<j<L$ and $(j,6)=1$ is stable under $T_p$ for primes $p>3$.
Here $C$ is Monsky's $D$. The operators on this space are determined
by Frobenius in a finite Galois extension unramified outside $2,3$.
Indeed, Charlton, Mauth and Medvedovsky
\cite[\S6.1(viii)--(ix)]{CMM} show that these powers belong to
their space $K(9)$ and give a continuous Galois pseudorepresentation
$t_9$ with $t_9(\Frob_p)=T_p$ for all primes $p>3$.
Its restriction to the finite stable space therefore factors
through a finite Galois group. To see why this space suffices,
observe that at the chosen pair $(d_i,s_i)$ only the terms
\[
       \sum_{\substack{0<j<L\\j\equiv5\ (24)}}C^j\otimes C^{L-j}
\]
of $M_L$ contribute. Indeed, the operators multiply each grade by
$g\alpha^i$, which is its own inverse modulo $24$. Thus the two
original grades must be $5$ and $11$, respectively, in agreement
with $L\equiv16\pmod{24}$.

Include the cyclotomic character modulo $24$ in this fixed extension.
We may independently prescribe the residue class modulo $M$,
since every nontrivial subfield of $\mathbb Q(\zeta_M)$ ramifies
at a prime of $M$, whereas the fixed extension is unramified
at all these primes. Among the primes in the Frobenius class of
$\alpha$ in the fixed extension, let $\mathcal P$ consist of those
$\ell$ satisfying $\chi_p(\ell)=\sigma_p$ for every $p\mid M$, and
let $\mathcal Q$ consist of those $r$ satisfying $\chi_p(r)=1$ for
every $p\mid M$. By the Chebotarev density theorem
\cite{Chebotarev,LO}, both sets have $\asymp V/\log V$ members
in $[V,2V]$ for large $V$. All these primes have grade $5g$
and act as $T_\alpha$.

We can now replace each occurrence of $T_\alpha$ independently
by an operator at a prime in one of these sets. For sufficiently large primes we obtain
\begin{align}
 \mathcal R_{F,L}(d_1\ell,s_1\ell')&=1
                      &&(\ell,\ell'\in\mathcal P),\label{eq:firstseed}\\
 \mathcal R_{F,L}(d_2\ell r,s_2\ell'r')&=1
            &&(\ell,\ell'\in\mathcal P,\ r,r'\in\mathcal Q),
                       \label{eq:secondseed}
\end{align}
where in the second line we require $\ell\ne r$ and $\ell'\ne r'$.
Indeed, the Hecke operators commute, and at an index coprime to
the new prime the corresponding operator simply multiplies the
index by that prime. For instance, taking the coefficient at $d_2$
after applying $T_\ell T_r$ extracts the original coefficient at
$d_2\ell r$, since $\ell$ and $r$ are distinct and neither divides
$d_2$. For $M>1$ the factors $\ell,\ell'$ supply
the signs required by Theorem~\ref{th:primshift}. The extra primes
$r,r'$ preserve those signs and will let us control the common
divisors in \eqref{eq:primshift}.

\subsection{Counting the entries of a row}\label{sec:inputs}

Fix $1/4<x<1/2$. In terms of a large parameter $Z$ set
\[
       P\coloneqq Z^x,\qquad S\coloneqq \frac{Z}{4KP},\qquad
       \mathcal L\coloneqq \mathcal P\cap[P,2P].
\]
Write
\begin{align*}
 \mathcal T&\coloneqq \{t>0:t\equiv19\pmod{24},\
                    \chi_p(-t)=1\text{ for all }p\mid M\},\\
 B_\ell(U)&\coloneqq \#\{t\in\mathcal T:t\le U,\ H_F(\ell,t)=1\}.
\end{align*}
We call an index $t\in\mathcal T$ with $H_F(\ell,t)=1$ an
\emph{input} in row $\ell$. Thus $B_\ell(U)$ counts inputs up to $U$.
For $\ell\in\mathcal L$, every nonzero entry on the left of
\eqref{eq:primdil} is such an input. Indeed, the congruences $g\ell\equiv5$ and
$g\ell t\equiv-1\pmod{24}$ force $t$ to have grade $19$.
For $p\mid M$, the congruence $Bt\equiv-u^2\pmod p$ gives
the required sign. For $M=1$ only the grade matters, and this
follows from the support of $b$.

For restricted data, a small value of $H(Z)$ bounds the total
number of inputs up to $S$. More precisely, we have
\begin{equation}\label{eq:upperfixed}
                \sum_{\ell\in\mathcal L}B_\ell(S)\ll H(Z)+S .
\end{equation}
For $\ell\nmid t$ we have $H_F(\ell,t)=\Delta_F(\ell t)$.
The argument $\ell t$ has the required grade and signs and is
at most $Z/K$.
It has only $O_x(1)$ prime divisors of size at least $P$, so
\eqref{eq:major} bounds the contribution of these inputs by
$O(H(Z))$. The multiples of $\ell$ contribute at most
$\sum_{\ell\in\mathcal L} S/\ell\ll S$.

Our lower estimate concerns \emph{every} subset containing a
fixed positive proportion of the primes in $\mathcal L$.
Consequently it will remain available after we discard the rows
for which the upper estimate is poor.

\begin{lemma}\label{lem:manyinputs}
For fixed $\kappa>0$ and $C_2>0$, uniformly for
$(\log Z)^{-C_2}\le\delta\le1$ and subsets
$\mathcal A\subseteq\mathcal L$ of size $I\ge\kappa P/\log Z$,
we have
\[
        \sum_{\ell\in\mathcal A}B_\ell(\delta S)
               \gg \delta^{3/4} Z^{3/4}/(\log Z)^4 .
\]
\end{lemma}
\begin{proof}
We choose the auxiliary prime on each side of \eqref{eq:secondseed}
so that it divides every input obtained from that side. We shall
then be able to recover this prime from an input in boundedly
many ways.
Set $Q\coloneqq c_0\sqrt{\delta Z}/P$ with $c_0>0$ a sufficiently
small constant. Thus each product of a row prime and an auxiliary
prime has size comparable to \(\sqrt{\delta Z}\). In
\eqref{eq:secondseed} take
$d\coloneqq d_2\ell r$ and $s\coloneqq s_2\ell'r'$ with
$\ell,\ell'\in\mathcal A$ and distinct $r,r'\in\mathcal Q\cap[Q,2Q]$.
We require
\[
                \leg{js}{r}=\leg{jd}{r'}=-1
                     \qquad(j\in\mathcal J_F).
\]
These conditions ensure that $r$ divides none of the differences
$js-Lu^2$ and that $r'$ divides none of the differences $jd-Lv^2$.
Although there may be many $j$, they all have the same Legendre
symbol modulo $r$. Indeed, $r$ is a square at every prime dividing
$j$, and all $j$ agree modulo four. The assertion follows from
quadratic reciprocity, as does its analogue for $r'$. Thus for
given $r,r'$ we need only one sign on $\ell'$ modulo $r$ and one
on $\ell$ modulo $r'$.

The set $\mathcal A$ is arbitrary, so we cannot assume that
its primes are equidistributed in residue classes. Instead we
average over the auxiliary primes. For complex weights $\epsilon_r$
of absolute value at most one supported on these primes,
Cauchy--Schwarz gives
\[
 \left|\sum_{\ell\in\mathcal A}\sum_r\epsilon_r\leg{\ell}r\right|^2
 \le I\sum_{n\le2P}\left|\sum_r\epsilon_r\leg n r\right|^2
       \ll I(PQ+Q^3\log Q).
\]
The diagonal contributes $O(PQ)$. Off the diagonal the product
of two Legendre symbols is a primitive character modulo the
product of two distinct primes. The P\'olya--Vinogradov inequality
\cite[Theorem~12.5]{IK} bounds each such sum by $O(Q\log Q)$.
The square root of the bound is $o(IQ/\log Z)$ since both $Q$ and $P/Q$
grow at least as fixed positive powers of $Z$. Choose each
$\epsilon_r$ to be the sign of $\sum_{\ell\in\mathcal A}\leg{\ell}r$.
The sum of the absolute values is then $o(IQ/\log Z)$, so all
but $o(Q/\log Z)$ auxiliary primes allow at least $I/4$ choices
of each sign.

This supplies $\gg\delta Z/(\log Z)^4$ ordered pairs $(d,s)$.
Indeed, the two auxiliary primes have $\gg(Q/\log Z)^2$
admissible ordered choices, and each choice permits $\gg I^2$
pairs of row primes. The factorizations are unique after division
by the fixed factors since $P>2Q$.

For $M=1$ our sign restriction also removes the polar term.
Indeed, an equality $d+s=Lw^2$ would force $s$ to be a square
or zero modulo $r$, contrary to the sign prescribed for $j=1$.
Thus \eqref{eq:primshift}, or \eqref{eq:shift} when $M=1$, has
a summand equal to one. If it occurs on the first list, put
$w\coloneqq js-Lu^2$. Since $r$ does not divide $w$, expanding
the divisor sum gives
\[
       H_F(d_2\ell r,w)=
          \sum_{e\mid(d_2,w)} H_F(\ell,d_2 r w/e^2).
\]
Indeed, a divisor of $(d_2\ell r,w)$ is uniquely the product of
a divisor $e$ of $(d_2,w)$ and a divisor of $(\ell,w)$, since
$\ell$ is prime to $d_2r$. The latter divisors are exactly those of
$(\ell,d_2rw/e^2)$. Thus the identity also holds when $\ell$
divides $w$. Hence some divisor $e$ gives
a nonzero entry in row $\ell$ at $t\coloneqq d_2rw/e^2$.
Writing $J\coloneqq\max\mathcal J_F$, we have $t\le8d_2s_2JPQ^2$.
The choice $32Kd_2s_2Jc_0^2\le1$ ensures that $t\le\delta S$.
For each prime $p\mid M$, the integer $-w$ is congruent to the
nonzero square $Lu^2$ modulo $p$ because $p$ divides $j$ and
does not divide $u$. Since $d_2$ and $r$ are also squares
modulo $p$, the input $t$ has the required signs. Its grade is
$19$ by the support condition on $H_F(\ell,t)$. The reversed
list gives the same conclusion with $s_2,r',\ell'$ in place of
$d_2,r,\ell$.

Conversely, suppose we know the row $\ell$ and the input $t$
from the first list. The prime $r$ survives as a divisor of $t$,
since $e$ divides the fixed integer $d_2$ and $r$ exceeds $d_2$
for large $Z$. Thus there are $O_x(1)$
choices for $r$, since $Q$ grows at least as a fixed positive power
of $Z$. Once we fix $j,e,r$, the input determines $w$. The root
$u$ then determines $s=(w+Lu^2)/j$, and hence its two variable
prime factors. The bound $s\ll PQ\ll\sqrt{\delta Z}$ leaves
$O((\delta Z)^{1/4})$ possible roots. The same bound holds for the
other list. Dividing the count of pairs by this multiplicity
gives the exponent $1-1/4=3/4$ in the lemma.
\end{proof}

\begin{corollary}\label{cor:crude}
For every fixed family in Theorem~\ref{th:comparison} and for
every choice of data in Theorem~\ref{th:local}, we have
\[
                         H(Z)\gg Z^{3/4}/(\log Z)^4 .
\]
\end{corollary}
\begin{proof}
Use the restricted data furnished by Lemma~\ref{lem:dom} and
apply Lemma~\ref{lem:manyinputs} with $\delta=1$ and
$\mathcal A=\mathcal L$. In \eqref{eq:upperfixed}, the term
$S$ is negligible since $1-x<3/4$.
\end{proof}

This estimate suffices to start the argument for the limiting
exponents. Section~\ref{sec:log} will sharpen the bound valid at
every large argument. Until Section~\ref{sec:grid} we return to
the restricted data with $M>1$.

\section{How scarcity at one argument forces abundance at another}
\label{sec:isol}

A sparse row has an advantage in characteristic two. The fewer
nonzero entries it contains, the easier it is to prevent them from
cancelling one another in \eqref{eq:primdil}. For $U$ near $S$,
each input $t_0\le U/4$ supplies about $\sqrt{BU}$ possible
columns $s$ through the relation $Bt_0+u^2=Js$. Each competing
pair $(j,t')$ can spoil only a few of them. Even an input with
$t'=t_0$ must be considered if the shift $j$ is different.

We choose $B$ so that $\sqrt{BU}$ exceeds the number of
competing pairs by enough to cover the divisor estimates below. If $H(Z)$ is small, then
\eqref{eq:upperfixed} allows us to do this with $B\le P$. Every
column that survives forces a nonzero entry on the opposite side
of the identity. Counting the resulting arguments of $\Delta_F$
gives the following alternative.

\begin{proposition}\label{prop:alternative}
Fix $3/4<\rho<5/6$. For all sufficiently large $Z$, we either have
\[
             H(Z)\ge Z^{\rho-O(1/\log\log Z)}
\]
or we can find $t$ in $[1,2\rho]$ satisfying
\begin{equation}\label{eq:surplusfixed}
      \log_Z H(Z^t)\ge\frac{3t}{4}+\frac{1-\rho}{2}
                                      -O(1/\log\log Z).
\end{equation}
The constants depend on $\rho$ and the fixed comparison data.
\end{proposition}
\begin{proof}
We choose $x\coloneqq\rho-1/2$ so that $Z^\rho/P=\sqrt Z$.
At this choice of $x$, a bound of order $Z^\rho$ in
\eqref{eq:upperfixed} allows at most $\sqrt Z$ inputs per row
on average, up to a logarithmic factor. Put
$\eta\coloneqq C_3/\log\log Z$, with $C_3$ sufficiently large to absorb
fixed powers of the divisor function on arguments $\ll Z^4$.
We use the usual bound $\tau(n)\le\exp(O(\log n/\log\log n))$.
Assume $H(Z)<Z^{\rho-20\eta}$.
Write $k\coloneqq \lceil1/\eta\rceil$ and $U_i\coloneqq S/4^i$ for $0\le i\le k$.
By \eqref{eq:upperfixed} and Lemma~\ref{lem:manyinputs}, all but
$o(|\mathcal L|)$ row primes satisfy
\[
       B_\ell(S)\le Z^{1/2-10\eta},\qquad
       B_\ell(U_k)\ge Z^{3/4-x-\eta}.
\]
The first inequality follows by summing over the exceptional rows
in \eqref{eq:upperfixed} and using $1-x<\rho$. If the second failed
on a fixed positive proportion of rows, their total contribution
would be $O(Z^{3/4-\eta})$, contradicting Lemma~\ref{lem:manyinputs}
since $4^{-k}$ is bounded below by a fixed inverse power of $\log Z$.

\hh{Choosing the dilation.}
We shall use inputs up to $U/4$ and must count competitors all
the way up to $U$. We therefore seek a cutoff at which these counts
are close on the logarithmic scale. In each of the above rows
the $k$ drops of $\log_Z B_\ell(U_i)$ sum to less than $1$.
As $k\eta\ge1$, some drop is at most $\eta$. Group the rows by
the index $i$ of such a drop, from $U_i$ to $U_{i+1}$, and by
the value $h$ obtained by rounding $\log_Z B_\ell(U_i)$ down to
a multiple of $\eta$. There are $O(\eta^{-2})$ groups. Hence
for common $U\coloneqq U_i$ and $h$ we find $\gg\eta^2P/\log Z$
rows satisfying
\begin{equation}\label{eq:plateau}
 Z^{h-\eta}\le B_\ell(U/4)\le B_\ell(U)\le Z^{h+\eta},\qquad
 3/4-x-2\eta\le h\le1/2-10\eta .
\end{equation}
Since $U$ has size $Z^{1-x}$ up to powers of $\log Z$, the
choice $B\asymp Z^{2h-1+x}$ would give about $Z^h$ columns per
input. To leave room for the divisor bound, put
$b\coloneqq 2h-1+x+6\eta$ and take $B$ to be the largest power
of four at most $Z^b$. For large $Z$ this gives
\[
 1/2-x\le b\le x,\qquad 16\le B\le P,\qquad
 W\coloneqq\sqrt{BU}\ge Z^{h+5\eta/2}.
\]

\hh{Separating one input.}
For each $t_0$ counted by $B_\ell(U/4)$, use the largest
shift $J$ in $\mathcal J_F$ and take
\[
          W/3<u<W/2,\qquad s\coloneqq(Bt_0+u^2)/J .
\]
We can choose a single residue class of $u$ modulo $6JM$
such that $u$ is congruent to $1$ modulo six, $s$ is integral,
and $\chi_p(s)$ equals $\sigma_p$ for every $p\mid M$.
Indeed, the input condition makes $-t_0$ a nonzero square
modulo $p$, and $B$ is also a unit square there. Lift a nonzero
square root of $-Bt_0$ modulo $p$ to one modulo $p^{v_p(J)}$. Its $p$ next lifts let $s$ run
through all residues modulo $p$ since $2u$ is a unit there.
Combine the choices by the Chinese remainder theorem.
The grades of $B,t_0,J$ and $u^2$ are $16,19,g$ and $1$,
respectively. Hence $gs$ has grade $17$, so $s$ is prime to six.
This gives $\gg W$ choices.

Using the largest shift ensures that $B_\ell(U)$ counts
every competing input. Indeed, we have $s<BU/(2J)$ and any
competing input satisfies $Bt'\le js\le Js$. A collision with
a different pair $(j,t')$ requires
\[
          ju^2-J(u')^2=B(Jt'-jt_0).
\]
The right side is nonzero, since $t',t_0$ are units at the primes
of $M$ and $j,J$ are supported on them. Equality to zero would
give $j=J$ and $t'=t_0$, then $u'=u$ by positivity.
Each competitor excludes at most $Z^\eta$ choices of $u$.
To see this, multiply the equation by $j$. If $Jj$ is a square,
factor the difference of squares. Otherwise the principal ideal
of $ju+u'\sqrt{Jj}$ in the fixed real quadratic field has prescribed
norm $|Bj(Jt'-jt_0)|\ll BU$. Prime ideal factorization gives
at most $\tau(|Bj(Jt'-jt_0)|)$ such ideals. Generators of one
ideal differ by units. Both real embeddings of a generator of
this form have absolute value $O(W)$, and their product is a
nonzero integer. Thus each absolute value is also $\gg1/W$. The unit theorem
therefore gives $O(\log Z)$ choices. Both bounds are covered by the
choice of $C_3$.

By \eqref{eq:plateau} these exclusions cost $O(Z^{h+2\eta})=o(W)$
choices for each input. The remaining columns in a row are distinct,
even as $t_0$ varies. Each has just one nonzero term on the left
of \eqref{eq:primdil}, so the right side must contain a one.
Multiplying the numbers of rows, inputs and surviving columns
per input, we obtain the lower bound
\begin{equation}\label{eq:forced}
 \#\{(\ell,s)\text{ obtained}\}
     \gg \frac{\eta^2 P}{\log Z}Z^{h-\eta}\sqrt{BU}
     \gg P\sqrt{BS}\,Z^{h-3\eta}.
\end{equation}
Here the loss from $U/S$ is at most a fixed power of $\log Z$.

\hh{Retaining every common divisor.}
A common divisor $e$ reduces the argument of $\Delta_F$ by
a factor of $e^2$. We can afford this reduction because the
proposition allows us to choose the output anywhere in an
interval. Put $v_*\coloneqq 1+2b$ and $X\coloneqq Z^{v_*}$.
Each pair supplies $j,v,e$ with
\[
 m\coloneqq jB\ell-v^2>0,\qquad e\mid(s,m),\qquad
 n\coloneqq sm/e^2,\qquad \Delta_F(n)=1.
\]
The sign assertion of Theorem~\ref{th:primshift} ensures that
$A$ counts the argument $n$. The bounds $s<BS/(2J)$ and $m\le2JBP$
imply $Kn\le X/e^2$ and $e\le\sqrt{X/K}$. For fixed $n,e$, the
ordered factorizations of $n$ determine $s/e$ and $m/e$ in at
most $Z^\eta$ ways.
For each fixed $j$ the congruence $v^2\equiv-m\pmod B$ has at
most four odd root classes since $B$ is a power of two. The bounds
$v\le\sqrt{2JBP}$ and $B\le P$ therefore leave $O(\sqrt{P/B})$
choices for $v$, each fixing $\ell$. Since
$P\sqrt{BS}/\sqrt{P/B}\asymp\sqrt X$, combining \eqref{eq:major}
and \eqref{eq:forced} gives
\[
       \sum_{e\le\sqrt X} H(X/e^2)\gg \sqrt X\, Z^{h-4\eta}.
\]
We must ensure that the sum comes mainly from arguments at
least $Z$. By monotonicity, the scarcity assumption and the trivial
bound $H(Y)\le Y$ for $Y\ge1$, the part with $X/e^2<Z$ is at most
\[
   \sum_{e\ge1}\min\{Z^\rho,X/e^2\}\ll\sqrt X\,Z^{\rho/2},
\]
where we split at $e=\sqrt{X/Z^\rho}$. This is negligible
because \eqref{eq:plateau} gives $h\ge5/4-\rho-2\eta$, and the
condition $\rho<5/6$ is precisely what makes $5/4-\rho$ exceed
$\rho/2$. Bound each remaining term by
$(\sqrt X/e)\max_{Z\le Y\le X}H(Y)/\sqrt Y$. Summing $1/e$ costs
only $O(\log X)$, so for some $1\le t\le v_*\le2\rho$ we obtain
\[
 \log_Z H(Z^t)\ge t/2+h-5\eta
    \ge 3t/4+(1-\rho)/2-8\eta ,
\]
where the last inequality follows by substituting
$h=(v_*+1-2x)/4-3\eta$ and using $v_*\ge t$. This proves the
proposition.
\end{proof}

\section{The limiting exponents and the frequency of large values}\label{sec:frequency}
For brevity write $\lambda_H,\Lambda_H$ for the lower and upper
limits of $\log H(X)/\log X$. By Corollary~\ref{cor:crude}
these are defined and at least $3/4$.
\begin{proof}[Proof of the exponent assertions for comparisons]
Suppose that $\lambda_H$ is less than $R$. Choose
$\lambda_H<\rho<R$ and a sequence of $Z$ tending to infinity
on which the exponent stays below $\rho$ by a fixed amount.
Only the second alternative in Proposition~\ref{prop:alternative}
can hold for large $Z$ in this sequence. Dividing
\eqref{eq:surplusfixed} by $t$, we see that the gain over $3/4$
is smallest at the last possible scale, $t=2\rho$. Thus we obtain
\[
       \Lambda_H\ge\frac34+\frac{1-\rho}{4\rho}
                   =\frac12+\frac{1}{4\rho}.
\]
Let $\rho$ tend down to $\lambda_H$. If $\lambda_H$ is at least
$R$, the assertion already follows since $\Lambda_H$ is at least
$\lambda_H$ and the function $u\mapsto1/2+1/(4u)$ decreases
through its fixed point $R$. This proves the analogue of
\eqref{eq:lim}.
\end{proof}

The frequency assertions rest on a covering argument. Whenever the
exponent is small at \(Z\), the dilation argument gives a large
exponent on an initial part of an interval of later cutoffs, and
we must control the overlaps of these intervals. We first isolate
the measure-theoretic step. Here \(|\cdot|\) denotes Lebesgue measure.

\begin{lemma}\label{lem:cover}
Let \(E\subset\mathbb R\) be a bounded measurable set and let
\(0<\beta\le1\). Suppose that every point \(y\) of a set
\(Y\subseteq\mathbb R\) either belongs to \(E\) or admits some
\(w<y\) with \(|E\cap[w,y]|\ge\beta(y-w)\). Then the outer measure
of \(Y\) is at most \(|E|/\beta\).
\end{lemma}
\begin{proof}
Fix \(0<\beta'<\beta\) and put
\[
   D(y)\coloneqq |E\cap(-\infty,y]|-\beta' y .
\]
Let \(O\) be the set of real \(y\) admitting some \(w<y\) with
\(|E\cap[w,y]|>\beta'(y-w)\). The condition on \(y\) says precisely
that \(D(y)\) exceeds its running minimum
\(m(y)\coloneqq\min_{w\le y}D(w)\). The minimum exists because \(D\)
is continuous and tends to \(+\infty\) at \(-\infty\), as \(E\) is
bounded. Since \(D\) and \(m\) are continuous, \(O\) is open. It is
also bounded. Indeed, below \(E\) we have \(D(y)=-\beta'y\), which
decreases, and on \([\sup E,\infty)\) the function \(D\) decreases
strictly and tends to \(-\infty\), so \(D(y)=m(y)\) for all large \(y\). On each component \((a,b)\) of \(O\) the
running minimum is constant, because it can decrease only at points
where \(D\) attains it. The endpoints do not belong to \(O\), so
\(D(a)=m(a)=m(b)=D(b)\). By the definition of \(D\), we have
\(|E\cap(a,b)|=\beta'(b-a)\). Summing over the components gives
\(|O|\le|E|/\beta'\).

Every point of \(Y\) outside \(E\) belongs to \(O\), since
\(\beta'<\beta\). By one-sided differentiation of
\(y\mapsto|E\cap(-\infty,y]|\), the set \(O\) also contains almost
every point of \(E\). Thus \(Y\) is contained in \(O\) up to a null
set. Let \(\beta'\) increase to \(\beta\).
\end{proof}

We apply this lemma on the scale \(s=\log X\), where a fixed power
of the cutoff becomes a fixed dilation. For a measurable set
\(E\subseteq[e,\infty)\) we write \(|E\cap[e,T]|\) for its measure up
to \(T\).

\begin{proposition}\label{prop:cover}
Let \(1\le\psi<\Psi\) and \(0<\beta\le1\). Let
\(E\subseteq[e,\infty)\) be measurable. Suppose that every
sufficiently large \(s\notin E\) admits some \(u\in[\psi,\Psi]\)
such that either \(u=\Psi\) and \(\Psi s\in E\), or \(u<\Psi\) and
\[
       |E\cap[us,\Psi s]|\ge\beta(\Psi-u)s .
\]
Then \(\liminf_{T\to\infty}|E\cap[e,T]|/T\) is at least
\[
 \max\left\{\frac{\beta}{1+\Psi\beta},\ d_2\right\},\qquad
 d_2\coloneqq\begin{cases}
  \dfrac{\psi\beta-\Psi\beta^2}{\psi-\Psi\beta^2}&\text{if }\Psi\beta\le1,\\[8pt]
  \dfrac{\psi-1}{\psi\Psi-1}&\text{if }\Psi\beta\ge1.
 \end{cases}
\]
\end{proposition}
\begin{proof}
Put \(M(T)\coloneqq|E\cap[e,T]|\), and fix \(L_0\) so large that the
hypothesis holds for every \(s\ge L_0\) outside \(E\). Let
\(T\ge\psi\Psi L_0\). We cover twice.

First let \(Y_1\) consist of the points \(\Psi s\) with
\(s\in[L_0,T/\Psi]\setminus E\). The interval \([us,\Psi s]\) given
by the hypothesis lies in \([L_0,T]\), since \(u\ge\psi\ge1\).
Lemma~\ref{lem:cover} applied to \(E\cap[L_0,T]\) gives
\(|Y_1|\le M(T)/\beta\). The measure of \(Y_1\) is \(\Psi\) times
that of \([L_0,T/\Psi]\setminus E\), which is at least
\(T/\Psi-L_0-M(T/\Psi)\). Rearranging, we obtain
\begin{equation}\label{eq:cover1}
 M(T)\ge\beta T-\Psi\beta\, M(T/\Psi)-O(1).
\end{equation}

Next let \(Y_2\) consist of the points \(\Psi s\) with
\(s\in[T/(\psi\Psi),T/\Psi]\setminus E\). Now the intervals
\([us,\Psi s]\subseteq[\psi s,\Psi s]\) lie in \([T/\Psi,T]\).
Lemma~\ref{lem:cover} applied to \(E\cap[T/\Psi,T]\), whose measure
is \(M(T)-M(T/\Psi)\), gives
\[
 \Psi\Bigl(\frac T\Psi-\frac T{\psi\Psi}-M(T/\Psi)+M(T/(\psi\Psi))\Bigr)
       \le\frac{M(T)-M(T/\Psi)}{\beta}.
\]
Multiplying by \(\beta\) and rearranging, we obtain
\begin{equation}\label{eq:cover2}
 M(T)\ge(1-\Psi\beta)M(T/\Psi)+\beta\Bigl(1-\frac1\psi\Bigr)T
       +\Psi\beta\, M(T/(\psi\Psi)) .
\end{equation}

Let \(\delta\) be the lower limit of \(M(T)/T\), so that
\(0\le\delta\le1\). Inserting \(M(T/\Psi)\le M(T)\) into
\eqref{eq:cover1} gives \((1+\Psi\beta)M(T)\ge\beta T-O(1)\), whence
\(\delta\ge\beta/(1+\Psi\beta)\).

Suppose that \(\Psi\beta\le1\). Adding \(1-\Psi\beta\) times
\eqref{eq:cover1} and \(\Psi\beta\) times \eqref{eq:cover2}, we see
that the terms in \(M(T/\Psi)\) cancel and that
\[
 M(T)\ge\beta\Bigl(1-\frac{\Psi\beta}{\psi}\Bigr)T
        +(\Psi\beta)^2M(T/(\psi\Psi))-O(1).
\]
For every \(\eps>0\) the last term is at least
\((\Psi\beta)^2(\delta-\eps)T/(\psi\Psi)\) for large \(T\). Dividing
by \(T\) and taking the lower limit, we find
\[
 \delta\ge\beta\Bigl(1-\frac{\Psi\beta}{\psi}\Bigr)
          +\frac{\Psi\beta^2}{\psi}\,\delta .
\]
Here \(\Psi\beta^2\le\beta\le1\le\psi\), and the three inequalities
cannot all be equalities, since then \(\Psi\beta=\Psi>\psi=1\). Solving for
\(\delta\) gives \(\delta\ge(\psi\beta-\Psi\beta^2)/(\psi-\Psi\beta^2)\).

Suppose instead that \(\Psi\beta\ge1\). Then \(1-\Psi\beta\le0\), and
\(M(T/\Psi)\le M(T)\) turns \eqref{eq:cover2} into
\[
 \Psi\beta\, M(T)\ge\beta\Bigl(1-\frac1\psi\Bigr)T+\Psi\beta\,M(T/(\psi\Psi)).
\]
Dividing by \(\Psi\beta T\) and arguing as before, we find
\(\delta\ge(1-1/\psi)/\Psi+\delta/(\psi\Psi)\). Since \(\psi\Psi>1\),
this gives \(\delta\ge(\psi-1)/(\psi\Psi-1)\).
\end{proof}

For comparisons whose multipliers have rational squares as
quotients, including the ordinary partition function, we shall use
a lemma from the next section, which does not depend on the present
one. It requires the following property of the shifts.

\begin{lemma}\label{lem:squareclass}
Suppose that the quotient of any two multipliers of the same
comparison in the family is the square of a rational number. Then all members
of the set \(\mathcal J_F\) of shifts for the restricted data of
Lemma~\ref{lem:dom} have the same squarefree part.
\end{lemma}
\begin{proof}
By hypothesis all members of each \(F_i\) have a common squarefree
part. Hence the products \(m_1\cdots m_r\) with \(m_i\in F_i\) all
have the same squarefree part, and so do the members of the set
\(F\) formed in the proof of Lemma~\ref{lem:dom}. Multiplication by
\(q^2\) and by the fixed integer \(D\) of that proof preserves this
property, so all members of the restricted set \(DG\) have a common
squarefree part \(c\). Every \(j\in\mathcal J_F\) has the form
\(bh^2\) with \(b\) in this set, by \eqref{eq:primj}. Thus \(j\)
also has squarefree part \(c\).
\end{proof}

\begin{proof}[Proof of the frequency assertions for comparisons]
We first treat the general case, using only the monotonicity of
\(H\). Take \(\rho=R\) in Proposition~\ref{prop:alternative} and put
\(\alpha\coloneqq R-3/4\). The fixed point identity gives
\(\alpha\varphi=(1-R)/2\), so the right side of \eqref{eq:surplusfixed}
equals \(Rt+\alpha(\varphi-t)\) up to the error term. Take a
sufficiently large \(C\) and put
\[
 E\coloneqq\{s\ge e:\log H(e^s)\ge Rs-Cs/\log s\},
\]
with the convention \(\log 0=-\infty\). Let \(s\) be large and
outside \(E\), and put \(Z\coloneqq e^s\). Then the second
alternative holds and gives \(t\in[1,\varphi]\) with
\[
              \log H(e^{ts})\ge Rts+\alpha(\varphi-t)s-O(s/\log s).
\]
Monotonicity of \(H\) shows that \(ws\in E\) whenever
\(t\le w\le t+\mu(\varphi-t)\), since \(\alpha/R=\mu\) and since
\(Cws/\log(ws)\) exceeds the error term for \(w\ge1\). Thus the
hypothesis of Proposition~\ref{prop:cover} holds with \(\psi=1\),
\(\Psi=\varphi\), \(\beta=\mu\) and \(u=t\). The first bound in that
proposition gives the lower density \(\mu/(1+\varphi\mu)=d_*\)
for \(E\). Under \(X=e^s\), length in \(s\) is logarithmic measure
in \(X\). For the interval assertion, the required argument in
\([Z,Z^\varphi]\) is \(X=Z\) in the first case and \(X=e^{ts}\) in
the second.

Now suppose that the quotients of the multipliers are rational
squares. By Lemma~\ref{lem:squareclass} we may apply
Lemma~\ref{lem:interval}. Fix \(3/4<\rho\le R\), take \(C\ge20C_3\),
and put
\[
 E_\rho\coloneqq\{s\ge e:\log H(e^s)\ge\rho s-Cs/\log s\}.
\]
Let \(s\notin E_\rho\) be large and put \(Z\coloneqq e^s\). Then
\(H(Z)<Z^{\rho-20\eta}\) with \(\eta=C_3/\log s\). Let \(u_0\) be
as in Lemma~\ref{lem:interval}, and put \(u\coloneqq u_0\). For \(w\in[u,2\rho]\) the lemma gives
\(ws\in E_\rho\) whenever \(w/2+g_\rho(u)\ge\rho w\), since
\(Cws/\log(ws)\ge 8C_3s/\log s\) for \(1\le w\le2\) and large \(s\). If \(u=2\rho\) this holds at
\(w=2\rho\), since \(\rho+1/2\ge2\rho^2\) for \(\rho\le R\). If
\(u<2\rho\), it holds for \(u\le w\le w_1\), where
\(w_1\coloneqq g_\rho(u)/(\rho-1/2)\). We have
\[
 \frac{w_1-u}{2\rho-u}
   =\frac{2-2\rho-(4\rho-3)u}{(4\rho-2)(2\rho-u)}
   =\frac{4\rho-3}{4\rho-2}+\frac{2+4\rho-8\rho^2}{(4\rho-2)(2\rho-u)} .
\]
The numerator \(2+4\rho-8\rho^2\) is nonnegative for
\(\rho\le R\), since \(8R^2=4R+2\). The right side is therefore
nondecreasing in \(u\), and at \(u=3-2\rho\), where \(2\rho-u=4\rho-3\),
it equals \((8\rho^2-20\rho+11)/\bigl((4\rho-2)(4\rho-3)\bigr)\).
Thus \(E_\rho\) contains at least the proportion \(\beta_\rho\) of
\([us,2\rho s]\), where \(\beta_\rho\) is defined as in
Theorem~\ref{th:density}, now also for \(\rho=R\).
Proposition~\ref{prop:cover} with \(\psi=3-2\rho\), \(\Psi=2\rho\)
and \(\beta=\beta_\rho\) shows that \(E_\rho\) has lower density at
least \(d(\rho)\), the quantity of Theorem~\ref{th:density}, where we
define \(d(R)\) by the same formula.

At \(\rho=R\) we have \(R^2=R/2+1/4\), so
\(\beta_R=1-R\) and \(2R\beta_R=R-1/2<1\). Moreover,
\((3-2R)\beta_R=7/2-4R\) and \(2R\beta_R^2=R-3/4\). Hence
\[
 d_2(R)=\frac{17/4-5R}{15/4-3R}=\frac{12-5\sqrt5}{12-3\sqrt5}
       =\frac{23-8\sqrt5}{33},
\]
which exceeds \(\beta_R/(1+2R\beta_R)=(1-R)/(R+1/2)=0.1458\ldots\).
This proves the frequency assertion with the constant
\((23-8\sqrt5)/33\).

For fixed \(3/4<\rho<R\), take \(\rho<\rho'\le R\). For large \(s\)
we have \(\rho's-Cs/\log s\ge\rho s\), so the set
\(\{s\ge e:H(e^s)\ge e^{\rho s}\}\) contains \(E_{\rho'}\) apart from
a bounded set. It therefore has lower density at least \(d(\rho')\).
Letting \(\rho'\) decrease to \(\rho\) and using the continuity of
\(d\), we obtain the analogue of Theorem~\ref{th:density}.
\end{proof}

Figure~\ref{fig:interval} compares the two proportions at \(\rho=R\).
At \(w=u\) the excess of the lower bound for \(\log H(e^{ws})\) over
\(Rws\) is \(\alpha(\varphi-u)s\) in both cases. Monotonicity lets it
decrease at rate \(R\), whereas Lemma~\ref{lem:interval} lets it
decrease only at rate \(R-1/2\). Since
\(\alpha/(R-1/2)=1-R\), the second argument keeps more than two and a
half times as large a proportion of the interval.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=12.0cm,y=1.0cm,font=\small]
\pgfmathsetmacro{\gold}{(1+sqrt(5))/4}
\pgfmathsetmacro{\mon}{(\gold-.75)/\gold}
\pgfmathsetmacro{\lin}{(\gold-.75)/(\gold-.5)}
\fill[black!7] (0,2.2)--(\lin,0)--(0,0)--cycle;
\draw[->] (0,0) -- (1.06,0) node[right] {\(w\)};
\draw (0,0) -- (0,2.45);
\draw[very thick,black!80!blue] (0,2.2) -- (\lin,0);
\draw[densely dashed,black!55,thick] (0,2.2) -- (\mon,0);
\draw (1,0) -- (1,-.1) node[below] {\(\varphi\)};
\node[below] at (0,-.1) {\(u\)};
\draw (\mon,0) -- (\mon,-.1) node[below] {\(\mu\)};
\draw (\lin,0) -- (\lin,-.1) node[below] {\(1-R\)};
\node[anchor=west] at (.24,1.15)
 {Monotonicity: proportion \((R-3/4)/R=0.072949\ldots\)};
\node[anchor=west] at (.24,.55)
 {Lemma~\ref{lem:interval}: proportion \((R-3/4)/(R-1/2)=0.190983\ldots\)};
\draw[black!55] (.235,1.15) -- (\mon/2+.005,1.1);
\draw[black!80!blue] (.235,.55) -- (\lin*.75+.005,.55);
\end{tikzpicture}
\caption{The guaranteed excess of \(\log H(e^{ws})/s\) over \(Rw\) for
\(u\le w\le\varphi\), when \(s\) lies outside the set of large values.
The horizontal scale is the proportion of \([u,\varphi]\). The dashed
line uses monotonicity of \(H\) after
Proposition~\ref{prop:alternative}, and the solid line uses
Lemma~\ref{lem:interval}. The lengths are proportions of a single
interval. The densities follow only after the covering argument of
Proposition~\ref{prop:cover}.}\label{fig:interval}
\end{figure}

\begin{proof}[Proof of Theorems~\ref{th:dilation} and~\ref{th:density}]
Take $F=\{1\}$ and no local conditions. Then
$H(24X-1)$ is the smaller count for $1\le n\le X$ and differs
from $N(X)$ by at most one. Since $\log(24X-1)/\log X$ tends to
one and the counts tend to infinity, the lower and upper
exponents are unchanged.

For the interval assertion and the densities one may simply
use $N(X)\ge H(X)$ for $X\ge1$, since each positive argument
$(n+1)/24$ counted by $H(X)$ is at most $X$. The multiplier set
$\{1\}$ satisfies the condition on quotients in
Theorem~\ref{th:comparison}, so this argument also proves
Theorem~\ref{th:density}.
\end{proof}

\section{Dilation at prescribed scales}\label{sec:grid}

In Section~\ref{sec:isol} a common divisor \(e\) could change the
argument from \(X\) to \(X/e^2\). For the mean in Theorem~\ref{th:means}
we want to prescribe a finite list of possible arguments \(Z^v\) in
advance. Each fixed \(v\) then gives a translation by \(\log v\) in
the variable \(t\coloneqq\log\log Z\), and such a translation preserves
long averages. We shall force every common divisor in the second
sum of \eqref{eq:basicdil} to equal one. The way we do this depends
on which parity is scarce. In Section~\ref{sec:interval} the same
sieve lets a single collection of inputs produce arguments at every
cutoff in an interval.

\begin{lemma}\label{lem:grid}
Fix \(3/4<\rho<5/6\) and choose a finite list satisfying
\[
 3-2\rho\le v_1<\cdots<v_m=2\rho.
\]
Put
\[
 g_\rho(v)\coloneqq\frac{v+2-2\rho}{4},\qquad
 h_1\coloneqq\frac54-\rho,\qquad h_i\coloneqq g_\rho(v_{i-1})
 \quad(2\le i\le m).
\]
For any fixed \(\eps,\xi>0\) and all sufficiently large \(Z\), if
\(N_j(Z)\) is less than \(Z^{\rho-\eps}\), then we have
\begin{align}
 N_0(Z^{2\rho})&\gg Z^{\rho+1/2}/(\log Z)^2 &&(j=0),\label{eq:grid-even}\\
 N_1(Z^{v_i})&\ge Z^{v_i/2+h_i-\xi} \quad\text{for some }i &&(j=1).
 \label{eq:grid-odd}
\end{align}
The even assertion holds throughout \(3/4<\rho<1\).
\end{lemma}

With \(v_0\coloneqq3-2\rho\) we have \(h_i=g_\rho(v_{i-1})\) for
every \(i\), since \(g_\rho(3-2\rho)\) equals \(5/4-\rho\). The
exponent in \eqref{eq:grid-odd} should be compared with
\eqref{eq:surplusfixed}, whose main term at \(t=v\) is
\(v/2+g_\rho(v)\). Prescribing the scales in advance therefore
costs \((v_i-v_{i-1})/4\) in the exponent.

Write
\[
 x\coloneqq\rho-1/2,\qquad P\coloneqq Z^x,\qquad
 S\coloneqq Z/(4P).
\]
Take primes \(\ell\equiv5\pmod{24}\) in \([P,2P]\).
For \(U\le S\) put
\[
 E_{\ell,j}(U)\coloneqq
 \#\{1\le t\le U:t\equiv19\pmod{24},\ b(\ell,t)=j\}.
\]
The coefficient \(b(\ell,t)\) vanishes outside this residue class.
The argument of \eqref{eq:upperfixed} gives
\begin{equation}\label{eq:mean-scarcity}
 \sum_\ell E_{\ell,j}(S)\ll N_j(Z)+S.
\end{equation}
Indeed, multiples of \(\ell\) cost \(O(S)\) in total. Otherwise
\eqref{eq:div} gives a partition index \(n\) with
\(24n-1=\ell t\le 2PS=Z/2\). Each such \(24n-1\) has only
\(O_x(1)\) prime divisors of size at least \(P\).

In \eqref{eq:basicdil} take \(B\) a power of four at least \(16\)
and take \(d\equiv17\pmod{24}\). The entries on the second list
are \(b(d,B\ell-v^2)\) for \(v\in\U\) with \(v^2<B\ell\).
Each difference \(B\ell-v^2\) is congruent to \(7\) modulo \(24\).
When \(d\) and \(B\ell-v^2\) are coprime, the divisor formula
\eqref{eq:div} identifies this entry with the parity of
\(p((d(B\ell-v^2)+1)/24)\).

\subsection{Even values}
If even values are scarce, then almost all the entries of the
array \(b(\ell,t)\) with \(t\le S\) in the permitted residue class are ones.
Replacing every entry in this class by one makes the first sum
independent of the row prime \(\ell\).
If all the entries of the second sum were also ones, its parity
would simply be the parity of its length. We exploit the dependence
of this length on \(\ell\).

We first choose \(B\asymp P\) with \(B\le P\) so that each parity
of the length
\[
             L_B(\ell)\coloneqq\#\{v\in\U:v^2<B\ell\}
\]
occurs on \(\gg P/\log P\) row primes. The freedom to choose
among a bounded number of powers of four will suffice.

Fix a large positive integer \(k\), let \(B_0\) be the largest power
of four at most \(P/64^{k-1}\), and put \(B_i\coloneqq64^iB_0\)
for \(0\le i<k\). Counting the two allowed residues modulo six gives
\[
 L_{B_i}(\ell)\equiv1\pmod2
   \quad\Longleftrightarrow\quad
 \{8^i\vartheta(\ell)\}\in(1/6,5/6),\qquad
 \vartheta(y)\coloneqq\sqrt{B_0y}/6.
\]
No prime \(\ell\) gives an endpoint, since \(B_i\ell\) is never
a square.
For any prescribed sequence of \(k\) parities let \(E\subset[0,1)\)
denote the set of possible initial phases. It is a union of \(O_k(1)\)
intervals of total length at most \((3/4)^{k-1}\). To see this, start
with uniform measure and divide the circle into sixths. Restricting to
one parity and applying multiplication by eight preserves constancy
of the density on each sixth. Each sixth maps uniformly to eight
consecutive sixths, counted with multiplicity. At least two give
each parity, so prescribing the next parity retains at most three
quarters of the mass.

For \(1\le m\le P^{1/10}\) we have
\[
 \#\{P\le y\le2P:m\mid y,\ \{\vartheta(y)\}\in E\}
      = |E|P/m+O_k(P^{3/4}).
\]
In fact the second derivative of \(h \vartheta(mw)\) has absolute value
\(\asymp_k hm^2/P\) for \(mw\asymp P\). The second derivative estimate
\cite[Corollary~8.13]{IK} bounds the exponential sum over \(w\) by
\(O_k(\sqrt{hP}+\sqrt P/(m\sqrt h))\). Summing with weights
\(1/h\) up to \(P^{1/4}\) in the Erd\H{o}s--Tur\'an inequality
\cite{ET} gives the stated error.
The linear upper sieve \cite[Lemma~2]{Matomaki}, with level
\(P^{1/10}\), sieving limit \(P^{1/20}\) and local densities \(1/p\),
now bounds the number of primes among these \(y\) for \(m=1\) by
\[
       C |E|P/\log P+O_k(P^{17/20})
\]
with an absolute \(C\), by Mertens' theorem. This also holds for
\(|E|=0\) since no row prime attains an endpoint.
By the prime number theorem in progressions, for fixed sufficiently
large \(k\) this accounts for fewer than half the row primes. If the
minority parity at every \(i\) occurred on fewer than \(1/(2k)\)
of the rows, the majority sequence would occur on more than half.
Thus we can fix a single \(B=B_i\) for which each parity occurs
on at least \(1/(2k)\) of the rows.

Put \(D\coloneqq BS\asymp Z\) and take primes \(d\equiv17\pmod{24}\)
in \([D/2,D]\). Suppose that \(N_0(Z)\) is smaller than
\(cZ^{1/2+x}/(\log Z)^2\), with \(c>0\) sufficiently small.
For large \(Z\) this follows from the hypothesis of Lemma~\ref{lem:grid}
with \(j=0\).
In the first sum of \eqref{eq:basicdil} replace \(b(\ell,t)\) by
\(\one_{t\equiv19\pmod{24}}\). The resulting parity depends only on
\(d\). Keep the columns \(d\) giving its more frequent value, breaking
ties arbitrarily, and take rows with the opposite length parity.
This gives us \(\gg PD/(\log Z)^2\) pairs. The number affected by
the replacement or the polar term is
\[
        O\bigl((N_0(Z)+S+P)\sqrt D\bigr).
\]
Indeed, each exceptional entry counted in \eqref{eq:mean-scarcity}
affects at most \(\sqrt D\) columns, and the polar term affects
\(O(\sqrt D)\) per row. The contribution from \(N_0(Z)\) is
\(O(cPD/(\log Z)^2)\). The terms from \(S\) and \(P\) are negligible
since \(x\) lies strictly between \(1/4\) and \(1/2\). Thus a positive
proportion of the pairs remain. For these the second sum differs
modulo two from the length of its list, so some entry must vanish.
The bounds \(d\ge D/2\asymp Z\) and \(B\ell\ll Z^{2x}\) imply
that \(d\) exceeds every \(B\ell-v^2\) for large \(Z\).
This gives the required coprimality. We obtain
an index \(n\) satisfying
\[
       24n-1=d(B\ell-v^2),\qquad 0<n\le Z^{1+2x},\qquad 2\mid p(n).
\]
Each \(n\) admits \(O(1)\) choices of the large prime factor \(d\).
For each such \(d\) there are at most four odd root classes for
\(v^2\equiv-(24n-1)/d\pmod B\), and we have \(v=O(B)\). Each root
determines \(\ell\). This proves \eqref{eq:grid-even} and, taking
\(\rho=R\), gives the stronger conclusion
\begin{equation}\label{eq:two-even}
    N_0(X)\gg X^R/(\log X)^2
       \qquad\text{for at least one of }X=Z,\ Z^{2R}.
\end{equation}
The two bounds have the same exponent relative to their respective
arguments because \(R+1/2\) equals \(2R^2\).

\subsection{Sieving the columns for odd values}
When the first list consists of zeros and the polar term vanishes,
the identity allows every entry in the second list to vanish as well.
We therefore select an individual nonzero entry
\(b(\ell,t)\) and form \(d=Bt+u^2\).
The variable \(u\) must give a column in which this entry is
isolated. It must also make \(d\) coprime to every positive
\(B\ell-v^2\).

The second requirement is less restrictive than it might appear.
Since \(B\) is a square, a prime \(p\ne2,\ell\) can divide one of
these differences only if \(\ell\) is a square modulo \(p\).
We shall show that, apart from a small exceptional set of pairs
\((\ell,t)\), this restriction gives sieve dimension \(1/2\).
We also exclude all small prime factors of \(d\) so that each
partition index will arise from a bounded number of columns.
We state the sieve also for the restricted data of
Section~\ref{sec:seed}, with the column \((Bt+u^2)/J\) of the proof
of Proposition~\ref{prop:alternative}, since
Section~\ref{sec:interval} requires it.

\begin{lemma}\label{lem:mean-sieve}
Let \(F,M\) be restricted data such that all members of
\(\mathcal J_F\) have the same squarefree part \(c\), or let
\(F=\{1\}\), \(M=K=1\) and \(c=1\) as in Section~\ref{sec:seed}.
Put \(J\coloneqq\max\mathcal J_F\). Fix \(1/4<x<1/3\) and
\(C_4>0\), and let \(P=Z^x\) and \(S\) be as in
Section~\ref{sec:inputs}. Choose \(U\) with
\(S/(\log Z)^{C_4}\le U\le S\), let \(B\) be a power of four with
\(Z^{1/2-x}/4\le B\le Z^x\), and put \(W\coloneqq\sqrt{BU}\).
Consider primes \(\ell\in[P,2P]\) prime to \(6M\) and integers
\(t\equiv19\pmod{24}\) in \([1,U/4]\). Except for
\((\log Z)^{O(1)}\) such primes and, for each remaining prime, at
most \(\sqrt S(\log Z)^{O(1)}\) such integers \(t\), the following
holds. Let \(\kappa\) be a residue class modulo \(6JM\) such that
every \(u\equiv\kappa\) satisfies \(u\equiv1\pmod6\), \(J\mid Bt+u^2\)
and \(\bigl((Bt+u^2)/J,6M\bigr)=1\). Then there are
\(\gg W/(\log Z)^2\) integers \(u\equiv\kappa\pmod{6JM}\) with
\(W/3<u<W/2\) such that \(d\coloneqq(Bt+u^2)/J\) has no prime
divisor below \(Z^\theta\) and is coprime to every positive
\(jB\ell-v^2\) with \(j\in\mathcal J_F\) and \(v\in\U\).
Here \(\theta>0\) is absolute, and the implied constants depend
only on \(x\), \(C_4\) and the data.
\end{lemma}

For \(F=\{1\}\) we have \(J=1\), the class \(\kappa\equiv1\pmod 6\)
is admissible for every \(t\), and the column is \(d=Bt+u^2\).

\begin{proof}
Write \(V\coloneqq\sqrt{2JBP}\). All possible \(v\) lie below \(V\).
From the ranges of \(B\), \(U\) and \(x\) we obtain
\[
  Z^{1/4}\ll V\ll Z^{1/3},\qquad W/V\gg Z^{1/6}.
\]
Indeed \(V^2\asymp BP\) lies between \(Z^{1/2}/4\) and \(Z^{2x}\), and
\((W/V)^2=U/(2JP)\gg Z^{1-2x}(\log Z)^{-C_4}\) with \(1-2x>1/3\).
There are \(O(V)\) differences to consider. We shall sieve up to
a point \(z\) slightly larger than \(V\). Each difference is smaller
than \(V^2\), so at most one prime factor of each difference will
remain to be considered. Choose a small fixed \(\theta>0\), and put
\[
      y\coloneqq Z^\theta,\qquad z\coloneqq VZ^{1/96},\qquad
      Q\coloneqq z^{9/8}\ll V Z^{1/16}.
\]
All candidates \(d\) are prime to \(6M\). For primes \(p<y\) not
dividing \(6M\) sieve out every \(u\) with \(p\mid d\). For
\(y\le p<z\) do this only if \(c\ell\) is a square modulo \(p\),
including zero. Let \(g(p)\) be the proportion of residue classes
of \(u\bmod p\) removed and extend \(g\) multiplicatively to
squarefree integers. Since \(p\) does not divide \(J\), the condition
\(p\mid d\) means \(u^2\equiv-Bt\pmod p\), so \(g(p)\le2/p\).

This sieve suffices for the coprimality. Suppose that a prime \(p\)
divides \(d\) and some positive \(jB\ell-v^2\). Then \(p\nmid6M\). If
\(p\mid v\), then \(p\) divides \(jB\ell\), so \(p=\ell\). Otherwise
\(jB\ell\) is a nonzero square modulo \(p\). Since \(B\) is a square
and \(j/c\) is the square of an integer prime to \(p\), so is \(c\ell\).
In both cases \(p\) is a sieving prime if \(p<z\).

There are \(N\coloneqq W/(36JM)+O(1)\) candidates. The number
divisible by a squarefree product \(m\) of sieving primes equals
\[
        Ng(m)+O(2^{\omega(m)}),
\]
where \(\omega(m)\) counts distinct prime factors. This follows
from the Chinese remainder theorem, since the sieving primes are
prime to \(6JM\) and each excludes at most two classes.

\smallskip
\noindent\emph{The sieve dimension.}
We first establish the estimate
\begin{equation}\label{eq:mean-dimension}
       \sum_{w\le p<w'}g(p)\log p
                       =\frac12\log(w'/w)+O(1)
\end{equation}
on every interval \(y\le w<w'\le z\), apart from the indicated
exceptions. The error is absolute for \(Z\) sufficiently large
in terms of \(\theta\) and the data. For \(p\ne\ell\) in this range
the local count is
\[
       pg(p)=\frac12\left(1+\leg{c\ell}{p}\right)
                       \left(1+\leg{-t}{p}\right).
\]
The single prime \(p=\ell\) contributes \(O(1)\).
Expanding this product, we obtain the desired main term from
the constant coefficient \(1/2\) by Mertens' theorem. To control
the other three terms, it suffices to prove that all but
\((\log Z)^{O_\theta(1)}\) positive odd squarefree integers \(h\le Z^2\)
satisfy
\[
       \sum_{w\le p<w'}\frac{\log p}{p}\leg{\pm h}{p}=O(1)
       \qquad(y\le w<w'\le Z)
\]
for both signs. Indeed, apply this to \(c\ell\) and to the squarefree
parts of \(t\) and \(c\ell t\). For fixed \(\ell\) multiplication
by \(c\ell\) permutes square classes, each with at most \(\sqrt S\)
representatives up to \(S\). We have \(c\ell t\le 2MPS\le Z^2\),
so all three squarefree parts are within range. The prime divisors
of \(c\ell t\) at least \(y\) contribute \(O(\log(c\ell t)/y)\).

On each dyadic block \([T,2T)\) starting at \(y\), consider first
subintervals whose endpoints lie on a mesh \(T/(\log Z)^5\).
We raise one such sum to a fixed integer power \(k>6/\theta\)
so that the length of the resulting character sum exceeds \(Z^6\).
This allows us to use orthogonality over complete periods. Repeated
primes contribute \(O_k((\log Z)^k/T)\) by the trivial bound.
The other terms give
\(\sum_{n\le(2T)^k}\alpha_n\psi_h(n)\), where \(\psi_h\) is the primitive
quadratic character of \(\mathbb Q(\sqrt h)\), with the trivial
character for \(h=1\). On odd \(n\) it is \((h/n)\) in Jacobi
notation, so the sign can be absorbed into \(\alpha_n\).
Unique factorization gives
\(\sum|\alpha_n|^2\ll_k T^{-k}(\log Z)^{2k}\).
The matrix \((\psi_h(n))_{h,n}\) has squared operator norm
\(O((2T)^k+Z^6)\). Indeed, the characters are distinct and have
conductors at most \(4Z^2\). The product of two distinct characters
is nonprincipal with period at most \(16Z^4\), so the scalar product
of their rows is \(O(Z^4)\) by cancellation over complete periods.
The operator norm of the Gram matrix is bounded by the maximum
over its rows of the sum of the absolute values in that row.
Thus the sum over \(h\) of the squares of the absolute values
of these \(k\)-fold sums is \(O_k((\log Z)^{2k})\).
Since the discarded terms are \(o((\log Z)^{-2k})\), only
\((\log Z)^{O_\theta(1)}\) original sums can exceed
\((\log Z)^{-2}\) in absolute value. Take the union of the exceptions
over both signs, blocks and mesh intervals. The incomplete end cells
cost \(O((\log Z)^{-4})\) per block. Summing over the blocks proves
the character estimate and hence \eqref{eq:mean-dimension}.

We now pass to the product. By \eqref{eq:mean-dimension} the
function \(\Theta(s)\coloneqq\sum_{y\le p<s}g(p)\log p\) satisfies
\(\Theta(s)-\Theta(w)=\frac12\log(s/w)+O(1)\) for \(y\le w\le s\le z\).
For \(y\le w<w'\le z\), partial summation gives
\[
 \sum_{w\le p<w'}g(p)
   =\frac{\Theta(w')-\Theta(w)}{\log w'}
     +\int_w^{w'}\frac{\Theta(s)-\Theta(w)}{s\log^2s}\,ds
   =\frac12\log\frac{\log w'}{\log w}+O\Bigl(\frac1{\log w}\Bigr).
\]
Indeed, the main terms combine by integration by parts into
\(\frac12\int_w^{w'}ds/(s\log s)\), and the error terms contribute
\(O(1/\log w')+O(\int_w^\infty ds/(s\log^2 s))=O(1/\log w)\). Since
\(0\le g(p)\le2/5\), we have \(-\log(1-g(p))\le g(p)+g(p)^2\), and
\(\sum_{p\ge w}g(p)^2\le4\sum_{n\ge w}n^{-2}\le8/\log w\). Exponentiating,
and using \(e^a\le1+ae^a\) for \(a\ge0\), we obtain
\[
 \prod_{\substack{w\le p<w'\\y\le p<z}}(1-g(p))^{-1}
 \le\left(\frac{\log w'}{\log w}\right)^{1/2}
             \left(1+\frac{K_0}{\log w}\right)
       \qquad(2\le w<w')
\]
for an absolute \(K_0\). For \(y\le w<w'\le z\) this is what we have
just shown. In general the product runs over
\([\max(w,y),\min(w',z))\), which is empty or reduces to that case,
since \(\log\min(w',z)/\log\max(w,y)\le\log w'/\log w\) and
\(1/\log\max(w,y)\le1/\log w\). Omitting the primes with \(g(p)=0\)
changes neither side. In particular, we have
\(V_1\coloneqq\prod_{y\le p<z}(1-g(p))\gg\sqrt\theta\).

\smallskip
\noindent\emph{Primes below \(y\).}
Below \(y\) we remove every prime divisor, so the dimension
estimate just proved does not apply. The elementary bound \(g(p)\le2/p\)
and Mertens' theorem give
\(V_0\coloneqq\prod_{p<y,\ p\nmid6M}(1-g(p))\gg(\log Z)^{-2}\).
For a squarefree product \(m\) of medium sieving primes let
\(A_m\) count the multiples of \(m\) remaining after sieving below
\(y\). We need
\begin{equation}\label{eq:mean-small}
 A_m=NV_0g(m)\bigl(1+O(e^{-c/\theta})\bigr)
            +O\bigl(2^{\omega(m)}Z^{1/16}\log Z\bigr)
\end{equation}
with an absolute \(c>0\).

Divide the primes below \(y\) that do not divide \(6M\) into blocks
\([y^{2^{-i-1}},y^{2^{-i}})\), \(i\ge0\).
The sum of the \(g(p)\) in each block and the reciprocal of its
local product are bounded absolutely. Let \(D\) be the largest even
integer at most \(1/(64\theta)\). In each block truncate
inclusion-exclusion at \(D+2i\) and \(D+2i+1\), obtaining upper
and lower sums \(U_i,L_i\) for the indicator of avoiding the block.
An upper and a lower bound for the joint indicator are
\[
             \prod_i U_i,\qquad
             \prod_i U_i-\sum_i(U_i-L_i)\prod_{j\ne i}U_j .
\]
This follows by telescoping, since each upper bound is nonnegative.
On replacing divisibility indicators by local densities, the gap
in each block is bounded by \(C^{D+2i+1}/(D+2i+1)!\) with an
absolute \(C\). The sum of these gaps divided by their respective
local products is \(O(e^{-c/\theta})\), since \(D\) grows like
\(1/\theta\). The two bounds for the joint indicator thus give the
stated relative error. Every small modulus used is at most
\[
       Z^{\theta\sum_{i\ge0}2^{-i}(D+2i+1)}\le Z^{1/16},
\]
and coefficients have absolute value at most one since the extra
terms exceed the upper cutoff in just one block. Summing the
Chinese remainder errors proves \eqref{eq:mean-small}, using
\(\sum_{n\le X}2^{\omega(n)}\le\sum_{n\le X}\tau(n)\ll X\log(2X)\).

\smallskip
\noindent\emph{The remaining primes.}
Apply the half-dimensional lower sieve \cite[Lemma~2]{Matomaki}
to the \(A_1\) distinct surviving values with level \(Q\) and
sieving limit \(z\), using only primes in \([y,z)\) with \(g(p)>0\).
The product bound above is the required hypothesis of dimension
\(1/2\). The lower sieve function is positive at
\(\log Q/\log z=9/8\) by the formula following that lemma.
The main term is therefore \(\gg A_1 V_1\), and the total
remainder, over squarefree products of these primes, is bounded by
\[
 \sum_{m<Q}|A_m-A_1g(m)|
  \ll NV_0e^{-c/\theta}/V_1 + Z^{1/16}Q(\log Z)^2 .
\]
Here we have used
\(\sum_m g(m)\le\prod_{y\le p<z}(1+g(p))\le V_1^{-1}\).
Choose \(\theta\) small enough that the first term costs less
than half the main term, using \(V_1^2\gg\theta\). The other error
is \(o(NV_0V_1)\) by the bounds \(Z^{1/16}Q\ll VZ^{1/8}\) and
\(W/V\gg Z^{1/6}\), which give
\(Z^{1/16}Q(\log Z)^2/W\ll Z^{-1/24}(\log Z)^2\).

Finally each positive \(jB\ell-v^2<V^2\) has at most one prime
factor at least \(z\). There are \(O(V)\) such primes in all.
They do not divide \(6JM\). Discarding the \(u\) for which \(d\) is
divisible by one of them costs \(O(V(N/z+1))=o(N/(\log Z)^2)\),
by counting at most two root classes for each. This proves the lemma.
\end{proof}

\subsection{Odd values}
\begin{proof}[Completion of the proof of Lemma~\ref{lem:grid}]
We use Lemma~\ref{lem:manyinputs} for \(F=\{1\}\) and \(M=K=1\).
Its row primes are the members of
\(\mathcal L=\mathcal P\cap[P,2P]\), which have positive relative
density among the primes \(\ell\equiv5\pmod{24}\) in \([P,2P]\).
From now on we use only these rows. For them the count
\(B_\ell(U)\) agrees with \(E_{\ell,1}(U)\). Put
\(U_i\coloneqq4^{i-m}S\), \(0\le i\le m\). For any sufficiently
small \(\eta>0\), all but a vanishing proportion of the rows satisfy
\[
       E_{\ell,1}(U_m)\le Z^{1/2-\eta},\qquad
       E_{\ell,1}(U_0)\ge Z^{3/4-x-\eta}.
\]
The first assertion follows by applying \eqref{eq:mean-scarcity}
with \(N_1(Z)<Z^{\rho-\eps}\) and taking
\(\eta<\min(\eps,2x-1/2)\). If the second
failed on a positive proportion, the sum over those rows would be
\(O(Z^{3/4-\eta})\), contrary to Lemma~\ref{lem:manyinputs} with
\(\delta=4^{-m}\).

The point of the successive cutoffs is to find a single index \(i\)
at which there are enough inputs to count and few enough to separate.
At the last point \(v_m\), the value of \(g_\rho\) is \(1/2\).
In each such row start
at \(i=m\) with \(E_{\ell,1}(U_i)\le Z^{g_\rho(v_i)-\eta}\).
Stop if \(E_{\ell,1}(U_i/4)\) is at least \(Z^{h_i-\eta}\).
Otherwise the upper bound holds at \(i-1\), by the definition of
\(h_i\). At \(i=1\) the lower bound at \(U_0\) ensures that we stop,
since \(h_1\) equals \(3/4-x\). There is an \(i\) at which
\(\gg P/\log Z\) rows stop.

Set \(b\coloneqq(v_i-1)/2\), take \(B\) the largest power of four
at most \(Z^b\), and put \(U\coloneqq U_i\). We have
\(1/2-x\le b\le x\) and \(W\coloneqq\sqrt{BU}\asymp Z^{g_\rho(v_i)}\).
Apply Lemma~\ref{lem:mean-sieve} with \(F=\{1\}\). The difference \(h_i-(1-x)/2\)
is at least \(1/4-x/2>1/12\). Taking \(\eta<1/12\) thus makes
the exceptions negligible. For each remaining input \(t\le U/4\),
\(\gg W/(\log Z)^2\) choices of \(u\) give
\(d=Bt+u^2<BU/2\) as in that lemma.
If a different nonzero input \(t'\) gives the same column
\(d=Bt'+(u')^2\), then \(t'\) is at most \(U\) and we have
\[
                     (u-u')(u+u')=B(t'-t).
\]
Each \(t'\) excludes \(Z^{o(1)}\) choices of \(u\) by the divisor
bound. The polar term in \eqref{eq:basicdil} would give
\(d=B(-\ell)+(u')^2\), so the same calculation applies with \(t'=-\ell\). The total excluded per \(t\) is
\(O(Z^{g_\rho(v_i)-\eta+o(1)})=o(W/(\log Z)^2)\).

For every remaining \((\ell,d)\) exactly one input contributes.
The second list therefore contains a one. By the coprimality in
Lemma~\ref{lem:mean-sieve} and \eqref{eq:div} we obtain
\(24n-1=d(B\ell-v^2)\) with \(p(n)\) odd. The bounds
\(d<BS/2\) and \(B\ell\le2BP\) give \(n\le Z^{v_i}\).
There are \(O_\theta(1)\) possible divisors \(d\) of \(24n-1\), since
each uses only prime factors at least \(Z^\theta\), of which there
are at most \(O_\theta(1)\), counted with multiplicity.
The square root count used in the even case now gives
\(O(\sqrt{P/B})\) pairs \((v,\ell)\) per \(d\), since \(B\) is at most \(P\).
There are \(\gg P/\log Z\) rows, each with \(\gg Z^{h_i-\eta}\)
inputs and \(\gg W/(\log Z)^2\) surviving columns per input.
The distinct pairs \((\ell,d)\) thus give
\[
 N_1(Z^{v_i})
   \gg \frac{P Z^{h_i-\eta} W}{(\log Z)^3\sqrt{P/B}}
   \gg \frac{Z^{v_i/2+h_i-\eta}}{(\log Z)^3}.
\]
Take \(\eta<\xi\) to obtain \eqref{eq:grid-odd}.
\end{proof}

\subsection{An interval of dilations}\label{sec:interval}
In the proof of Proposition~\ref{prop:alternative} a common divisor
\(e\) could move the argument from \(Z^{v_*}\) to \(Z^{v_*}/e^2\), so
only one cutoff below \(Z^{v_*}\) was guaranteed. Sieving the columns
as in Lemma~\ref{lem:mean-sieve} makes every common divisor equal to
one. Each dilation \(B\) then produces its arguments at a prescribed
cutoff, and the inputs chosen before \(B\) serve for every \(B\)
between \(Z^b\) and \(P\). We return to the restricted data of
Sections~\ref{sec:seed} and~\ref{sec:isol} and use the notation of
the proof of Proposition~\ref{prop:alternative}. Recall
\(g_\rho(v)=(v+2-2\rho)/4\) from Lemma~\ref{lem:grid}.

\begin{lemma}\label{lem:interval}
Fix \(3/4<\rho<5/6\) and restricted data such that all members of
\(\mathcal J_F\) have the same squarefree part. Let
\(\eta=C_3/\log\log Z\) be as in the proof of
Proposition~\ref{prop:alternative}. For all sufficiently large \(Z\)
with \(H(Z)<Z^{\rho-20\eta}\), there is some \(u_0\in[3-2\rho,2\rho]\)
such that
\[
 \log H(Z^w)\ge\Bigl(\frac w2+g_\rho(u_0)-8\eta\Bigr)\log Z
 \qquad(u_0\le w\le2\rho).
\]
The constants depend on \(\rho\) and the fixed comparison data.
\end{lemma}

The lower bound increases with slope \(1/2\) in \(w\), whereas
monotonicity of \(H\) alone would keep it constant after a single
cutoff.

\begin{proof}
Put \(x\coloneqq\rho-1/2\), so that \(1/4<x<1/3\), and follow the
proof of Proposition~\ref{prop:alternative} through \eqref{eq:plateau}.
This gives some \(U=U_i=S/4^i\) with \(0\le i<k\), a level \(h\) with
\(3/4-x-2\eta\le h\le1/2-10\eta\), and a set of
\(\gg\eta^2P/\log Z\) row primes \(\ell\in\mathcal L\) satisfying
\eqref{eq:plateau}. Since \(k=\lceil1/\eta\rceil\), we have
\(4^i\le(\log Z)^{C_4}\) for a fixed \(C_4\), so \(U\) lies in the
range of Lemma~\ref{lem:mean-sieve}. Put \(b\coloneqq2h-1+x+6\eta\) as
before. The range of \(h\) gives \(1/2-x+2\eta\le b\le x-14\eta\).

Let \(B\) be any power of four with \(Z^b\le B\le P\), and put
\(W\coloneqq\sqrt{BU}\). Then we have
\[
 W^2\ge Z^bS(\log Z)^{-C_4}=\frac{Z^{2h+6\eta}}{4K(\log Z)^{C_4}},
\]
so \(W\ge Z^{h+5\eta/2}\) for large \(Z\), since \(Z^\eta\) grows faster
than every power of \(\log Z\). Apply Lemma~\ref{lem:mean-sieve} with
these \(x\), \(U\) and \(B\). The exceptional row primes are
negligible among our \(\gg\eta^2P/\log Z\) rows. In each remaining
row, the exceptional integers number at most
\(\sqrt S(\log Z)^{O(1)}=Z^{(1-x)/2+o(1)}\). Since
\[
 \Bigl(\frac34-x\Bigr)-\frac{1-x}2=\frac14-\frac x2>\frac1{12},
\]
they are fewer than half the \(Z^{h-\eta}\) inputs \(t_0\le U/4\)
guaranteed by \eqref{eq:plateau}. For each remaining input \(t_0\),
take the residue class of \(u\) modulo \(6JM\) chosen in the proof
of Proposition~\ref{prop:alternative}. It satisfies the hypothesis
on \(\kappa\) in Lemma~\ref{lem:mean-sieve}, which therefore gives
\(\gg W/(\log Z)^2\) integers \(u\) in this class with \(W/3<u<W/2\)
for which \(s\coloneqq(Bt_0+u^2)/J\) has no prime factor below
\(Z^\theta\) and is coprime to every positive \(jB\ell-v^2\). As in that
proof, the competing inputs exclude \(O(Z^{h+2\eta})=o(W/(\log Z)^2)\)
of these values of \(u\), and the remaining columns in a row are
distinct.

For each remaining column, the left side of \eqref{eq:primdil}
has exactly one nonzero term, so the right side contains a nonzero
term \(H_F(s,m)\) with \(m\coloneqq jB\ell-v^2>0\). Since \(s\) and \(m\)
are coprime, the divisor sum defining \(H_F(s,m)\) reduces to
\(\Delta_F(sm)\). By Theorem~\ref{th:primshift} the argument
\(n\coloneqq sm\) is counted by \(A\). The bounds \(s<BU/(2J)\) and
\(m\le2JBP\) give \(n<B^2UP\le B^2Z/(4K)\).

We bound the number of pairs \((\ell,s)\) giving the same \(n\).
Since \(n<P^2Z=Z^{2\rho}<Z^2\), the integer \(n\) has at most
\(2/\theta\) prime factors at least \(Z^\theta\), counted with
multiplicity. Hence there are \(O_\theta(1)\) possible divisors \(s\)
of \(n\). For each \(s\) and \(j\), the congruence \(v^2\equiv-n/s\)
modulo \(B\) has at most four odd root classes, and \(v\le\sqrt{2JBP}\).
Since \(B\le P\), this leaves \(O(\sqrt{P/B})\) choices of \(v\),
each fixing \(\ell\). Multiplying the numbers of rows, inputs and
surviving columns per input, and using \eqref{eq:major}, we find
for \(X_B\coloneqq B^2Z/4\) that
\[
 H(X_B)\ge\frac1KA\Bigl(\frac{X_B}K\Bigr)
   \gg\frac{\eta^2P}{\log Z}\,Z^{h-\eta}\,
       \frac{W}{(\log Z)^2\sqrt{P/B}}
   \gg\frac{\eta^2B\sqrt{PU}\,Z^{h-\eta}}{(\log Z)^3} .
\]
Since \(PU\ge PS(\log Z)^{-C_4}=Z(\log Z)^{-C_4}/(4K)\), the right side
is at least \(\sqrt{X_B}\,Z^{h-2\eta}\) for large \(Z\).

Now put \(u_0\coloneqq1+2b+\log_Z4\). The range of \(b\) gives
\(3-2\rho\le u_0<2\rho\), and the definition of \(b\) gives
\(g_\rho(u_0)=h+3\eta+(\log_Z4)/4\). Let \(u_0\le w\le2\rho\), and let
\(B\) be the largest power of four with \(B\le P\) and
\(X_B\le Z^w\). The least power of four \(B'\ge Z^b\) satisfies
\(B'<4Z^b\le P\) and \(X_{B'}<4Z^{1+2b}=Z^{u_0}\), so \(B\) exists and
satisfies \(B\ge Z^b\). If \(4B\le P\), then \(16X_B=X_{4B}>Z^w\).
Otherwise \(B>P/4\) and \(X_B>P^2Z/64=Z^{2\rho}/64\). In both cases
\(X_B>Z^w/64\). Since \(H\) is nondecreasing, we obtain
\[
 \log H(Z^w)\ge\log H(X_B)\ge\Bigl(\frac w2+h-2\eta\Bigr)\log Z-\log8 .
\]
Inserting \(h\ge g_\rho(u_0)-4\eta\) proves the lemma.
\end{proof}

\section{Mean exponents}\label{sec:mean}

Taking the one-element list \(v_1=2\rho\) in Lemma~\ref{lem:grid}
lets us compare the exponent at two points a fixed distance apart.
Recall that \(r_j(t)\) is the exponent of \(N_j(X)\) at
\(X=\exp(\exp t)\). For fixed \(\eps>0\) and \(3/4<\rho<5/6\),
the bound \(r_j(t)<\rho-\eps\) implies
\begin{equation}\label{eq:mean-rule}
 r_j(t+\log(2\rho))\ge
 \begin{cases}
 \displaystyle\frac12+\frac1{4\rho}-o(1)&(j=0),\\[4pt]
 \displaystyle\frac5{8\rho}-o(1)&(j=1).
 \end{cases}
\end{equation}
Here and below \(o(1)\) in such an implication means that an
arbitrarily small fixed loss is allowed for all sufficiently large
\(t\). We use \eqref{eq:mean-rule} first with a fixed parity and
then with the parity giving the minimum. For \(j=0\) the rule
holds throughout \(3/4<\rho<1\).

\subsection{Even values}
We first show that on average the excess above \(R\) compensates
for the deficit below \(R\). Take any weak limit \(\nu\) of the
distributions of \(r_0(t)\) for
\(t\) uniform on \([1,T]\) as \(T\) tends to infinity. Subsequential limits
exist by boundedness and are supported on \([3/4,1]\) by
\eqref{eq:wang}. A fixed translation of \(t\) preserves the limit.
For \(R<u<2R-3/4\), put \(B_0(u)\coloneqq1/2+1/(4u)\).
The even case of \eqref{eq:mean-rule} gives
\[
                 \nu\{s<u\}\le\nu\{s\ge B_0(u)\}.
\]
Indeed, apply the rule to the open input interval \(s<u-\eps\)
and the closed output interval \(s\ge B_0(u)-\xi\). Under weak
convergence the mass of the former is at most the lower limit
of the input masses, and the mass of the latter is at least the
upper limit of the output masses. Now let \(\eps,\xi\) decrease
to zero. Since \(B_0\) fixes \(R\) and its derivative has absolute
value less than one here, we have \(B_0(u)\ge2R-u\).
Taking complements therefore gives
\(\nu\{s<2R-u\}\le\nu\{s\ge u\}\).
Integrating in \(u\) shows that
\(\int (R-s)_+\,d\nu\le\int(s-R)_+\,d\nu\), where
we put \(y_+\coloneqq\max(y,0)\).
This proves \(\av(r_0)\ge R\).

\subsection{Changes of the less frequent parity}
For \(r(t)\) there is an extra difficulty. The parity giving
the minimum at \(t\) may cease to do so by \(t+\log(2\rho)\).
We shall use \eqref{eq:mean-rule} on intervals where the same parity
gives the minimum. Each change has a compensating advantage, since
at that instant both counts are close to half the total.

Both output bounds in \eqref{eq:mean-rule} are at least
\(5/(8\rho)-o(1)\), since \(\rho\) exceeds \(3/4\). The product of the paired
levels \(\rho\) and \(5/(8\rho)\) is constant, so their logarithms
are symmetric about \(\log\sqrt{5/8}\). Put
\[
 l\coloneqq\log(3/2),\qquad b\coloneqq\log(10/9),\qquad
 H\coloneqq\log(4/3),\qquad a_0\coloneqq\sqrt{5/8}.
\]
For fixed \(\eps>0\) set \(F(t)\coloneqq\log(r(t)/(3/4))+\eps\),
which is nonnegative for all sufficiently large \(t\) by
\eqref{eq:wang}. On any interval where the same parity gives the
minimum, \eqref{eq:mean-rule} yields
\begin{equation}\label{eq:mean-pair}
       F(t)<w\quad\Longrightarrow\quad F(t+l+w)\ge b-w
\end{equation}
whenever both arguments are in the interval. Here we set \(\rho\coloneqq(3/4)e^w\) and take
\(\delta\le w\le b/2\) for fixed \(0<\delta<b/2\). With this choice
\(\log(2\rho)\) equals \(l+w\) and
\(\log\bigl(5/(8\rho)\bigr)-\log(3/4)\) equals \(b-w\).

The assertion is uniform over these \(w\) for large \(t\).
Otherwise take a sequence of failures and pass to a subsequence
on which \(w\) tends to \(w_0\) and the minimizing parity is fixed.
Choose \(0<w'<w_0\) with \(w_0-w'<\eps/2\). Eventually \(w'\) is
less than \(w\), and the inequality \(F(t)<w\) gives
\(r(t)\le(3/4)e^{w'-\eps/4}\). This leaves a fixed positive
margin for applying \eqref{eq:mean-rule} at \(\rho'\coloneqq(3/4)e^{w'}\).
By monotonicity of the counts, moving from \(t+l+w'\) to \(t+l+w\)
decreases the logarithm of the exponent by at most \(w-w'\).
We thus obtain \(F(t+l+w)\ge b-w'-(w-w')+\eps-o(1)\),
contradicting the assumed failure.

Divide the range of \(t\) into intervals of constant minimizing
parity, retaining the preceding parity through ties. There are
finitely many changes in a bounded interval. At each change \(t_0\)
the counts differ by at most one. Since both are nondecreasing,
for large \(t_0\) we have
\[
                      F(t_0+y)\ge H-y\qquad(y\ge0).
\]
Indeed each count at \(t_0\) is \((1/2+o(1))\exp(\exp t_0)\).
The resulting \(o(1)\) in \(\log r(t_0)\) is absorbed by \(\eps\).
On an interval \(I\) of length \(A\) starting at such a change let
\(G_I(z)\coloneqq|\{t\in I:F(t)\ge z\}|\), where the bars denote
Lebesgue measure.
For \(A\ge l+b/2\), translation in \eqref{eq:mean-pair} loses at
most \(l+w\) in length at the right. Its image misses the initial
segment of length \(H-b+w\), which also has \(F\ge b-w\). Hence
\(G_I(b-w)\) is at least \(A-G_I(w)-(l+w)+(H-b+w)\), and we obtain
\begin{equation}\label{eq:mean-window}
           G_I(w)+G_I(b-w)\ge A-(l+b-H).
\end{equation}
The remaining loss \(l+b-H\) is independent of \(w\). We recover
it by counting the time spent above the highest paired level \(b\).

Integrating \eqref{eq:mean-window} in \(w\) from \(\delta\) to
\(b/2\) gives
\begin{equation}\label{eq:mean-weight}
 \int_IF(t)\,dt\ge\frac b2A-O(\delta A).
\end{equation}
Indeed, write the left side as \(\int_0^\infty G_I(z)\,dz\), and pair
\(w\) with \(b-w\). The calculation produces two further terms, which
we have omitted from \eqref{eq:mean-weight}. They are the loss
\(-(l+b-H)(b/2-\delta)\) coming from \eqref{eq:mean-window} and the
integral of \(G_I(z)\) over \(z>b\). Their sum is positive. Indeed,
the integral over \(z>b\) is at least \((H-b)^2/2\) from the initial
segment, which exceeds \((l+b-H)b/2\) by more than \(0.004\).

The bound \eqref{eq:mean-weight} also holds for \(A<l+b/2\).
In this case the average of \(F\) over \(I\) is at least
\(H^2/(2l+b)>0.09\) by integrating \((H-y)_+\), whereas \(b/2<0.053\).
Start at a fixed \(t\) large enough for \(F\) to be nonnegative
and \eqref{eq:mean-pair} to hold. The first interval may lack
the initial segment. By the same translation argument without that
segment, this costs only \(O(1)\).

Sum \eqref{eq:mean-weight} over the intervals up to \(T\).
Divide by \(T\), take the lower limit, then let \(\delta,\eps\) tend
to zero. This gives \(\av(\log r)\ge\log(3/4)+b/2=\log a_0\).

The bound for \(\av(r)\) in \eqref{eq:mean1} requires a different
argument, which we give next.

\subsection{The mean of the smaller exponent}\label{sec:mean-min}
Lemma~\ref{lem:interval} treats both parities at once, so we need
not follow the less frequent parity. It also gives a lower bound
along a whole interval of cutoffs. We use it to prove the bound for
\(\av(r)\) in \eqref{eq:mean1}, the bound \eqref{eq:mean2} and the
last assertion of Theorem~\ref{th:means}.

Let \(L\) be one of the numbers \(1\), \(49/60\) and \(0.8173\), and
suppose that \(\Lambda\le L\). For \(L=1\) this is no restriction.
Put
\[
 m_L\coloneqq\frac34,\quad u_L(x)\coloneqq3-2x\quad(L=1),\qquad
 m_L\coloneqq\frac1{4L-2},\quad
 u_L(x)\coloneqq\frac{1-x}{2(L-3/4)}\quad(L<1).
\]
By \eqref{eq:wang}, and by \eqref{eq:lim} when \(L<1\), we have
\(\lambda\ge m_L\). For \(L<1\) we have \(u_L(m_L)=2m_L\). Checking the
endpoints of these affine functions, we find
\(3-2x\le u_L(x)\le2x\) for \(m_L\le x\le R\) in all three cases.
We use Lemma~\ref{lem:interval} in the following form. For fixed
\(m_L<\rho\le R\) and \(\eps>0\), and for all sufficiently large \(t\)
with \(r(t)<\rho-\eps\), there is some \(u\in[u_L(\rho)-\eps,2\rho]\)
such that
\begin{equation}\label{eq:mean-interval}
 r(t+\log w)\ge\frac12+\frac{g_\rho(u)}w-\eps
 \qquad(u\le w\le2\rho).
\end{equation}

To prove this, consider the comparison \(F=\{1\}\), \(g=1\), with no
local conditions, as in the proof of Theorems~\ref{th:dilation}
and~\ref{th:density}, and let \(H\) be the corresponding count. Apply
Lemma~\ref{lem:interval} to the restricted data furnished by
Lemma~\ref{lem:dom}. The condition on the shifts holds by
Lemma~\ref{lem:squareclass}. Each of the two counts forming \(H(X)\)
is at most the corresponding count forming \(N(X)\), so
\(H(X)\le N(X)\) for \(X\ge1\). Put
\(X\coloneqq\exp(e^t)\). If \(r(t)<\rho-\eps'\) with \(0<\eps'\le\eps\),
then \(H(X)<X^{\rho-20\eta}\) for large \(t\), and the lemma gives
\(u_0\in[3-2\rho,2\rho]\) with
\[
 \log N(X^w)\ge\log H(X^w)\ge\Bigl(\frac w2+g_\rho(u_0)-8\eta\Bigr)\log X
 \qquad(u_0\le w\le2\rho).
\]
We take \(u\coloneqq u_0\).
Since \(X^w=\exp(e^{t+\log w})\) and \(w\ge1\), dividing by
\(w\log X\) gives \eqref{eq:mean-interval} with \(\eps'\) in place of
\(\eps\) once \(8\eta<\eps'\). For \(L=1\) we take \(\eps'=\eps\). For
\(L<1\) the case \(w=u\) gives
\(r(t+\log u)\ge3/4+(1-\rho)/(2u)-\eps'\). Since \(\Lambda\le L\), the
left side is at most \(L+\eps'\) for large \(t\), so that
\(u\ge(1-\rho)/(2(L-3/4+2\eps'))\). Choosing \(\eps'\) small enough in
terms of \(\eps\), we obtain \(u\ge u_L(\rho)-\eps\).

\smallskip
\noindent\emph{Three inequalities for the distribution.}
Let \(\nu\) be a weak limit of the distributions of \(r(t)\) for \(t\)
uniform on \([1,T]\) along a sequence of \(T\) tending to infinity,
and put \(G(z)\coloneqq\nu([z,\infty))\). Then \(\nu\) is supported on
\([m_L,1]\). Put \(B_0(x)\coloneqq1/2+1/(4x)\) for all \(x>0\),
extending the function of Section~\ref{sec:mean}, and put
\[
 B_1(x)\coloneqq\frac12+\frac{g_x(u_L(x))}{2x}=b_L+\frac{c_L}x,
\]
where \((b_1,c_1)\coloneqq(0,5/8)\) and, for \(L<1\),
\(c_L\coloneqq(1+(4L-3)^{-1})/4\) and \(b_L\coloneqq1/2-c_L\). In all
three cases \(b_L\le0<c_L\). Let \(x_L\) be the positive root of
\(F_L(x)\coloneqq x^2-b_Lx-c_L=x(x-B_1(x))\), the fixed point of
\(B_1\). Thus \(x_1=a_0\), and in all three cases
\(m_L<x_L<R\). For \(x\le R\) and \(u_*<2x\) define
\[
 \varkappa_0(x)\coloneqq\frac{4x-3}{4x-2},\qquad
 \mathcal D(x,u_*)\coloneqq1-\frac{u_*}{2x},\qquad
 \varkappa_1(x,u_*)\coloneqq\min\left\{1,\varkappa_0(x)
   +\frac{2+4x-8x^2}{(4x-2)(2x-u_*)}\right\},
\]
\[
 \varkappa_2(x,u_*)\coloneqq\varkappa_1+\min\Bigl\{(\varkappa_1-\varkappa_0)
   \Bigl(1-\frac{\varkappa_1\mathcal D}2\Bigr),\ \frac{\varkappa_1(1-\varkappa_1)\mathcal D}2\Bigr\},
\]
where \(\varkappa_1=\varkappa_1(x,u_*)\) and \(\mathcal D=\mathcal D(x,u_*)\) on the right. These
functions are continuous in \(u_*\). Write \(\mathcal D_L(x)\), \(\varkappa_1(x)\)
and \(\varkappa_2(x)\) for their values at \(u_*=u_L(x)\). Since
\(8xB_1(x)=2x+2+u_L(x)\), we have
\begin{equation}\label{eq:beta-one}
 \varkappa_1(x)=\min\left\{1,1-\frac{2F_L(x)}{(2x-u_L(x))(x-1/2)}\right\}.
\end{equation}
We claim that
\begin{align}
 1-G(x)&\le G(B_1(x)) &&(m_L<x<x_L),\label{eq:tail1}\\
 G(x)&\ge\varkappa_2(x)\bigl(1-G(x)\bigr) &&(x_L<x\le R),\label{eq:tail2}\\
 G(B_0(x))&\ge(1-x)\bigl(1-G(x)\bigr) &&(x_L<x\le R).\label{eq:tail3}
\end{align}

Fix \(x\) and a small \(\eps>0\), and put
\(E_-\coloneqq\{t\ge1:r(t)<x-\eps\}\). For \eqref{eq:tail1}, take
\(\rho=x\) and \(w=2x\) in \eqref{eq:mean-interval}. Since
\(g_x(u_L(x)-\eps)/(2x)\ge g_x(u_L(x))/(2x)-\eps\), every large
\(t\in E_-\) satisfies \(r(t+\log 2x)\ge B_1(x)-2\eps\). Translation
by \(\log 2x\) preserves length, so the measure of \(E_-\cap[1,T]\) is
at most that of the set of \(t\le T+\log2x\) with
\(r(t)\ge B_1(x)-2\eps\), up to \(O(1)\). Divide by \(T\) and pass to
the limit along our sequence. The set \(\{y<x-\eps\}\) is open and
\(\{y\ge B_1(x)-2\eps\}\) is closed, so weak convergence gives
\(\nu\{y<x-\eps\}\le G(B_1(x)-2\eps)\). As \(\eps\) decreases to zero,
the left side increases to \(1-G(x)\) and the right side decreases
to \(G(B_1(x))\). This proves \eqref{eq:tail1}.

For \eqref{eq:tail2} and \eqref{eq:tail3} let \(x_L<x\le R\), put
\(u_*\coloneqq u_L(x)-\eps\), and let \(t\in E_-\) be large. Take
\(u\ge u_*\) as in \eqref{eq:mean-interval} with \(\rho=x\), and put
\(\mathfrak d\coloneqq1-u/(2x)\), so that \(0\le \mathfrak d\le \mathcal D(x,u_*)\). If \(\mathfrak d=0\), then
\(u=2x\) and \(r(t+\log2x)\ge B_0(x)-\eps\ge x-\eps\). Suppose that
\(\mathfrak d>0\). By the calculation in Section~\ref{sec:frequency}, the
inequality \(1/2+g_x(u)/w\ge x\) holds for all \(w\) in
\([u,u+\Pi(2x-u)]\), where
\[
 \Pi\coloneqq\min\left\{1,\varkappa_0(x)+\frac{2+4x-8x^2}{(4x-2)(2x-u)}\right\}.
\]
If \(\varkappa_1(x,u_*)<1\), then \(\Pi=\min\{1,\varkappa_0+(\varkappa_1-\varkappa_0)\mathcal D/\mathfrak d\}\)
with \(\varkappa_i=\varkappa_i(x,u_*)\) and \(\mathcal D=\mathcal D(x,u_*)\). If
\(\varkappa_1(x,u_*)=1\), then \(\Pi=1\), since \(2x-u\le2x-u_*\).
On the scale of \(t\), these \(w\) give an initial segment of the
interval \([t+\log u,t+\log2x]\), and its proportion of that interval is
\[
 \Pi'\coloneqq1-\frac{\mathcal E((1-\Pi)\mathfrak d)}{\mathcal E(\mathfrak d)},\qquad
 \mathcal E(y)\coloneqq-\log(1-y).
\]
We show that \(\Pi'\ge\varkappa_2(x,u_*)\). The power series of \(\mathcal E\)
gives \(\mathcal E((1-\Pi)\mathfrak d)\le(1-\Pi)\mathfrak d+(1-\Pi)^2(\mathcal E(\mathfrak d)-\mathfrak d)\), whence
\[
 \Pi'\ge \Pi+\Pi(1-\Pi)\Bigl(1-\frac{\mathfrak d}{\mathcal E(\mathfrak d)}\Bigr)\ge \Pi+\frac{\Pi(1-\Pi)\mathfrak d}2 .
\]
For the second inequality, note that \(\mathcal E(\mathfrak d)/\mathfrak d\) is the
average of the convex function \(1/(1-y)\) over \([0,\mathfrak d]\), so it is at
least \(1/(1-\mathfrak d/2)\). If \(\Pi=1\), then \(\Pi'=1\ge\varkappa_2\), since
\(\varkappa_2\le\varkappa_1+(1-\varkappa_1)=1\). If \(\Pi<1\), then \(\varkappa_1<1\)
and \(\Pi\ge\varkappa_1\), because \(\mathcal D/\mathfrak d\ge1\) and \(\varkappa_1\ge\varkappa_0\).
In this case \(\Pi(1-\Pi)-\varkappa_1(1-\varkappa_1)=(\Pi-\varkappa_1)(1-\Pi-\varkappa_1)\)
is at least \(-\varkappa_1(\Pi-\varkappa_1)\), so that
\[
 \Pi'-\varkappa_1\ge(\Pi-\varkappa_1)\Bigl(1-\frac{\varkappa_1\mathfrak d}2\Bigr)
             +\frac{\varkappa_1(1-\varkappa_1)\mathfrak d}2 .
\]
Since \(\Pi-\varkappa_1=(\varkappa_1-\varkappa_0)(\mathcal D-\mathfrak d)/\mathfrak d\ge(\varkappa_1-\varkappa_0)(1-\mathfrak d/\mathcal D)\)
and \(1-\varkappa_1\mathfrak d/2\ge1-\varkappa_1\mathcal D/2\ge0\), the right side is at least
\[
 \Bigl(1-\frac{\mathfrak d}{\mathcal D}\Bigr)(\varkappa_1-\varkappa_0)\Bigl(1-\frac{\varkappa_1\mathcal D}2\Bigr)
   +\frac{\mathfrak d}{\mathcal D}\cdot\frac{\varkappa_1(1-\varkappa_1)\mathcal D}2 ,
\]
a convex combination of the two quantities in the definition of
\(\varkappa_2\). This proves \(\Pi'\ge\varkappa_2(x,u_*)\).

Let \(E_+\coloneqq\{t\ge1:r(t)\ge x-\eps\}\). We have shown that every
large \(t\in E_-\) either has \(t+\log2x\in E_+\) or satisfies
\(|E_+\cap[t+\log u,t+\log2x]|\ge\varkappa_2(x,u_*)\log(2x/u)\). Apply
Lemma~\ref{lem:cover} to \(E_+\cap[t_0,T+\log2x]\) and to the
translate of \(E_-\cap[t_0,T]\) by \(\log2x\), where \(t_0\) is large
and fixed. This gives
\[
 |E_-\cap[t_0,T]|\le|E_+\cap[t_0,T+\log2x]|/\varkappa_2(x,u_*).
\]
Passing to the limit as before, we obtain
\(\nu\{y<x-\eps\}\le G(x-\eps)/\varkappa_2(x,u_L(x)-\eps)\). Letting
\(\eps\) decrease to zero and using the continuity of \(\varkappa_2\) in
\(u_*\), we obtain \eqref{eq:tail2}.

For \eqref{eq:tail3}, note that \(1/2+g_x(u)/w\ge B_0(x)\) holds
precisely for \(w\le x(u+2-2x)\). Since \(x(u+2-2x)-u=(1-x)(2x-u)\),
these \(w\) form the initial proportion \(1-x\) of \([u,2x]\). By the
first inequality for \(\Pi'\), their proportion on the scale of \(t\) is
at least \(1-x\). The same covering argument with
\(\{t:r(t)\ge B_0(x)-\eps\}\) in place of \(E_+\) gives
\(\nu\{y<x-\eps\}\le G(B_0(x)-\eps)/(1-x)\), and \eqref{eq:tail3} follows.

\smallskip
\noindent\emph{A lower bound for the mean.}
Put \(\omega_L(z)\coloneqq c_L/(z-b_L)^2\) and
\(W_L\coloneqq1-\omega_L\). Since \(c_L=x_L(x_L-b_L)\) and \(b_L\le0\),
we have \((x_L-b_L)^2-c_L=-b_L(x_L-b_L)\ge0\). Hence
\(0\le W_L\le1\) on \([x_L,\infty)\), and \(W_L\) increases there. Put
\[
 \Omega_L(x)\coloneqq W_L(B_0(x))\frac{1-x}{4x^2},\qquad
 G_0(x)\coloneqq\frac{\varkappa_2(x)}{1+\varkappa_2(x)}.
\]
We prove that
\begin{equation}\label{eq:mean-star}
 \int s\,d\nu(s)\ge x_L+\int_{x_L}^R\min\Bigl\{
   \frac{W_L+\Omega_L}2,\ W_LG_0+\Omega_L(1-G_0)\Bigr\}\,dx,
\end{equation}
where the functions in the integrand are evaluated at \(x\).

Since \(\nu\) is supported on \([m_L,1]\), we have
\[
 \int s\,d\nu(s)=\int_0^1G(z)\,dz
   =x_L-\int_{m_L}^{x_L}\bigl(1-G(x)\bigr)\,dx+\int_{x_L}^1G(z)\,dz .
\]
For \(m_L<x<x_L\) we have \(B_1(x)>x\), so \(G(B_1(x))\le G(x)\).
Together with \eqref{eq:tail1} this gives
\(1-G(x)\le\min\{G(B_1(x)),1-G(B_1(x))\}\). The substitution
\(z=B_1(x)\) maps \((m_L,x_L)\) onto \((x_L,B_1(m_L))\) with
\(dx=-\omega_L(z)\,dz\). We have \(B_1(m_L)\le1\), since
\(B_1(m_1)=5/6\) and \(B_1(m_L)=B_0(m_L)\) for \(L<1\). Using the
identity \(G-\omega_L\min\{G,1-G\}=W_LG+\omega_L(2G-1)_+\), we obtain
\[
 \int s\,d\nu(s)\ge x_L+\int_{x_L}^{B_1(m_L)}\bigl(W_LG+\omega_L(2G-1)_+\bigr)\,dz
   +\int_{B_1(m_L)}^1G(z)\,dz .
\]
Both integrands are nonnegative and at least \(W_LG\). Moreover
\(R<B_1(m_L)\), and \(B_0(x_L)\le1\). On \([R,B_0(x_L)]\) we keep only
\(W_LG\) and substitute \(z=B_0(x)\) with \(x_L\le x\le R\), so that
\(dz=-dx/(4x^2)\). By \eqref{eq:tail3}, this part contributes at least
\[
 \int_{x_L}^R W_L(B_0(x))G(B_0(x))\frac{dx}{4x^2}
   \ge\int_{x_L}^R\Omega_L(x)\bigl(1-G(x)\bigr)\,dx .
\]
Thus \(\int s\,d\nu\) is at least \(x_L\) plus the integral over
\([x_L,R]\) of \(\Upsilon_x(G(x))\), where
\[
 \Upsilon_x(y)\coloneqq W_L(x)y+\omega_L(x)(2y-1)_++\Omega_L(x)(1-y).
\]
The function \(\Upsilon_x\) is linear on \([0,1/2]\) and increases on
\([1/2,1]\), with slope \(1+\omega_L(x)-\Omega_L(x)>0\) there, since
\(\Omega_L(x)\le(1-x)/(4x^2)<1\). By \eqref{eq:tail2} we have
\(G(x)\ge G_0(x)\), and \(G_0(x)\le1/2\). Hence \(\Upsilon_x(G(x))\) is at
least the smaller of \(\Upsilon_x(G_0(x))\) and \(\Upsilon_x(1/2)\), which proves
\eqref{eq:mean-star}.

\smallskip
\noindent\emph{Evaluation of the integral.}
On \((x_L,R]\) the functions \(F_L\), \((2x-u_L(x))(x-1/2)\),
\(\varkappa_0\), \(\mathcal D_L\) and \(W_L\) are positive and increasing, and
\(\Omega_L\) is positive and decreasing. Indeed \(u_L\) decreases,
\(F_L'(x)=2x-b_L>0\), and both factors of \(\Omega_L\) decrease. On a
cell \([x_-,x_+]\subset(x_L,R]\) we therefore have, by \eqref{eq:beta-one},
\(\varkappa_1^-\le\varkappa_1(x)\le\varkappa_1^+\), where
\begin{align*}
 \varkappa_1^-&\coloneqq\max\Bigl\{\varkappa_0(x_-),1-\frac{2F_L(x_+)}{(2x_--u_L(x_-))(x_--1/2)}\Bigr\},\\
 \varkappa_1^+&\coloneqq\min\Bigl\{1,1-\frac{2F_L(x_-)}{(2x_+-u_L(x_+))(x_+-1/2)}\Bigr\},
\end{align*}
and hence \(\varkappa_2(x)\ge\varkappa_2^-\), since
\(\varkappa_1-\varkappa_0(x)\ge(\varkappa_1^--\varkappa_0(x_+))_+\),
\(1-\varkappa_1\mathcal D_L(x)/2\ge1-\varkappa_1^+\mathcal D_L(x_+)/2\),
\(\varkappa_1(1-\varkappa_1)\ge\varkappa_1^-(1-\varkappa_1^+)\) and
\(\mathcal D_L(x)\ge \mathcal D_L(x_-)\). Here
\[
 \varkappa_2^-\coloneqq\varkappa_1^-+\min\Bigl\{\bigl(\varkappa_1^--\varkappa_0(x_+)\bigr)_+
   \Bigl(1-\frac{\varkappa_1^+\mathcal D_L(x_+)}2\Bigr),\
   \frac{\varkappa_1^-(1-\varkappa_1^+)\mathcal D_L(x_-)}2\Bigr\}.
\]
Put \(G^-\coloneqq\varkappa_2^-/(1+\varkappa_2^-)\). Replacing \(G_0(x)\) by the
smaller number \(G^-\) can only decrease the minimum of \(\Upsilon_x\) over
\([G_0(x),1]\), which is the integrand in \eqref{eq:mean-star}. That
minimum over \([G^-,1]\) equals
\(\min\{\Upsilon_x(G^-),\Upsilon_x(1/2)\}\). By monotonicity, the integrand on
the cell is therefore at least
\[
 \min\Bigl\{\frac{W_L(x_-)+\Omega_L(x_+)}2,\
   W_L(x_-)G^-+\Omega_L(x_+)(1-G^-)\Bigr\}.
\]

Let \(a_L\coloneqq\bigl(b_L+10^{-10}\lfloor10^{10}\sqrt{b_L^2+4c_L}\rfloor\bigr)/2\),
a lower bound for \(x_L=\bigl(b_L+\sqrt{b_L^2+4c_L}\bigr)/2\), and let
\(x_0\) be the least multiple of \(10^{-6}\) exceeding \(a_L\). One
checks that \(F_L(a_L)<0<F_L(x_0)\), so that \(x_L\) lies between
\(a_L\) and \(x_0\). Divide \([x_0,0.809016]\) into consecutive cells
of length \(4\cdot10^{-6}\), shortening the last one, and note that
\(0.809016<R\). Multiply the lower bound above by the length of each
cell and round down to a multiple of \(10^{-14}\). Omitting the
nonnegative contributions of \([x_L,x_0]\) and \([0.809016,R]\), we
find that \(\int s\,d\nu(s)\) is at least \(a_L\) plus the sum of these
rounded numbers. A direct computation in exact rational arithmetic
gives the following values.
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
\(L\)&\(a_L\)&cells&sum in units of \(10^{-14}\)&lower bound\\
\midrule
\(1\)&\(0.790569415\)&\(4612\)&\(17025377624\)&\(0.79073966\ldots\)\\
\(49/60\)&\(0.79890658115\)&\(2528\)&\(175067418281\)&\(0.80065725\ldots\)\\
\(0.8173\)&\(0.79812698572\ldots\)&\(2723\)&\(187740135584\)&\(0.80000438\ldots\)\\
\bottomrule
\end{tabular}
\end{center}
Every weak limit \(\nu\) therefore satisfies \(\int s\,d\nu(s)>0.790739\),
and also \(\int s\,d\nu(s)>0.800657\) if \(\Lambda\le49/60\) and
\(\int s\,d\nu(s)>4/5\) if \(\Lambda\le0.8173\). Since \(r\) is bounded,
the lower mean \(\av(r)\) equals \(\int s\,d\nu(s)\) for a weak limit
along a sequence of \(T\) realizing the lower limit. This proves the
remaining assertions of Theorem~\ref{th:means}.

\section{Translation of Frobenius and the parity of prime coefficients}
\label{sec:translation}

For primes $\ell\equiv5$ and $\ell'\equiv11\pmod{24}$, the term
$M_{16}(\ell,\ell')$ in Wang's identity is $c_5(\ell)c_{11}(\ell')$.
With a larger shift we must evaluate $M_a(\ell,\ell')$. If we
fix $\ell$, this amounts to finding the coefficient of $q^{\ell'}$
in a linear combination of powers of $C$. We give a sufficient
condition for the two values of this coefficient to occur with
equal frequency.

Write
\[
 x\coloneqq T_7,\qquad y\coloneqq T_{13},\qquad Z\coloneqq T_5.
\]
Recall that a polynomial in $C$ has grade $b$ if its powers of $C$
have exponents congruent to $b$ modulo~$24$. For such a polynomial
the nonzero Fourier coefficients also have indices congruent to $b$.

\begin{theorem}\label{thm:toggle}
Let $f\in\F[C]$ have grade $b\in\{5,11\}$. If $xyf$ is nonzero,
then we have
\[
 \lim_{X\to\infty}
 \frac{\#\{\ell\le X:\ell\text{ prime},\ \ell\equiv b\pmod{24},\ [q^\ell]f=1\}}
      {\#\{\ell\le X:\ell\text{ prime},\ \ell\equiv b\pmod{24}\}}
 =\frac12.
\]
\end{theorem}

Since the support of $f$ lies in one of the eight unit classes
modulo $24$, the density among all primes is $1/16$.
Charlton, Mauth and Medvedovsky \cite[Remark~6.4]{CMM} suggest
this density for nonspecial graded forms of level~$9$, namely
those outside the span of the abelian and dihedral forms.
Our criterion uses only the action of two Hecke operators.
Its usefulness for joint distributions comes from applying it to
every linear combination outside the kernel of $xy$.

\subsection{The Hecke algebra and its trace}
For $i=1,5$ let $W_i$ be the span over $\F$ of the powers $C^{6v+i}$
with $v\ge0$. Monsky denotes $C$ by $D$. By \cite[Theorems~2.17,
4.14, 4.20, Corollary~4.21 and Theorems~5.3--5.5]{Monsky}, the
completed Hecke algebra away from $6$ acting on $W_1\oplus W_5$ is
\[
 \mathcal H\coloneqq\mathcal R\oplus Z\mathcal R,\qquad
 \mathcal R\coloneqq\F[[x,y]],\qquad
 \m\coloneqq(x,y)\subset\mathcal R,\qquad Z^2\in\m^2 .
\]
Indeed, Monsky writes $Z$ as the sum of an element of $\m$ and a
square-zero generator. Let $\pi$ denote the $\mathcal R$-linear
projection $u+Zv\mapsto v$. It recovers the second coordinate
even though $\mathcal H$ has zero divisors.

There is a basis $m_{i,j}$ of $W_5$, indexed by $i,j\ge0$, with
$m_{0,0}=C^5$ and
\[
 xm_{i,j}=m_{i-1,j},\qquad ym_{i,j}=m_{i,j-1},
\]
where a negative index gives zero. In particular the common kernel
of $x,y$ on $W_5$ is spanned by $C^5$. The degree bound for $T_5$
and the leading term of $C^5$ give $ZC^5=C$. Thus the functional
$f\mapsto[q]Zf$ detects the nonzero element of this common kernel.

Let $\G$ be the Galois group of the maximal pro-$2$ extension of
$\mathbb Q$ unramified outside $2,3$ and infinity. Write $\G_b$ for
the coset acting on the $24$th roots of unity by raising them to
the power $b$. By \cite[Definition~3.7 and \S6.1(viii)--(ix)]{CMM}
the level-$9$ pseudorepresentation restricts on $W_1\oplus W_5$ to
a continuous trace $t\colon\G\to\mathcal H$ with
\begin{align*}
 t(1)&=0, & t(uv)&=t(vu),\\
 t(uv)+t(u^{-1}v)&=t(u)t(v),&
 t(\Frob_\ell)&=T_\ell\quad(\ell>3).
\end{align*}
Indeed, all these powers of $C$ lie in the space $K(9)$ of
\cite{CMM}. For each degree bound their span up to that degree
is stable under the Hecke operators by \cite[Theorem~2.17]{Monsky}.
Restricting the trace to these finite spaces gives the asserted
map. The $\m$-adic topology on $\mathcal H$ agrees with the
topology of pointwise convergence on these spaces. In fact local
nilpotence gives continuity in one direction, and compactness and
faithfulness give the converse.

In \cite{CMM} the pseudorepresentation is unramified at every prime
$\ell>3$. It is therefore defined on the Galois group
$\widetilde\G$ of the maximal extension of $\mathbb Q$ unramified
outside $2$, $3$ and infinity, and we must check that it factors
through the pro-$2$ quotient $\G$. Every value $t(u)$ lies in the
maximal ideal $\m\mathcal H+Z\mathcal H$. Indeed, this ideal is
closed, and it contains each $T_\ell=t(\Frob_\ell)$ because $T_\ell$
acts locally nilpotently and so is not a unit. The Frobenius elements
are dense. Since $Z^2$ lies in $\m^2$, the square of $t(u)$ belongs
to $\m^2\mathcal H$. The trace identity gives
\[
 t(u^2)=t(u)^2,\qquad t(u^2v)+t(v)=t(u)\,t(uv)
 \qquad(u,v\in\widetilde\G).
\]
For $k\ge2$ the sum $t(u^{2^k}v)+t(v)$ is therefore divisible by
$t(u)^{2^{k-1}}$, which lies in $\m^{2^{k-1}}\mathcal H$.
Fix $n\ge1$. The elements $u$ satisfying
$t(uv)\equiv t(v)\pmod{\m^n\mathcal H}$ for all $v$ form a normal
subgroup, and $t$ modulo $\m^n\mathcal H$ factors through the quotient.
This subgroup is open because $t$ is continuous and
$\mathcal H/\m^n\mathcal H$ is finite. By the divisibility just
proved, every element of the quotient has order a power of two, so
the quotient is a finite $2$-group. Letting $n$ grow, we see that
$t$ factors through a pro-$2$ quotient of $\widetilde\G$, and hence
through $\G$.

By \eqref{eq:Tm} we have
\[
             [q]t(\Frob_\ell)f=[q^\ell]f.
\]

Set $\mathcal R_0\coloneqq\F[[x^2,y^2]]$. We shall use the inclusions
\begin{equation}\label{eq:grades}
\begin{array}{c|cccc}
 b&1&7&13&19\\ \hline
 t(\G_b)\subseteq&\mathcal R_0&x\mathcal R_0&y\mathcal R_0&xy\mathcal R_0\\[2pt]
 t(\G_{5b})\subseteq&Z\mathcal R_0&Zx\mathcal R_0&Zy\mathcal R_0&Zxy\mathcal R_0 .
\end{array}
\end{equation}
For $e=0,1$ the monomial $Z^e x^i y^j$ multiplies the grade by
$5^e7^i13^j$ modulo~$24$. These multipliers distinguish the eight
choices of $(e,i\bmod 2,j\bmod 2)$. On each homogeneous input
the eight parts of $T_\ell$ therefore have disjoint supports.
Since $T_\ell$ multiplies the grade by $\ell$, all parts of
incorrect grade act as zero and vanish by faithfulness. The
Chebotarev density theorem and continuity extend these inclusions
from Frobenius elements to all of $\G$, since $t$ is central.

For $h\in\G_5$ the constant term of $\pi(t(h))$ equals $[q]t(h)C^5$,
since $x$ and $y$ kill $C^5$ and $Z$ takes $C^5$ to $C$. For primes
$\ell\equiv5\pmod{24}$, Proposition~6.1 of \cite{CMM} gives
$[q^\ell]C^5=1$. By the same density argument the constant term
is therefore $1$ throughout $\G_5$.

\subsection{Words in two Frobenius elements}
We seek a word $U\in\G_1$ for which $[q]t(hU)f$ and $[q]t(h)f$
differ for every $h\in\G_b$. Right translation by $U$ would then
interchange the two values while preserving Haar measure.
To compute the difference we extend $t$ by linearity to the group
algebra $\mathcal H[\G]$.
We work in the quotient by the ideal
\[
 \{B\in\mathcal H[\G]:t(BD')=0\text{ for every }D'\in\mathcal H[\G]\}.
\]
Centrality makes this ideal two-sided, and taking $D'=1$ shows
that the trace descends to the quotient. For group elements $A,B$ we have
\begin{align}
 A+A^{-1}&=t(A)1,\label{eq:ch}\\
 AB+BA&=t(A)B+t(B)A+\big(t(AB)+t(A)t(B)\big)1.\label{eq:polar}
\end{align}
To verify \eqref{eq:ch} it suffices to multiply both sides on the
right by an arbitrary group element and compare their traces.
They agree by the defining trace identity. Applying \eqref{eq:ch}
to $AB$ and expanding $B^{-1}A^{-1}$ gives \eqref{eq:polar}.

Fix Frobenius elements $H,G$ at $7,13$, respectively, and let
$E$ denote the $\mathcal R$-subalgebra generated by $H,G$ in this quotient. Put
\[
 D\coloneqq HG+GH=xG+yH+\big(t(HG)+xy\big)1.
\]
The residue of $7\cdot13$ modulo $24$ is $19$, so \eqref{eq:grades}
puts $t(HG)$ in $xy\mathcal R_0$. It follows that $D$ belongs to
$\m E$ and $E/\m E$ is commutative. The relations
\eqref{eq:ch} and \eqref{eq:polar} reduce every word to the
$\mathcal R$-span of $1,H,G,HG$. For $W=H,G$ we have
\begin{equation}\label{eq:D}
                      WD+DW=t(W)D.
\end{equation}
For example, \eqref{eq:ch} gives $HD+DH=H^2G+GH^2=xD$.
For $h\in\G_5\cup\G_{11}$, right multiplication by $H$ or $G$
preserves the union of the four cosets in the second row of
\eqref{eq:grades}. Thus $t(hE)$ lies in $Z\mathcal R$.
For any ideal $I$ of $\mathcal R$ and any $B\in IE$, linearity
therefore gives $\pi(t(hB))\in I$.

\begin{lemma}\label{lem:words}
For positive odd integers $r,s$ there is a word $U$ in $H,G$ and
their inverses which belongs to $\G_1$ and satisfies
\[
 U+1\in xy E,\qquad
 U+1\equiv x^r y^sD\pmod{\m^{r+s+2}E}.
\]
\end{lemma}
\begin{proof}
Write $[A,B]_{\rm grp}\coloneqq ABA^{-1}B^{-1}$.
For $r=s=1$ take $U\coloneqq[H^2,G^2]_{\rm grp}$. Substituting
$H^2=1+xH$ and $G^2=1+yG$ gives
\[
 U+1=xyD H^{-2}G^{-2}\equiv xyD\pmod{\m^4 E}.
\]
For the induction put $B\coloneqq U+1$ and $n\coloneqq r+s+1$.
Then $B$ belongs to $\m^n E$. For $W=H$ or $G$ replace $U$ by
\[
                    (WUW^{-1})(W^{-1}UW).
\]
Its difference from $1$ is in $xyE$. The product of the two
conjugates of $B$ lies in $\m^{2n}E\subseteq\m^{n+3}E$, and their
sum equals $t(W)(WB+BW)$ by \eqref{eq:ch}. Since $E/\m E$ is
commutative, $B'\mapsto WB'+B'W$ sends $\m^jE$ into $\m^{j+1}E$.
By \eqref{eq:D} the new difference is therefore congruent to
$t(W)^2x^ry^sD$ modulo $\m^{n+3}E$. This increases either $r$ or
$s$ by two, preserving the cyclotomic residue~$1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:toggle}]
Choose positive integers $i,j$ with $i+j$ maximal among those
for which $x^iy^jf$ is nonzero. The hypothesis and the basis
of $W_5$ guarantee that such a pair exists. By maximality
$x^iy^jf$ lies in the common kernel of $x,y$, so it equals $C^5$.
Comparing grades gives $7^i13^jb\equiv5\pmod{24}$. Thus $j$ is
even, while $i$ is odd in grade $11$ and even in grade~$5$.

First suppose that $f$ has grade $11$. For $h\in\G_{11}$ the
elements $hH$ and $hG$ lie in $\G_5$ and $\G_{23}$, respectively.
In the expression for $\pi(t(hD))$ only $y\pi(t(hH))$ contributes
modulo $\m^2$, and its contribution is $y$.
With $(r,s)=(i,j-1)$ the word
of Lemma~\ref{lem:words} therefore satisfies
\begin{equation}\label{eq:flip}
 \pi\big(t(hU)+t(h)\big)\equiv x^iy^j\pmod{\m^{i+j+1}},
 \qquad \pi\big(t(hU)+t(h)\big)\in xy\mathcal R .
\end{equation}
The second assertion is needed because maximality of $i+j$
controls only the error terms divisible by both $x$ and $y$.

In grade $5$ we need an even exponent of $x$. Take
$(r,s)=(i-1,j-1)$ in Lemma~\ref{lem:words} and put
$V\coloneqq[U,H]_{\rm grp}$. The map $B\mapsto BH+HB$ raises
the $\m$-adic order by at least one. By \eqref{eq:D} we obtain
\begin{align*}
 V+1&=\big((U+1)H+H(U+1)\big)U^{-1}H^{-1}\\
    &\equiv x^{r+1}y^s DH^{-1}\pmod{\m^{r+s+3}E},
 \qquad V+1\in xyE .
\end{align*}
For $h\in\G_5$ the element $hGH^{-1}$ lies in $\G_{23}$,
and $\pi(t(h))$ has constant term $1$. Now $y\pi(t(h))$ is the
only contribution to $\pi(t(hDH^{-1}))$ modulo $\m^2$. We obtain
\eqref{eq:flip} with $V$ in place of $U$.

In either grade the chosen word is independent of $h$ and lies
in $\G_1$. Since both traces in \eqref{eq:flip} belong to
$Z\mathcal R$, their sum equals $Z$ times its projection. Each
error monomial in that projection kills $f$, while the leading
term gives $[q]Zx^iy^jf=1$. Right multiplication by our word
therefore interchanges the values of $[q]t(h)f$ everywhere on
$\G_b$ and preserves normalized Haar measure on this coset.
The function is central and factors through a finite quotient,
so the Chebotarev density theorem \cite{Chebotarev} proves the assertion.
\end{proof}

\subsection{Two independent primes}
Let $V$ be a finite-dimensional subspace of $\F[C]$ of grade
$b=5$ or $11$. Choose $h$ on $\G_b$ according to normalized Haar
measure and define $\xi_b\in V^*$ by
\[
                     \xi_b(f)\coloneqq[q]t(h)f .
\]
This is the limiting distribution of $f\mapsto[q^\ell]f$ as
$\ell$ runs over primes in the indicated residue class. We use the
following consequence of the translation argument.

\begin{corollary}\label{cor:cosetlaw}
Put $K_V\coloneqq\ker(xy|_V)$. Conditional on a value of
$\xi_b|_{K_V}$ of positive probability, $\xi_b$ is uniform among
its extensions to $V$.

Let $V_5,V_{11}$ be two such spaces of the indicated grades and
choose $\xi_5,\xi_{11}$ independently. For $A\in V_5\otimes V_{11}$
let $r$ denote the rank of $(xy\otimes xy)A$. Then we have
\[
 \left|\mathbb E(-1)^{(\xi_5\otimes\xi_{11})(A)}\right|\le 2^{-r}.
\]
\end{corollary}
\begin{proof}
For every $f\in V$ outside $K_V$ the expectation of
$(-1)^{\xi_b(f)}$ is zero by Theorem~\ref{thm:toggle}.
For each $\psi\in V^*$ Fourier inversion gives
\[
 \Pr(\xi_b=\psi)=
  \frac1{|V|}\sum_{f\in K_V}(-1)^{\psi(f)}
                      \mathbb E(-1)^{\xi_b(f)}.
\]
The right side depends only on the restriction of $\psi$ to $K_V$.

Condition on the restrictions of the two functionals to their
respective kernels. Their remaining coordinates are independent
and uniform. Averaging the sign over the free coordinates of
$\xi_5$ gives zero unless $(1\otimes\xi_{11})A$ belongs to
$K_{V_5}$. This condition imposes affine equations on the free
coordinates of $\xi_{11}$. Their coefficient matrix represents
the image of $A$ in
$(V_5/K_{V_5})\otimes(V_{11}/K_{V_{11}})$. Its rank is $r$,
since $xy$ identifies each quotient with its image. The system
therefore holds with probability at most $2^{-r}$, which bounds
the absolute value of the conditional mean and hence of the mean.
\end{proof}

\section{The joint distribution in the residue class eleven}\label{sec:law}

For primes $\ell\equiv11\pmod{24}$ only the powers $C^j$ with
$j\equiv11\pmod{24}$ can contribute at $q^\ell$. Fix
\[
 a\coloneqq4^k,\quad k\ge3,\qquad L\coloneqq2^{k-1},\qquad
 V_a\coloneqq\Span_{\F}\{C^j:0<j<a,\ j\equiv11\pmod{24}\}.
\]
We have $a=4L^2$ and $\dim V_a=(a+8)/24$. By
Corollary~\ref{cor:cosetlaw} it suffices to determine the
distribution on the kernel of $xy$ in $V_a$. We shall show that
the ray class of a prime ideal above $\ell$ in $\mathbb Q(\sqrt{-6})$
determines the coefficient of $q^\ell$ on this entire kernel.

\subsection{The kernel of the Hecke operator at thirteen}\label{sec:degree}
Put
\begin{equation}\label{eq:kernelbasis}
 E_a\coloneqq\ker(y|_{V_a}),\qquad g\coloneqq C^{2L^2+3},
 \qquad g_j\coloneqq x^{2j}g\quad(0\le j<L/2).
\end{equation}
\begin{lemma}\label{lem:kerthirteen}
The kernel of $xy$ on $V_a$ equals $E_a$, and the forms $g_j$ in
\eqref{eq:kernelbasis} constitute a basis of this space.
In particular, $E_a$ has dimension $\sqrt a/4$, and every
nonzero element has degree at most $a/2+3$ in $C$.
\end{lemma}
\begin{proof}
If $b$ has binary expansion $\sum b_i2^i$, put $w(b)\coloneqq\sum b_i4^i$.
We use Monsky's monomials and filtration
\[
 [r,s]\coloneqq C^{5+6w(r)+12w(s)},\qquad
 S_n\coloneqq\Span_{\F}\{[r,s]:r,s\ge0,\ r+s<n\}.
\]
The monomials enumerate the usual basis of $W_5$. Indeed the
alternate binary digits of $(j-5)/6$ recover $r$ and $s$ for $C^j$.
Call $r+s$ the height of $[r,s]$. Order the monomials first by
height and then by $s$, both in increasing order.

By \cite[Theorem~2.24, Lemma~4.8, Theorem~4.9, Corollary~4.13 and
Theorem~4.14]{Monsky}, both $x$ and $y$ send $S_{n+1}$ into $S_n$,
and $S_{n+1}$ has basis $m_{r,s}$ with $r+s\le n$. Furthermore,
for $r>0$ the last monomial of $x[r,s]$ is $[r-1,s]$.
Every monomial of grade $23$ has $r$ odd, so the images of
these monomials under $x$ have distinct last terms. Thus $x$ is
injective on this grade. Since $yV_a$ has grade $23$, the two
kernels in the statement coincide.

For $n>0$ the kernel of $y\colon S_{n+1}/S_n\to S_n/S_{n-1}$
is one-dimensional by the action on $m_{r,s}$. We need its
generator in the monomial basis to control the degree in $C$.
Choose $b$ large enough that $N\coloneqq2^b-1$ is at least $n$.
Frobenius and Jacobi's identity for the cube of the eta-function give
\begin{equation}\label{eq:thetaker}
 [N,0]=C^{2\cdot4^b+3}
  =\sum_{\substack{u,v>0\\(u,6)=1,\ v\ {\rm odd}}}
        q^{2\cdot4^b u^2+3v^2}.
\end{equation}
Since $-6$ is a nonsquare modulo~$13$, any representation of
an index divisible by $13$ requires both $u$ and $v$ to be
divisible by $13$. Dividing both by $13$ identifies the
representations of $13m$ with those of $m/13$, where the latter
set is empty unless $13$ divides $m$. Thus \eqref{eq:Tm} gives
$y[N,0]=0$.
Triangularity gives $x^{N-n}[N,0]\equiv[n,0]\pmod{S_n}$.
Indeed $[j-1,0]$ is first at its height, so all earlier monomials
have smaller height. Commutativity now identifies the kernel line
with the class of $[n,0]$. The same conclusion at height zero
follows from $S_1=\F C^5$.

Let $f$ be a nonzero element of $E_a$, and let $n$ denote the
largest height of its monomials.
Then $[n,0]$ occurs in $f$. For $n\ge L$ we would have
$w(n)\ge L^2$, so the degree of this monomial would exceed $a$.
Thus $n$ is less than $L$, and the grade forces $n$ to be odd.
At $N=L-1$ the monomial in \eqref{eq:thetaker} equals $g$.
The form $x^{L-1-n}g$ is one of the $g_j$. It is
killed by $y$, has grade $11$, and has degree at most $2L^2+3$
by the degree bound for $T_7$. Its subtraction lowers the largest
height. Induction proves that the $g_j$ span $E_a$, and their
distinct largest heights prove independence.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:etaintro}]
By Lemma~\ref{lem:kerthirteen}, $E_a$ lies in the span of the
monomials of grade $11$ of degree at most $a/2+3$. Extend its
basis first to that span and then by the higher monomials to
$V_a$. By Corollary~\ref{cor:cosetlaw}, even after we specify the
values on the lower span, the values on the higher monomials are
independent and uniform. The coefficients of other grades vanish
at these primes.
\end{proof}

\subsection{The exceptional coefficients}
Write $S$ for the operator on $\F$-valued functions on
$\mathbb Z/L\mathbb Z$ given by $(SF)(h)\coloneqq F(h+1)$.
\begin{theorem}\label{thm:law}
Extend the $g_j$ in \eqref{eq:kernelbasis} to any basis of $V_a$.
As $\ell$ ranges over primes congruent to $11$ modulo~$24$, the
limiting distribution of $f\mapsto[q^\ell]f$ on $V_a$ is as follows.
Choose $h$ uniformly in $\mathbb Z/L\mathbb Z$. The first $L/2$
values in this basis are
\begin{equation}\label{eq:cycliclaw}
         \big((S+S^{-1})^j\mathbf1_{\{L/2\}}\big)(h),
               \qquad 0\le j<L/2 .
\end{equation}
Choose each of the remaining values uniformly in $\F$, independently
of the others and of $h$. The functions in \eqref{eq:cycliclaw} span
the space of functions invariant under $h\mapsto-h$ that vanish
at $0$.
\end{theorem}

This determines the joint law for any finite set of positive
exponents. Choose $a$ larger than all of them, express the
monomials of grade $11$ in the indicated basis, and assign zero
to the coefficients of the other grades.

\begin{example}\label{ex:sixtyfour}
For $a=64$ we have $L=4$, $g_0=C^{35}$ and $g_1=C^{11}$.
Indeed $x^2g$ has largest height one and grade $11$. In this
case \eqref{eq:cycliclaw} gives
\[
\begin{array}{c|ccc}
 (c_{11}(\ell),c_{35}(\ell))&(0,0)&(1,0)&(0,1)\\ \hline
 \text{relative density}&1/4&1/2&1/4.
\end{array}
\]
For each of these pairs, the two possible values of $c_{59}(\ell)$
occur with equal limiting frequency.
\end{example}

\begin{proof}[Proof of Theorem~\ref{thm:law}]
By Corollary~\ref{cor:cosetlaw} and Lemma~\ref{lem:kerthirteen}
it suffices to determine the law on $E_a$. We first describe
a coordinate on ideals that converts the action of $T_7^2$ to
$S+S^{-1}$.

Let $K\coloneqq\mathbb Q(\omega)$ with $\omega\coloneqq\sqrt{-6}$.
Its ring of integers is $\mathbb Z[\omega]$, with units $\{\pm1\}$
and class number two. Indeed the Minkowski bound
\cite[Theorem~4.3]{MilneANT} is $2\sqrt{24}/\pi<4$.
The ramified prime ideals above $2,3$ have product $(\omega)$
and principal squares, so they represent the same class. This
class is nontrivial since no element has norm $2$. A prime
$\ell\equiv11\pmod{24}$ splits in $K$ by quadratic reciprocity.
Each prime ideal $\mathfrak l$ above it is nonprincipal, since a
norm of the form $a^2+6b^2$ cannot be congruent to $2$ modulo $3$.
Writing $\mathfrak p_2$ for the prime above $2$, we therefore have
\[
 \mathfrak p_2\mathfrak l=(2n+v\omega),\qquad
                        \ell=2n^2+3v^2.
\]
Here $v$ is odd, $n$ is even and $n$ is prime to $3$.
The coordinate $z\coloneqq n/v\pmod{2L}$ is well defined for
$\mathfrak l$ because the choice of generator affects both
signs together. Conjugation changes the sign of $z$.

More generally, if $\mathfrak a$ is a nonprincipal integral ideal
prime to $6$, then $\mathfrak p_2\mathfrak a$ has a generator
$2n+v\omega$ with $v$ odd. Use the same coordinate for
$\mathfrak a$. Multiplication by the ideal $(1+\omega)$ of
norm $7$ sends $z$ to
\[
             Tz\coloneqq\frac{z-3}{1+2z}\pmod{2L}.
\]
The conjugate ideal acts by $T^{-1}$. The permutation $T$ is a
single cycle. To see this, write $(1+\omega)^{2^i}=A_i+B_i\omega$.
Successive squaring shows that $A_i$ is odd and $B_i$ has
$2$-adic valuation $i$. For $z\in\mathbb Z_2$ we have
\[
             T^{2^i}z-z=\frac{-B_i(3+2z^2)}{A_i+2B_i z}.
\]
Thus $T^{2L}$ fixes every residue and $T^L$ fixes none.
Since $2L$ is a power of two, every orbit has length $2L$.
The permutation $T$ changes parity, so each even coordinate has
the form $z=T^{2h}0$ for a unique $h$ modulo $L$. The identity
$T(-z)=-T^{-1}(z)$ shows that negation takes $h$ to $-h$.
The formula for $T^L0$ identifies the residue $z=L$ with the
index $h=L/2$.

Let $F(z)\coloneqq\mathbf1_{\{L\}}(z)$ on $\mathbb Z/(2L)\mathbb Z$.
For $i\ge0$ we claim
\begin{equation}\label{eq:ideal}
 [q^{7^i\ell}]g=\sum_{b=0}^i F(T^{2b-i}z)\qquad\text{in }\F .
\end{equation}
By \eqref{eq:thetaker} with $N=L-1$, the coefficient counts
positive representations of $7^i\ell$ as $2n^2+3v^2$, modulo
two, in which $n$ has $2$-adic valuation $\log_2 L$.
Coprimality to $6$ forces $v$ to be odd and $n$ to be prime
to $3$. Before imposing the valuation condition, choose
one of the two ideals $\mathfrak l$ above $\ell$. The ideals
\[
       \mathfrak p_2\mathfrak l(1+\omega)^b(1-\omega)^{i-b},
                         \qquad 0\le b\le i,
\]
are principal and give all representations up to signs.
Indeed, $(2n+v\omega)$ has norm $2\cdot7^i\ell$ and is divisible by
exactly one prime ideal above $\ell$. Conjugation permits us to
fix this factor, after which only simultaneous change of sign
remains. Neither coordinate can vanish. Thus each ideal gives
exactly one positive representation on taking absolute values.
The valuation condition is precisely $z=L$ for its coordinate,
which is unchanged by negation. This proves \eqref{eq:ideal}.

The operator $T_7$ adds the expressions at $i+1$ and $i-1$,
with the latter taken as zero for $i=0$. To see the effect on
$F$, put $R_i(X)\coloneqq\sum_{b=0}^i X^{2b-i}$ and $R_{-1}\coloneqq0$.
The identity
\[
         (X+X^{-1})R_i(X)=R_{i+1}(X)+R_{i-1}(X)
\]
shows that $T_7$ replaces $F$ in \eqref{eq:ideal} by
$F\circ T+F\circ T^{-1}$. Squaring this operator in characteristic
two and restricting to even coordinates gives $S+S^{-1}$ in the
variable $h$. Iteration at $i=0$ proves \eqref{eq:cycliclaw} at
the coordinate of the chosen prime ideal. Each of these functions
is invariant under negation and vanishes at $0$, since fewer than
$L/2$ steps cannot reach $0$ from $L/2$. The $j$th function equals
$1$ at $h=L/2-j$, where the earlier ones vanish. These $L/2$
independent functions span the asserted space, since negation
has $L/2$ orbits on the nonzero residues.

It remains to show that the coordinate $h$ is uniform when we count
prime ideals. We use ray class reciprocity and the existence theorem
\cite[Ch.~V, Theorems~3.5 and~3.6]{MilneCFT}. Take the ray class
group of $K$ of modulus $24L\mathcal O_K$ and quotient it by the
classes of rational principal ideals $(b)$ with $b$ prime to
$24L$. Both the ordinary ideal class and the norm modulo $24$
descend to this quotient, since the square of any unit modulo
$24$ is $1$. The coordinate $z$ also descends on the classes
whose ordinary ideal class is nonprincipal. Indeed, multiplying
the generator of $\mathfrak p_2\mathfrak a$ by a $2$-adic unit
$A+B\omega$ acts by $z\mapsto(Az-3B)/(A+2Bz)$. The denominator
is odd and the action fixes $z$ modulo $2L$ for scalar units
and for elements congruent to $1$ modulo the ray modulus.

On the nonprincipal classes of norm $11$ modulo $24$ the coordinate
is even. There is at least one such class, from a prime ideal above
$11$. Multiplication by $(1+\omega)^2$ permutes these classes
since its norm is congruent to $1$ modulo $24$. Its action on
the even coordinates is transitive. Thus each even coordinate
occurs equally often. Chebotarev in the abelian extension of $K$ corresponding
to the quotient gives equal limiting frequencies. Nonprincipal prime
ideals away from $2,3$ have degree one, and the two conjugates over
$\ell$ give the same values in \eqref{eq:cycliclaw}. This gives
the desired distribution on rational primes.
\end{proof}

We can now explain the missing pair in Example~\ref{ex:sixtyfour}.
For each prime $\ell\equiv11\pmod{24}$, the coordinate $h$ of
either ideal above $\ell$ determines both coefficients.
By \eqref{eq:cycliclaw}, $c_{35}(\ell)$ equals one precisely when
$h$ is congruent to $2$ modulo $4$, and $c_{11}(\ell)$ equals one
precisely when $h$ is odd. Thus the two coefficients can never
both be one.

The lower endpoint in Theorem~\ref{th:etaintro} is sharp. By
\eqref{eq:cycliclaw} the coefficient of $q^\ell$ in $C^{a/2+3}$
is odd with relative density $1/L=2/\sqrt a$. This exponent
belongs to the family $3+2^j$ singled out in \cite[Remark~6.4]{CMM}.

\section{Prime coefficients with growing degree}\label{sec:prime}

The preceding argument uses Chebotarev in fixed fields. To shorten
the lists of square shifts as the prime interval grows, we now
estimate the degrees and discriminants of fields determining all
the required coefficients. Put
\[
 V_{a,b}\coloneqq\Span_{\F}\{C^j:0<j<a,\ j\equiv b\pmod{24}\}
                        \qquad (b=5,11).
\]
In particular $V_{a,11}$ equals $V_a$. Let $M$ be fixed and prime to $6$.
For $b=5,11$ choose a nonempty subset $B_b$ of the unit classes
modulo $M$ and let
\[
 \prset_b(Y)\coloneqq
   \{\ell\in[Y,2Y]:\ell\text{ prime},
               \ell\equiv b\pmod{24},\ \ell\bmod M\in B_b\}.
\]
Choose $\ell_b$ in each of these sets, independently and uniformly.

\begin{proposition}\label{prop:transfer}
There is an absolute $\kappa>0$ with the following property.
For $a=4^k$ with $64\le a\le\kappa\log Y$, the probability of
any event on the two coefficient functionals
\[
           f\longmapsto[q^{\ell_b}]f\quad(f\in V_{a,b},\ b=5,11)
\]
is $(1+o_M(1))$ times its probability for the independent Haar
functionals $\xi_5,\xi_{11}$ of Corollary~\ref{cor:cosetlaw}.
The estimate is uniform in the event and in $a$.
\end{proposition}

\begin{proof}
Put $h\coloneqq 2L=\sqrt a$. Each monomial in either space
has the form $[r,s]$ with $r,s<L$, since $w(n)$ is at least
$L^2$ for $n\ge L$. Thus both spaces lie in $S_h$, which
$\m^h$ annihilates. By commutativity the required coefficients
therefore depend only on the reduction of $t$ modulo
$\m^h\mathcal H$. The ring
\[
              A_h\coloneqq\mathcal H/\m^h\mathcal H
\]
has dimension $h(h+1)$ over $\F$, since each of the two
summands contributes one copy of the monomials of degree below
$h$ in $x,y$.

The trace need not be a homomorphism. To bound the order of a
finite quotient of $\G$ through which the reduced trace $t_h$
factors, we count its distinct translates.
The quadratic characters of $\G$
correspond to the square classes generated by $-1,2,3$. Hence
$\G$ has three topological generators by the pro-$2$ Burnside
basis theorem \cite[Propositions~1.9(iii) and~1.13]{DDMS}.
Apply \eqref{eq:ch} and \eqref{eq:polar} in the trace algebra
formed with $t_h$ over $A_h$. These relations remove inverses,
interchange neighboring generators up to shorter words, and
reduce squares. Every word therefore lies in the $A_h$-span of
the eight ordered products in which each generator occurs at most
once. In particular, the functions
\[
                      v\longmapsto t_h(uv)
\]
for these eight products $u$ span all translates by words in the
generators. This span is finite and thus closed for pointwise
convergence. By continuity it contains all translates by $u\in\G$.
The stabilizer of $t_h$ under translation has index at most
$|A_h|^8$ by the orbit-stabilizer formula. It is open because it
is closed and has finite index. It is normal because $t_h$ is
a class function.

Let $K_a$ be the fixed field of this stabilizer with the $24$th
roots of unity adjoined. It is unramified outside $2,3$ and infinity,
and satisfies
\begin{equation}\label{eq:degreefield}
 n_a\coloneqq[K_a:\mathbb Q]\le8\cdot 2^{8h(h+1)},
 \qquad \log|\operatorname{disc}(K_a)|\ll n_a\log(2n_a).
\end{equation}
Indeed, in a Galois number field of degree $n$ the exponent of
$p$ in the discriminant is at most $n(1+v_p(n))$ by the bound for
the local different \cite[Ch.~III, \S6, Remark~1 after
Proposition~13]{LocalFields}. The same estimate for the logarithm
of the discriminant, with an implied constant depending on $M$,
holds for $K_a(\zeta_M)$ by the same argument. The fields $K_a$ and
$\mathbb Q(\zeta_M)$ are linearly disjoint since their intersection
is unramified at every finite prime and hence equals $\mathbb Q$
by Minkowski's bound. Thus prescribing a class modulo $M$ leaves
the distribution of the reduced trace on $\G_b$ unchanged.

By Cureton and Thorner \cite[Theorem~1.1]{CT}, Dedekind zeta
functions have no zeros in the half-plane $\Re s>31/32$. For a
Galois extension $E/F$ fix a union of conjugacy classes of relative
size $\beta$. Apply \cite[Theorem~1.1]{FSW} with $\delta=1/32$
to each class and sum. The number of unramified prime ideals of
$F$ of norm in $[Y,2Y]$ whose Frobenius belongs to this union is
\begin{equation}\label{eq:chebeffective}
 \beta\big(\Li(2Y)-\Li(Y)\big)
 +O\left(\beta Y^{31/32}
     \big(\log|\operatorname{disc}(E)|+[E:\mathbb Q]\log Y\big)\right).
\end{equation}
One may take a left limit at $Y$ to include the endpoint. The
factor $\beta$ in the error is important since individual events
can have small probabilities.

Take $E=K_a(\zeta_M)$ and $F=\mathbb Q$. Choose $\kappa$ sufficiently
small that \eqref{eq:degreefield} implies $n_a\le Y^{1/100}$.
The relative error in \eqref{eq:chebeffective} for a nonempty
union is $O_M(Y^{1/100-1/32}\log^2 Y)$. Apply this estimate both
to an individual value of the functional with the prescribed
residues and to the residue conditions alone. Values with zero
Haar probability cannot occur since the function factors through
a finite quotient. This proves the relative estimate for each
value. Multiplying the estimates for the two independent samples
and summing over pairs of values proves the proposition.
\end{proof}

\begin{remark}
The degree bound in \eqref{eq:degreefield} has the correct
exponential order in $a$. Indeed, by Theorem~\ref{thm:law} the evaluations on $V_a$
alone realize at least $2^{(a+8)/24-\sqrt a/4}$ distinct vectors
with positive limiting probability. A finite Galois extension
whose Frobenius classes determine these evaluations must have
at least that many conjugacy classes. For the exceptional
coordinates alone a field of degree $O(\sqrt a)$ suffices.
\end{remark}

\begin{corollary}\label{cor:exceptionalrange}
For primes in $[Y,2Y]$ congruent to $11$ modulo $24$, the probability
of any event on the exceptional coefficients \eqref{eq:cycliclaw}
of positive limiting probability agrees with the stated law up to
a relative error $O(\sqrt a\,Y^{-1/32}\log^2Y)$, uniformly for
powers of four $64\le a\le Y^{1/16}$. In particular the relative
error tends to zero uniformly for $a\le Y^{1/16-\epsilon}$ for
every fixed $\epsilon>0$.
\end{corollary}
\begin{proof}
The quotient of the ray class group used in Theorem~\ref{thm:law}
has order $O(L)$. Indeed, by the ray class exact sequence
\cite[Ch.~V, Theorem~1.7]{MilneCFT}, its order is
\[
 h_K\,\frac{|(\mathcal O_K/24L\mathcal O_K)^\times|}
                 {|(\mathbb Z/24L\mathbb Z)^\times|}
 \ll \frac{L^2}{L},
\]
where the class number $h_K$ equals $2$ and the global units
$\{\pm1\}$ are already scalar. The quotient is stable under
conjugation, so the corresponding class field is Galois over $\mathbb Q$.
Its absolute degree is $O(L)$ and it is unramified at finite
primes outside $2,3$. Thus the logarithm of its absolute discriminant
is $O(L\log(2L))$. Apply \eqref{eq:chebeffective} over
$K=\mathbb Q(\sqrt{-6})$ to the classes giving the event. The
two prime ideals over each rational prime contribute equally.
Divide the resulting count by twice the number of rational primes
in the residue class. Applying \eqref{eq:chebeffective} in
$\mathbb Q(\zeta_{24})$ over $\mathbb Q$ for this denominator
gives the asserted error.
\end{proof}

\section{The bound for every sufficiently large argument}\label{sec:log}

Suppose that we evaluate \eqref{eq:primshift} at fixed multiples
of two primes in \([Y,2Y]\) and obtain an odd sum for a positive
proportion of the pairs. Each such pair supplies an argument
\(n\) with \(\Delta_F(n)=1\). How many pairs can supply the same
\(n\)? Write \(a\) for the power of four denoted by \(L\) in
\eqref{eq:primshift}. The roots enter through \(au^2\), so
increasing \(a\) from \(1\) shortens their range by a factor of
\(\sqrt a\). We shall retain this entire factor in our count of
distinct arguments.

The difficulty is to keep a positive proportion of odd sums as
\(a\) grows. We shall use the rank estimate of Theorem~\ref{lem:rank}
and the translation argument of Section~\ref{sec:translation} to do
this for \(a\) of order \(\log Y\). This is the source of the gain
of \(\sqrt{\log X}\) in \eqref{eq:uniformnew}.

\subsection{Primes represented by translates of squares}
Fix a positive integer \(D\) and constants \(C_0>0\) and
\(0<\delta<1\). Suppose that \(c\) is a power of two with
\(1\le c\le Y^{(1-\delta)/2}\). For
an integer \(1\le b\le C_0Y\) let \(\pi_c(b)\) be the number of primes
\(r\in[Y,2Y]\) satisfying
\[
                       Dr=b+c^2u^2
                    \qquad\text{for some integer }u\ge1.
\]
In our application \(c\) will be \(\sqrt a\). The key observation
is that multiplication by \(c\) permutes the residues modulo every
odd prime. Thus shortening the range of \(u\) leaves the local
densities in the sieve unchanged. This gives the following variant
of the estimate of Bella\"iche, Green and Soundararajan.

\begin{lemma}\label{lem:scaled}
Uniformly in \(b,c\) as above, we have
\[
              \pi_c(b)\ll_{D,C_0,\delta}
                 \frac{\sqrt Y\log\log Y}{c\log Y}.
\]
\end{lemma}
\begin{proof}
We adapt the proof of \cite[Lemmas~6 and~7]{BGS}. Put
\(z\coloneqq Y^{\delta/100}\) and \(U\coloneqq\lfloor\sqrt{2DY}/c\rfloor\).
We sift the integers \(1\le u\le U\) by primes \(p<z\) not
dividing \(2D\). At every such prime
the congruence \(b+c^2u^2\equiv0\pmod p\) has
\(\nu_b(p)\coloneqq1+\chi_p(-4b)\) roots, including just one root
when \(p\) divides \(b\). Extend \(\nu_b\) multiplicatively to
squarefree products of these primes. By the Chinese remainder
theorem the number of \(u\) for which \(m\) divides \(b+c^2u^2\)
is \(U\nu_b(m)/m+O(\nu_b(m))\).

We give the Selberg sieve argument (cf.\ \cite{HR}) to check
that the error is small even for the shortest range of \(u\).
Let \(\mathcal P_z\) be the product of the
sieving primes with \(\nu_b(p)>0\). For \(d\mid\mathcal P_z\)
put \(h(d)\coloneqq\nu_b(d)/d\), and extend
\(g(p)\coloneqq h(p)/(1-h(p))\) multiplicatively.
With \(D_0\coloneqq z^4\) set
\[
 G\coloneqq\sum_{\substack{m\mid\mathcal P_z\\m\le D_0}}g(m),
 \qquad
 \lambda_d\coloneqq\frac{\mu_{\rm M}(d)}G
       \prod_{p\mid d}(1+g(p))
       \sum_{\substack{m\mid\mathcal P_z,\ (m,d)=1\\md\le D_0}}g(m),
\]
where \(\mu_{\rm M}\) is the M\"obius function.
The definition gives \(\lambda_1=1\). Expanding the product over
divisors of \(d\) gives distinct terms of \(G\) in the numerator,
up to sign, so we have \(|\lambda_d|\le1\). For any prime \(r\)
counted by \(\pi_c(b)\), the integer \(Dr=b+c^2u^2\) is coprime
to \(\mathcal P_z\). Thus the sum of the weights over the common
divisors equals one. Summing
\(\big(\sum_{d\mid(b+c^2u^2,\mathcal P_z)}\lambda_d\big)^2\)
over all \(1\le u\le U\) gives
\[
 \pi_c(b)\le U\sum_{d,e\mid\mathcal P_z}\lambda_d\lambda_e h([d,e])
           +O\left(\sum_{\substack{m\mid\mathcal P_z\\m\le D_0^2}}
                                     3^{\omega(m)}\nu_b(m)\right),
\]
where \([d,e]\) denotes the least common multiple of \(d,e\). Each prime
factor of \(m\) divides \(d\) alone, \(e\) alone, or both, giving
the factor \(3^{\omega(m)}\). For squarefree \(m\) the sixfold
divisor function equals \(6^{\omega(m)}\), which dominates
\(3^{\omega(m)}\nu_b(m)\). Its summatory bound gives an error of
\(O(z^8(\log z)^5)\). To evaluate the main term we use
\[
 h([d,e])=h(d)h(e)\sum_{j\mid(d,e)}\frac1{g(j)},\qquad
 \sum_{\substack{d\mid\mathcal P_z\\j\mid d}}\lambda_d h(d)
     =\frac{\mu_{\rm M}(j)g(j)}G\quad(j\mid\mathcal P_z,\ j\le D_0).
\]
For the second identity, substitute the weights and use
\(h(d)\prod_{p\mid d}(1+g(p))=g(d)\). On grouping the terms by
\(n=dm\), the sum of \(\mu_{\rm M}(d)\) over \(j\mid d\mid n\)
vanishes unless \(n=j\). Thus the main term equals
\((U/G^2)\sum_{j\mid\mathcal P_z,\,j\le D_0}g(j)=U/G\).

Under the probability distribution on divisors \(m\mid\mathcal P_z\)
proportional to \(g(m)\), the mean of \(\log m\) is
\(\sum_{p\mid\mathcal P_z}\nu_b(p)(\log p)/p\le2\log z+O(1)\).
By Markov's inequality the divisors up to \(z^4\) therefore
account for a positive proportion of \(\prod_{p\mid\mathcal P_z}(1+g(p))\).
We therefore obtain
\[
 \pi_c(b)\ll U\prod_{\substack{p<z\\p\nmid 2D}}
       \left(1-\frac{\nu_b(p)}p\right)+O\bigl(z^8(\log z)^5\bigr).
\]
Each factor is at least \(1-2/p\), so Mertens' theorem gives
a lower bound of order \((\log z)^{-2}\) for the product.
The error is negligible even for the shortest interval, since
\(z^8\) equals \(Y^{2\delta/25}\) and \(U\) is at least a
constant times \(Y^{\delta/2}\).

Set \(T\coloneqq\lceil\max(C_0,2D,2)Y\rceil\). For each sieving
prime we have
\[
 1-\frac{\nu_b(p)}p
   =\left(1-\frac1p\right)\left(1-\frac{\chi_p(-4b)}{p-1}\right).
\]
Replacing \(p-1\) by \(p\) in the second factor introduces a
relative error of \(O(p^{-2})\). Mertens' theorem estimates the
product of the first factors and bounds the cost of extending the
second product from \(z\) to \(T^{1/4}\). Inserting the missing
odd primes dividing \(D\) costs a bounded factor. We obtain
\[
 \pi_c(b)\ll_{D,C_0,\delta}
 \frac{\sqrt Y}{c\log Y}
       \prod_{2<p\le T^{1/4}}\left(1-\frac{\chi_p(-4b)}p\right).
\]
Let \(d\) be the fundamental discriminant of
\(\mathbb Q(\sqrt{-b})\). By \cite[Corollary~1.2]{CT}, the
primitive quadratic \(L\)-function of discriminant
\(d\) has no zero in \(\Re s>31/32\). In particular \(d\)
is good in the terminology of \cite[\S3]{BGS}, which only requires
nonvanishing in \(\Re s>99/100\) up to height \(|d|\).
Lemma~7 of \cite{BGS}, including its treatment of the square
factor in \(-4b\), bounds the last product by \(O(\log\log T)\).
\end{proof}

\subsection{Counting distinct arguments}
Return to the restricted data of Lemma~\ref{lem:dom}. Fix positive
integers \(d_0,s_0\) prime to \(6M\) and a real number \(0<\delta<1\).
For a power of four
\(a\le Y^{1-\delta}\), write \(W_a(Y;d_0,s_0)\) for the number of
ordered pairs of primes \(\ell,\ell'\in[Y,2Y]\) satisfying
\[
 \chi_p(d_0\ell)=\chi_p(s_0\ell')=\sigma_p\quad(p\mid M),
 \qquad \mathcal R_{F,a}(d_0\ell,s_0\ell')=1.
\]

By Theorem~\ref{th:primshift}, every pair counted by \(W_a\) gives
an odd sum. We bound the multiplicity of each resulting \(n\) by
recovering one prime from a divisor of \(n\) and counting the
other by Lemma~\ref{lem:scaled}.

\begin{proposition}\label{prop:count}
Recall that \(J\) denotes the largest member of \(\mathcal J_F\).
Put \(C_1\coloneqq4d_0s_0J\). Uniformly in \(a\) we have
\begin{equation}\label{eq:count}
 W_a(Y;d_0,s_0)\ll
     \frac{\sqrt Y\log\log Y}{\sqrt a\log Y} A(C_1Y^2)
           +\frac{Y^{3/2}}{\sqrt a}.
\end{equation}
The implied constant depends only on the fixed data and \(\delta\).
\end{proposition}
\begin{proof}
In the first sum of \eqref{eq:primshift} write
\(w\coloneqq js_0\ell'-au^2>0\). We first discard pairs for
which \(\ell\) divides any such \(w\), since a common divisor
could cancel \(\ell\). There are \(O(Y)\) choices of \(\ell'\),
a bounded number of \(j\), and \(O(\sqrt{Y/a})\) choices of \(u\).
Each resulting \(w\) is \(O(Y)\) and therefore has a bounded
number of prime factors in \([Y,2Y]\).
The same argument applies to the other sum. This accounts for the
last term in \eqref{eq:count}.

For each remaining pair choose a summand equal to one and a
divisor contributing one to it. In the first sum we obtain
\[
        n\coloneqq\frac{d_0\ell w}{e^2},\qquad
        e\mid(d_0,w),\qquad \Delta_F(n)=1.
\]
As \(w\) is at most \(2Js_0Y\), Theorem~\ref{th:primshift}
shows that \(n\) is counted in \(A(C_1Y^2)\). Given \(n\), there
are only \(O(1)\) possibilities for \(\ell\), since \(\ell\)
divides \(n\) and is at least \(Y\). Once we choose \(\ell\)
and a divisor \(e\) of \(d_0\), we recover \(w\). For each
\(j\in\mathcal J_F\) the other prime satisfies
\[
                       js_0\ell'=w+au^2 .
\]
Lemma~\ref{lem:scaled} with \(c=\sqrt a\), \(b=w\) and \(D=js_0\)
bounds the number of choices for \(\ell'\) by
\(O(\sqrt Y\log\log Y/(\sqrt a\log Y))\).
Interchanging the two sides gives the same bound for the
second sum. Summing over \(n\) proves \eqref{eq:count}.
\end{proof}

\begin{remark}
A fixed \(a\) already suffices to extend Wang's bound
\eqref{eq:wang} to every comparison, without using the zero-free
half-plane of Cureton and Thorner. Take the fixed shift \(a=L\)
of Section~\ref{sec:seed} and put \(d_0=d_1\), \(s_0=s_1\).
Then \eqref{eq:firstseed} gives
\(W_L(Y;d_1,s_1)\gg Y^2/(\log Y)^2\).
After the same deletion of \(O(Y^{3/2})\) pairs, collect for each
\(\ell,j,e\) the distinct \(w\) above in a set \(\mathcal B_{\ell,j,e}\),
using separate sets for the two sums. Writing \(W\coloneqq A(C_1Y^2)\),
we have \(\sum|\mathcal B_{\ell,j,e}|\ll W\) by the same divisor
count. Applying \cite[Theorem~2]{BGS} with fixed multiplier
\(js_0\) or \(jd_0\) to each set and using Cauchy--Schwarz over
\(O(Y/\log Y)\) sets gives
\[
 \frac{Y^{3/2}}{\log Y}
       \ll W\log\log Y+Y^{3/4}\sqrt{W/\log Y}.
\]
At least one term on the right accounts for half the required
lower bound, and either one yields \(W\gg Y^{3/2}/(\log Y\log\log Y)\).
The claim follows from \eqref{eq:major}.
\end{remark}

\subsection{Choosing the shift}
\begin{proof}[Completion of the proofs of Theorems~\ref{th:comparison}
and~\ref{th:local}]
Section~\ref{sec:frequency} proves the assertions about the exponents
and the densities. To obtain the uniform bound we shall apply
Proposition~\ref{prop:count} with \(\delta=1/2\).
Let \(g\) again denote the common class
modulo \(24\) of the restricted multipliers. Choose a fixed positive integer
\(k_0\equiv g\pmod{24}\) with \((k_0,6M)=1\). Let \(a\) be the
largest power of four at most \(\kappa\log Y\), with \(\kappa\)
as in Proposition~\ref{prop:transfer}. This choice gives
\(\kappa\log Y/4<a\le\kappa\log Y\), so the shift lies in the
range of both propositions for large \(Y\). We shall prove the bound
\begin{equation}\label{eq:goodpairs}
                    W_a(Y;k_0,k_0)\gg Y^2/(\log Y)^2 .
\end{equation}
In fact, among the pairs satisfying the local conditions and
the two congruences
\[
             \ell\equiv5\pmod{24},\qquad \ell'\equiv11\pmod{24},
\]
the proportion for which \(\mathcal R_{F,a}(k_0\ell,k_0\ell')\)
equals one tends to \(1/2\).

For each prime \(p\) dividing \(M\) impose the conditions
\(\chi_p(k_0\ell)=\chi_p(k_0\ell')=\sigma_p\).
By the prime number theorem in arithmetic progressions, the
number of choices in \([Y,2Y]\) for each of \(\ell,\ell'\) is
of order \(Y/\log Y\).
At these indices \(\mathcal R_{F,a}(k_0\ell,k_0\ell')\)
is the coefficient at \((\ell,\ell')\)
of the tensor
\[
 \mathcal V_a\coloneqq
 (T_{k_0}\otimes T_{k_0})\mathcal W_F
 \sum_{\substack{0<j<a\\j\equiv5\ (24)}} C^j\otimes C^{a-j}
      \ \in\ V_{a,5}\otimes V_{a,11}.
\]
Indeed, the primes \(\ell,\ell'\) avoid \(k_0M\) for large \(Y\).
Each index in the support of \(\mathcal W_F\) has grade \(g\),
and \(k_0g\) is congruent to \(1\) modulo \(24\). Hence
\((T_{k_0}\otimes T_{k_0})\mathcal W_F\) preserves both grades.
Only the indicated grades of \(M_a\) can therefore contribute.
Monsky's degree bounds for primes
\cite[Theorem~2.17]{Monsky}, together with the Hecke relations
\eqref{eq:heckeprod}, give the asserted inclusion.

Corollary~\ref{cor:cosetlaw} reduces the problem to estimating
the rank after applying \(xy\) to each factor. Recall that
\(x\) and \(y\) denote \(T_7\) and \(T_{13}\), respectively.
The formal tensor
\[
                     (xyT_{k_0}\otimes xyT_{k_0})\mathcal W_F
\]
is nonzero. Indeed, its lexicographically largest pair
\((91k_0J,91k_0\max F)\) comes only from \((J,\max F)\) in
\(\mathcal W_F\) and the largest term of each Hecke product.
Both indices in every term have grade \(19\), the residue of
\(7\cdot13\) modulo \(24\).
Applying Theorem~\ref{lem:rank} with these grades, we obtain
\[
                   \operatorname{rank}((xy\otimes xy)\mathcal V_a)
                                      \gg a .
\]
Indeed, the theorem gives a matrix of rank \(\gg a\) on rows
of grade \(23\) and columns of grade \(17\). Multiplication by
\(19\) modulo \(24\) takes the original grades \(5,11\) to
\(23,17\), respectively. Thus this matrix is obtained from
\((xy\otimes xy)\mathcal V_a\) by extracting Fourier coefficients,
an operation that cannot increase rank.

For independent Haar functionals \(\xi_5,\xi_{11}\) the difference
between the probabilities of zero and one is the mean of
\((-1)^{(\xi_5\otimes\xi_{11})(\mathcal V_a)}\). By
Corollary~\ref{cor:cosetlaw} this mean has absolute value at most
\(2^{-c_2a}\) for some \(c_2>0\). Thus the probability of one tends
to \(1/2\). The local conditions prescribe sets of unit classes
modulo \(M\), so Proposition~\ref{prop:transfer} gives the same
limit for the prime pairs. This proves \eqref{eq:goodpairs}.

The last term in \eqref{eq:count} is negligible in comparison with
\eqref{eq:goodpairs}. Using \eqref{eq:major} and the choice of \(a\),
we obtain
\[
 K H(KC_1Y^2)\ \ge\ A(C_1Y^2)
       \gg\frac{Y^{3/2}\sqrt a}{\log Y\log\log Y}
       \gg\frac{Y^{3/2}}{\sqrt{\log Y}\log\log Y}.
\]
Take \(Y=\sqrt{X/(KC_1)}\). This proves the uniform bound for
\(H(X)\). For the unrestricted comparison with \(F=\{1\}\), the
count \(N(X)\) is at least \(H(X)\), giving \eqref{eq:uniformnew}.
\end{proof}

\section{Parity patterns and a question about larger shifts}
\label{sec:questions}

\subsection{Simultaneous parity patterns}
Knowing how often \(p(k)\) and \(p(25k-1)\) agree in parity leaves
open how often both are even or both are odd. How many of the
four possible pairs must occur frequently? We can answer a more
general question about vectors of parities.

Let \(m_1,\ldots,m_d\) be distinct positive integers congruent to a
unit \(g\) modulo \(24\). For \(n\in\mathcal N_g\) write
\[
 \mathbf p(n)\coloneqq
 \left(p\left(\frac{m_1n+1}{24}\right),\ldots,
       p\left(\frac{m_dn+1}{24}\right)\right)\pmod2.
\]
Each nonzero linear form on this vector gives one of the sums
in Theorem~\ref{th:comparison}. Because the lower bounds hold
simultaneously, even the frequently occurring vectors must span
the whole space affinely.

\begin{corollary}\label{cor:patterns}
For every sufficiently large \(X\), there are \(d+1\) affinely
independent vectors in \(\F^d\), each attained by \(\mathbf p(n)\)
for at least
\[
                      c_0
                   \frac{X^{3/4}}{\sqrt{\log X}\log\log X}
\]
indices \(n\le X\), where \(c_0>0\) depends only on the
multipliers. On a set of lower logarithmic density at least
\(d_*\), this last bound may be replaced by \(X^{R-c/\log\log X}\)
for a suitable \(c>0\). If \(m_1,\ldots,m_d\) all have the same
squarefree part, then \(d_*\) may be replaced by
\((23-8\sqrt5)/33\). The vectors may depend on \(X\).
\end{corollary}
\begin{proof}
Apply Theorem~\ref{th:comparison} to the \(2^d-1\) nonzero
linear forms on \(\F^d\) evaluated at \(\mathbf p(n)\).
Let \(H(X)\) be the minimum of the resulting counts for the
two parities. The vectors occurring at least \(H(X)/2^d\) times
affinely span \(\F^d\). Otherwise some nonzero linear form would
be constant on these vectors, so its other value would occur
fewer than \(H(X)\) times. Extract an affine basis and absorb the
factor \(2^d\) into the constants.
\end{proof}

Taking \(m_1=1\), \(m_2=25\) and \(n=24k-1\), we find that at least
three of the four parity pairs for \(p(k)\) and \(p(25k-1)\)
satisfy the stated lower bounds. To see the limitation of this argument,
consider the three pairs \((0,0),(0,1),(1,0)\). The two coordinates
and their sum all take both values on this set, even though the pair
\((1,1)\) is missing.

\subsection{A sufficient estimate for a larger uniform exponent}
How many prime pairs could we afford to lose by increasing the
shift \(a\)? Proposition~\ref{prop:count} gives a gain of \(\sqrt a\)
in the count of distinct arguments. If \(a\) grows like a power of \(Y\),
a proportion as small as \(a^{-1/2+\epsilon}\) would therefore
suffice to improve the exponent \(3/4\).

Return to \(F=\{1,25\}\), \(M=5\) and \(\sigma_5=-1\).
Each \(n\) counted by \(A_F(X)\) gives two partition numbers of
opposite parity at the indices \((n+1)/24\) and \((25n+1)/24\).
The pairs are disjoint. Both index maps are injective, and
\(24k-1\) is divisible by \(5\) only for indices \(k\) of the
second kind, since \(n\) is prime to \(5\). Both indices are at
most \(2X\), so we have \(A_F(X)\le N(2X)\) for \(X\ge1\).

In this case \(W_a(Y;1,1)\) counts ordered pairs of primes in
\([Y,2Y]\) that are both nonsquares modulo \(5\) and at which
\[
                  (T_5^4\otimes T_5^2+T_5^2\otimes T_5^4)M_a
\]
has coefficient one. For the logarithmic choice of \(a\), the proof of
\eqref{eq:goodpairs} applies with \(k_0=1\), since the two grades
are unchanged. At a larger shift we ask only for the following
lower bound, which involves positive powers of the eta-function
alone.

\begin{problem}{Problem}
Do there exist constants \(0<\theta<1\) and \(0<\epsilon<1/2\)
such that, for every sufficiently large \(Y\) and the largest
power of four \(a\le Y^\theta\), we have
\[
 W_a(Y;1,1)\gg
              \frac{Y^2}{(\log Y)^2}\,a^{-1/2+\epsilon}\,?
\]
\end{problem}

The last term of \eqref{eq:count} divided by the proposed lower
bound is \(O(Y^{-1/2}a^{-\epsilon}(\log Y)^2)\), so it would be
negligible. The gain of \(\sqrt a\) would leave a factor of
\(a^\epsilon\). Taking \(\delta=1-\theta\) and \(X=2C_1Y^2\)
in Proposition~\ref{prop:count} would therefore give
\[
                   N(X)\gg
     \frac{X^{3/4+\theta\epsilon/2}}{\log X\log\log X}.
\]
The degree of a Galois extension whose Frobenius classes determine
the entire coefficient vector grows at least exponentially in \(a\),
as we saw after
Proposition~\ref{prop:transfer}. The question requires information
about just one bilinear expression in the two vectors. Can we
estimate directly how often that expression equals one?

\section*{Declaration concerning the use of artificial intelligence}
AI tools assisted in developing and checking the mathematical
arguments, carrying out numerical tests, checking references,
and drafting and editing the manuscript.
Axiom Math's AxiomProver has formalized the results in this paper in Lean, and
the GitHub repository is
\begin{center}
\url{https://github.com/AxiomMath/PartitionParityEtaPowers}.
\end{center}

\begingroup
\renewcommand{\bibliofont}{\normalfont\small}

\endgroup


\begin{thebibliography}{99}
\setlength{\itemsep}{3pt}

\bibitem{Ahlgren}
S. Ahlgren, \refdoi{10.1016/S0019-3577(99)80014-7}{\emph{Distribution
of parity of the partition function in arithmetic progressions}},
Indag. Math. (N.S.) \textbf{10} (1999), 173--181.

\bibitem{BGS}
J. Bella\"iche, B. Green and K. Soundararajan,
\refdoi{10.1007/s40687-018-0123-7}{\emph{Nonzero coefficients of half-integral
weight modular forms mod \(\ell\)}}, Res. Math. Sci. \textbf{5} (2018),
Paper No.~6. Numbering follows
\href{https://arxiv.org/abs/1704.07440}{arXiv:1704.07440}.

\bibitem{BN}
J. Bella\"iche and J.-L. Nicolas,
\refdoi{10.1007/s11139-014-9645-9}{\emph{Parit\'e des coefficients de formes
modulaires}}, Ramanujan J. \textbf{40} (2016), 1--44.

\bibitem{CMM}
S. Charlton, L. Mauth and A. Medvedovsky,
\refdoi{10.1007/s40687-025-00507-9}{\emph{On the parity of coefficients of
eta powers}}, Res. Math. Sci. \textbf{12} (2025), Paper No.~56.

\bibitem{CT}
D. Cureton and J. Thorner, \emph{A quasi-Riemann hypothesis for Dedekind
zeta functions}, \href{https://hexagonmath.org/2610.00200?version=2}
{Hexagon 2610.00200v2} (2026).

\bibitem{DI}
F. Diamond and J. Im,
\href{https://wstein.org/edu/Fall2003/252/references/diamond-im/Diamond-Im-Modular_forms_and_modular_curves.pdf}
{\emph{Modular forms and modular curves}}, in \emph{Seminar on Fermat's Last
Theorem} (Toronto, 1993--1994), CMS Conf. Proc. \textbf{17}, Amer. Math.
Soc., Providence, RI, 1995, 39--133.

\bibitem{DDMS}
J. D. Dixon, M. P. F. du Sautoy, A. Mann and D. Segal,
\refdoi{10.1017/CBO9780511470882}{\emph{Analytic pro-\(p\) Groups}},
2nd ed., Cambridge Stud. Adv. Math. \textbf{61}, Cambridge University
Press, Cambridge, 1999.

\bibitem{ET}
P. Erd\H{o}s and P. Tur\'an, \emph{On a problem in the theory of
uniform distribution}, \href{https://users.renyi.hu/~p_erdos/1948-02.pdf}{I}
and \href{https://users.renyi.hu/~p_erdos/1948-03.pdf}{II}, Nederl. Akad.
Wetensch. Proc. \textbf{51} (1948), 1146--1154 and 1262--1269.

\bibitem{FSW}
C. Frei, E. Sofos and M. Widmer, \emph{Some applications of the
quasi-Riemann hypothesis to class groups and small generators of number
fields}, \href{https://arxiv.org/abs/2610.18491v2}{arXiv:2610.18491v2} (2026).

\bibitem{GriffinOno}
M. Griffin and K. Ono,
\refdoi{10.1007/s00013-024-01999-7}{\emph{A note on odd partition numbers}},
Arch. Math. (Basel) \textbf{123} (2024), 39--48.

\bibitem{HR}
H. Halberstam and H.-E. Richert,
\href{https://books.google.com/books/about/Sieve_methods.html?id=pwXvAAAAMAAJ}{\emph{Sieve Methods}},
London Math. Soc. Monogr. \textbf{4}, Academic Press, London, 1974.

\bibitem{IK}
H. Iwaniec and E. Kowalski,
\refdoi{10.1090/coll/053}{\emph{Analytic Number Theory}},
Amer. Math. Soc. Colloq. Publ. \textbf{53}, Amer. Math. Soc.,
Providence, RI, 2004.

\bibitem{Kolberg}
O. Kolberg,
\refdoi{10.7146/math.scand.a-10584}{\emph{Note on the parity of the
partition functions}}, Math. Scand. \textbf{7} (1959), 377--378.

\bibitem{LO}
J. C. Lagarias and A. M. Odlyzko,
\href{https://aareyanmanzoor.github.io/assets/articles/lagarias-odlyzko.pdf}
{\emph{Effective versions of the Chebotarev density theorem}}, in
\emph{Algebraic Number Fields} (A. Fr\"ohlich, ed.), Academic Press,
London, 1977, 409--464.

\bibitem{Matomaki}
K. Matom\"aki,
\refdoi{10.1016/j.jnt.2007.01.013}{\emph{The binary Goldbach problem
with one prime of the form \(p=k^2+l^2+1\)}},
J. Number Theory \textbf{128} (2008), 1195--1210.

\bibitem{MilneANT}
J. S. Milne, \href{https://www.jmilne.org/math/CourseNotes/ANT.pdf}
{\emph{Algebraic Number Theory}}, course notes, version 3.08, 2020.

\bibitem{MilneCFT}
J. S. Milne, \href{https://www.jmilne.org/math/CourseNotes/CFT.pdf}
{\emph{Class Field Theory}}, course notes, version 4.03, 2020.

\bibitem{Monsky}
P. Monsky, \emph{A Hecke algebra attached to mod \(2\) modular forms
of level \(3\)}, \href{https://arxiv.org/abs/1508.07523v2}
{arXiv:1508.07523v2} (2016).

\bibitem{NRS}
J.-L. Nicolas, I. Z. Ruzsa and A. S\'ark\"ozy,
\refdoi{10.1006/jnth.1998.2288}{\emph{On the parity of additive
representation functions}}, with an appendix by J.-P. Serre,
J. Number Theory \textbf{73} (1998), 292--317.

\bibitem{Ono}
K. Ono, \refdoi{10.1515/crll.1996.472.1}{\emph{Parity of the partition
function in arithmetic progressions}}, J. Reine Angew. Math.
\textbf{472} (1996), 1--15.

\bibitem{OS}
K. Ono and A. Swaminathan, \emph{Parity of the partition function in
quadratic progressions}, with an appendix by Q.-Y. Zheng,
\href{https://arxiv.org/abs/2509.09553v4}{arXiv:2509.09553v4} (2026).

\bibitem{Parkin}
T. R. Parkin and D. Shanks,
\refdoi{10.1090/S0025-5718-1967-0227126-9}{\emph{On the distribution
of parity in the partition function}}, Math. Comp. \textbf{21} (1967),
466--480.

\bibitem{Radu}
C.-S. Radu, \refdoi{10.1515/crelle.2011.165}{\emph{A proof of Subbarao's
conjecture}}, J. Reine Angew. Math. \textbf{672} (2012), 161--175.

\bibitem{LocalFields}
J.-P. Serre, \refdoi{10.1007/978-1-4757-5673-9}{\emph{Local Fields}},
translated by M. J. Greenberg, Grad. Texts in Math. \textbf{67},
Springer, New York, 1979.

\bibitem{Sturm}
J. Sturm, \refdoi{10.1007/BFb0072985}{\emph{On the congruence of modular
forms}}, in \emph{Number Theory} (New York, 1984--1985), Lecture Notes
in Math. \textbf{1240}, Springer, Berlin, 1987, 275--280.

\bibitem{Subbarao}
M. V. Subbarao, \refdoi{10.2307/2314179}{\emph{Some remarks on the
partition function}}, Amer. Math. Monthly \textbf{73} (1966), 851--854.

\bibitem{Chebotarev}
N. Tschebotareff,
\refdoi{10.1007/BF01206606}{\emph{Die Bestimmung der Dichtigkeit einer
Menge von Primzahlen, welche zu einer gegebenen Substitutionsklasse
geh\"oren}}, Math. Ann. \textbf{95} (1926), 191--228.

\bibitem{Wang}
L. Wang, \emph{New lower bounds for even and odd values of the partition
function}, \href{https://arxiv.org/abs/2611.10899v2}{arXiv:2611.10899v2}
(2026).

\end{thebibliography}
\end{document}